\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry,microtype,fancyhdr,xcolor}
\usepackage{tikz}
\usepackage[hyperfootnotes=false]{hyperref}
\definecolor{link}{HTML}{164B67}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Geodesic segments and the Weil-Petersson curvature spectrum in large genus},
  pdfauthor={Chunhao Cai},
  pdfsubject={2020 Mathematics Subject Classification. Primary 32G15. Secondary 53C22, 58J50, 60G55.},
  pdfkeywords={Random hyperbolic surfaces, geodesic segments, Poisson point processes, Weil-Petersson curvature operator, spectral asymptotics},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\HH}{\mathbb H}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\inj}{\operatorname{inj}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sys}{\operatorname{sys}}
\newcommand{\one}{\mathbf1}
\newcommand{\pto}{\xrightarrow{\ \PP\ }}
\newcommand{\eps}{\epsilon}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\cstar}{c_*}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Geodesic segments and the Weil--Petersson\\[5pt]
curvature spectrum in large genus\par}
\bigskip
{\large\scshape Chunhao Cai\par}
\smallskip
{\small School of Mathematics (Zhuhai), Sun Yat-Sen University, China\par}
{\small\href{mailto:caichh9@mail.sysu.edu.cn}{\texttt{caichh9@mail.sysu.edu.cn}}\par}
\end{center}

\begin{abstract}
We prove a conditional Poisson limit for geodesic segments joining
two independent uniform points on a Weil--Petersson random surface
of genus $g$. The marks record the length minus $\log g$ and both
endpoint directions.

We derive joint local limits for the centered distance, the rescaled
Green kernel and the resolvent of the rescaled curvature operator.
Each limit determines the marked process.

For the curvature operator scaled by $-g^2$, we identify the limiting
empirical distribution of the nonzero eigenvalues, obtain sharp
counting asymptotics and prove a phase transition in spectral moments
at $p=1/2$.
\end{abstract}
\begingroup
\makeatletter
\renewcommand{\@makefntext}[1]{\noindent#1}
\makeatother
\endgroup

\section{Introduction}

For a closed surface of genus $g\ge2$, the Weil--Petersson curvature
operator has exactly $(3g-3)^2$ negative eigenvalues
\cite[Theorem~1.5]{WW}. On each fixed thick part their absolute
values have mean of order $g^{-1}$ and maximum of order one.
For $1<p<\infty$, Wolf and Wu
\cite[Theorem~1.6 and the following remark]{WW} bounded the $\ell^p$
norm by a constant times $g^{1/p}$ and asked whether this order is
sharp. Section~\ref{sec:spectrum} gives the matching lower bound
on each fixed thick part.

How large is a typical nonzero eigenvalue, and how many account
for most of the trace? On a Weil--Petersson random surface, each
fixed interior quantile of the absolute values is asymptotic in
probability to a positive multiple of $g^{-2}$. The number of
largest terms carrying a fixed fraction $0<r<1$ of the trace is
asymptotic in probability to a positive multiple of $g$.
Both scales arise from the expansion of the Green kernel over
geodesic segments.

\subsection{Geodesic segments and the two fields}\label{sec:typical}

Let $X=X_g$ have the normalized Weil--Petersson (WP) volume law on
the moduli space of closed oriented hyperbolic surfaces of genus $g$.
On $X$ and the hyperbolic plane $\HH$ we use curvature $-1$, distances
$d_X,d_{\HH}$ and area element $dA$. Put
\[
 A=\vol(X)=4\pi(g-1),\qquad m=3g-3,\qquad L=\log g.
\]
Write $\PP,\E$ for probability and expectation and $\pto$ for
convergence in probability as $g\to\infty$.

Given $X$, choose two independent oriented orthonormal frames $x,y$,
each with basepoint law $dA/A$ and uniform angle given the basepoint.
Let $o=0$ be the center of the disk model of $\HH$.
Each frame determines a unique local
isometry $\HH\to X$ carrying the standard frame at $o$ to that frame.
We denote these covering maps by $x,y$ as well.

The two basepoints $x(o),y(o)\in X$ are almost surely distinct.
For each geodesic segment $\gamma:x(o)\to y(o)$ write
$\ell(\gamma)$ for its length and $\theta(\gamma),\phi(\gamma)$ for
the angles of its initial and reversed terminal tangents in the two frames.
With $S^1=\R/(2\pi\mathbb Z)$ and $E=\R\times S^1\times S^1$, set
\[
 \Xi_g=\sum_{\gamma:x(o)\to y(o)}
     \delta_{(\ell(\gamma)-L,\theta(\gamma),\phi(\gamma))}.
\]
Let $\mathcal P$ be a Poisson process on $E$ with intensity
\begin{equation}\label{eq:intensity}
 \Lambda(ds\,d\theta\,d\phi)=
       \frac{e^s}{4}\dd s\,\frac{d\theta}{2\pi}\frac{d\phi}{2\pi}.
\end{equation}

Given $X,y$, the mean number of segments of length at most $L+s$
tends to $e^s/4$ for fixed $s$ by Lemma~\ref{lem:segment-moments}.
The least first coordinate is $d_X(x(o),y(o))-L$, so the same process
gives the distance profile. Let $f$ be bounded and continuous on the
space of locally finite point measures on $E$ with the vague topology.

\begin{theorem}\label{thm:ppp}
The conditional expectation satisfies
\begin{equation}\label{eq:ppp}
 \E[f(\Xi_g)\mid X,y]\pto\E f(\mathcal P).
\end{equation}
For each $s\in\R$,
\begin{equation}\label{eq:void}
 \frac{\vol\{p\in X:d_X(p,y(o))>L+s\}}{A}
               \pto \exp(-e^s/4).
\end{equation}
\end{theorem}

The distance records the shortest segment. The Green kernel sums
over all segments. For the nonpositive Laplacians on $X$ and $\HH$,
let $G_X,G_0$ be the respective kernels of
$P_X=(I-\Delta_X/2)^{-1}$ and $P_0=(I-\Delta_{\HH}/2)^{-1}$,
with value $+\infty$ on the diagonal. Writing $G_0$ as a function
of distance, we obtain for distinct $p,q\in X$ by Lemma~\ref{lem:green-kernels}
\[
 G_X(p,q)=\sum_{\gamma:p\to q}G_0(\ell(\gamma)),\qquad
 g^2G_0(L+s)\longrightarrow\frac4{3\pi}e^{-2s}
 \quad(s\in\R).
\]
For $u=(z,w)\in\HH^2=\HH\times\HH$, move the endpoints from
$(x(o),y(o))$ to $(x(z),y(w))$ and set
\[
 D_g(u)=d_X(x(z),y(w))-L,\qquad V_g(u)=g^2G_X(x(z),y(w)).
\]
For a mark $\zeta=(s,\theta,\phi)\in E$, the displaced length
after centering has limit $h_\zeta(u)$ given by
\[
 p_\theta(z)=\frac{1-|z|^2}{|z-e^{\mathrm i \theta}|^2},\qquad
 h_\zeta(u)=s-\log p_\theta(z)-\log p_\phi(w).
\]
The corresponding fields on the Poisson process are
\begin{equation}\label{eq:Vrandom}
 D(u)=\min_{\zeta\in\mathcal P}h_\zeta(u),\qquad
 V(u)=\frac4{3\pi}\sum_{\zeta\in\mathcal P} e^{-2h_\zeta(u)}.
\end{equation}
Lemma~\ref{lem:limiting-fields} gives attainment of the minimum
and locally uniform convergence of the sum almost surely.
At the poles $x(z)=y(w)$ we set $e^{-V_g}=0$.

\subsection{The local curvature operator}\label{sec:wpoperator}

The Green kernel enters the WP curvature form in two ways.
Let $H_X,H_0$ be the $L^2$ spaces of harmonic Beltrami differentials
on $X,\HH$, with inner products linear in the first variable.
On the holomorphic tangent space $H_X$ of dimension $m$ the real WP
metric pulls back under $v\mapsto v+\bar v$ to
$2\operatorname{Re}\langle\cdot,\cdot\rangle_{L^2}$ \cite[\S5]{Wol}.

On $H_X^{(2)}=H_X\otimes\overline{H_X}$ let $(\delta_XK)(z)=K(z,z)$.
By Lemma~\ref{lem:curvature-identification}, the complexified WP curvature
operator on the orthogonal complement of its kernel is unitarily
equivalent to $-S_X$, where
\begin{equation}\label{eq:form}
 \langle S_XK,K\rangle
  =\langle P_X\delta_XK,\delta_XK\rangle
     +\int_{X^2}G_X(z,w)|K(z,w)|^2\dd A_z\dd A_w .
\end{equation}
On either tensor space $H_X^{(2)}$ or $H_0^{(2)}=H_0\otimes\overline{H_0}$,
write $T_f$ for the compression of multiplication by $f$ in the form
sense. Thus $S_X=\delta_X^*P_X\delta_X+T_{G_X}$.
Only the second term survives in the local limit. Its rescaled limit
on $H_0^{(2)}$ is $T_V$, with almost surely closed, densely defined form
\[
 q[K]=\int_{\HH^2} V(z,w)|K(z,w)|^2\dd A_z\dd A_w,\qquad
 \Dom q=\{K\in H_0^{(2)}:q[K]<\infty\}.
\]

Let $F_x,F_y$ be the Dirichlet domains centered at $o$ for $x,y$.
In the standard disk frames let $\Pi_0$ project $L^2(\HH^2)$
orthogonally onto $H_0^{(2)}$. In these frames pullback to
$F_x\times F_y$ and extension by zero give an isometry
$J_g:H_X^{(2)}\to L^2(\HH^2)$. Set
\[
 R_g=J_g(I+g^2S_X)^{-1}J_g^*,\qquad
 R_V=(I+T_V)^{-1}\Pi_0 .
\]

In either tensor space the evaluation vectors in unitary frames
satisfy $K(z,w)=\langle K,e_{z,w}\rangle$ and are nonzero by
Lemma~\ref{lem:bergman-kernels}. Set
\[
 \psi_u=\frac{e_{z,w}}{\|e_{z,w}\|}\quad(u=(z,w)\in\HH^2),\qquad
 \psi=\psi_{(o,o)},\qquad
 \psi_g=\frac{e_{x(o),y(o)}}{\|e_{x(o),y(o)}\|}.
\]
Write $C_b$ for the bounded continuous functions. For a positive
self-adjoint operator $T$ and a unit vector $v$, let $\mu(T,v)$
denote the spectral measure determined by
\[
 \int h\dd\mu(T,v)=\langle h(T)v,v\rangle
 \qquad(h\in C_b([0,\infty))).
\]
By Lemma~\ref{lem:evaluation}, almost surely every $\psi_u$ lies in
$\Dom q$, so $\mu(T_V,\psi_u)$ has finite first moment.

We consider the marks, both fields, the resolvent and the spectral
measure jointly. Let $f$ be bounded and continuous for the product
of the vague topology, local uniform convergence of the two fields,
the strong operator topology on positive contractions on $L^2(\HH^2)$
and the $1$-Wasserstein topology on probability measures on
$[0,\infty)$ with finite first moment.

\begin{theorem}\label{thm:mechanism}
The conditional expectation satisfies
\begin{equation}\label{eq:joint}
 \begin{aligned}
 &\E\!\left[f\big(\Xi_g,D_g,e^{-V_g},R_g,\mu(g^2 S_X,\psi_g)\big)
                \,\middle|\,X,y\right]\\
 &\hspace{18mm}\pto
 \E f\big(\mathcal P,D,e^{-V},R_V,\mu(T_V,\psi)\big).
 \end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{eq:root-moment}
 g^2\big(\langle S_X\psi_g,\psi_g\rangle-4G_X(x(o),y(o))\big)\pto0 .
\end{equation}
\end{theorem}

The original endpoints $(x(o),y(o))$ correspond to $u=(o,o)$.
Since $p_\theta(o)=1$ for every $\theta$, we have
$h_\zeta(o,o)=s$ for $\zeta=(s,\theta,\phi)$. Thus $D(o,o)$ and
$V(o,o)$ depend only on the centered lengths. Can one recover the
angles, and hence the full process, from either field on $\HH^2$ or
from the resolvent alone?

\subsection{Recovery of the marked process}\label{sec:rays}
Almost surely the atoms of $\mathcal P$ have distinct angular pairs.
Let $s(\theta,\phi)$ be the first coordinate of the atom with angles
$(\theta,\phi)$, or $+\infty$ if there is none. Follow the two rays
\[
 z_r(\theta)=\tanh(r/2)e^{\mathrm i\theta},\qquad
 u_r=(z_r(\theta),z_r(\phi)),\qquad r\ge0 .
\]
For fixed $u$ we use the continuous version of
$s\mapsto\Var(V(u)\mid D(u)=s)$ from Section~\ref{sec:first-arrival}.

\begin{theorem}\label{thm:recovery}
Almost surely, simultaneously for all angular pairs,
\begin{equation}\label{eq:recover}
 \lim_{r\to\infty}\big(D(u_r)+2r\big)=s(\theta,\phi),\qquad
 \lim_{r\to\infty}e^{-4r}V(u_r)=\frac4{3\pi}e^{-2s(\theta,\phi)} .
\end{equation}
Each atom eventually realizes the minimum uniquely along its own
pair of rays. On the same event,
\begin{equation}\label{eq:coherent}
 \|T_V^{1/2}\psi_u\|^2=4V(u)\qquad(u\in\HH^2).
\end{equation}
In fixed plane coordinates, $\mathcal P$ is a measurable function of each
of $D$, $V$ and $R_V$. For each fixed $u\in\HH^2$,
\begin{equation}\label{eq:conditional-green}
 \Var\big(V(u)\mid D(u)=s\big)
         =\frac{4e^{-3s}}{27\pi^2}\qquad(s\in\R).
\end{equation}
\end{theorem}

In Section~\ref{sec:arcs} we integrate over marked convex cores to
prove the conditional Poisson limit of Theorem~\ref{thm:ppp}.
Section~\ref{sec:bulk} combines this limit with a truncation of the
Green kernel to obtain the joint convergence in Theorem~\ref{thm:mechanism}.
In Section~\ref{sec:recovery} we recover the marked process along
pairs of geodesic rays, proving Theorem~\ref{thm:recovery}.

Section~\ref{sec:spectrum} returns to the global curvature spectrum.
The limiting empirical distribution of the eigenvalues of $g^2S_X$
is the mean spectral measure of $T_V$ at $\psi$. We match this law
with counts at intermediate and fixed thresholds to obtain a uniform
counting formula across all three scales. These estimates yield the
transition in spectral moments at $p=1/2$ and quantify the
concentration of the trace.

Appendix~\ref{app:geometry}
treats integration over segments, Appendices~\ref{app:kernels}
and~\ref{app:local} the curvature form and its localization, and
Appendices~\ref{app:law} and~\ref{app:plane} the two limiting operators.

\section{Geodesic segments between two uniform points}\label{sec:arcs}

\subsection{The first and fourth moments}

To prove Theorem~\ref{thm:ppp}, we first count segments in a fixed
window about $L$. For $M>0$ put
\[
 W_M=[-M,M]\times S^1\times S^1,\qquad N=\Xi_g(W_M),\qquad
 \Lambda_g=\E[\Xi_g\mid X,y].
\]
For $z,w\in X$ and $T\ge0$, let $n_T(z,w)$ count segments from $z$
to $w$ of length at most $T$, including the constant segment if $z=w$.
Write $B(z,T)$ for the closed ball on either surface and
$b(T)=2\pi(\cosh T-1)$ for its area in $\HH$.

\begin{lemma}\label{lem:segment-moments}
The conditional first moments satisfy
\begin{equation}\label{eq:first}
 \dd\Lambda_g=
 \frac{\sinh(L+s)\one_{\{s>-L\}}}{2\pi A}\dd s\dd\theta\dd\phi,
 \qquad \E[n_T(x(o),y(o))\mid X,y]=\frac{b(T)}A .
\end{equation}
\end{lemma}

\begin{proof}
Write $X=\Gamma\backslash\HH$, $G=\mathrm{PSL}_2(\R)$ and lift
$x,y\in\Gamma\backslash G$ to $\tilde x,\tilde y\in G$.
Then $x(z)=\Gamma\tilde x z$ and $y(w)=\Gamma\tilde y w$.
For $\gamma\in\Gamma$ the segment lifting from $\tilde x o$ to
$\gamma\tilde y o$ is represented in the two frames by
\[
 h=\tilde x^{-1}\gamma\tilde y.
\]
For $r=d_{\HH}(o,ho)>0$ let $\theta,\phi$ be the directions of
$ho,h^{-1}o$ at $o$. The mark $\zeta_g(h)=(r-L,\theta,\phi)$
determines $h$ since $h$ takes the ray from $o$ towards $h^{-1}o$
to the ray from $ho$ towards $o$. Almost surely $r>0$ given $X,y$.

At fixed $ho$, rotating the image frame by $t$ changes $\phi$ by
$-t$. With Haar measure normalized by area and angle,
\[
 \dd h=\sinh r\dd r\dd\theta\dd\phi,\qquad
 \vol(\Gamma\backslash G)=2\pi A .
\]
For nonnegative measurable $f$ on $E$, unfolding the first frame
and using invariance of Haar measure under inversion give
\[
 \E\bigg[\int f\dd\Xi_g\ \bigg|\ X,y\bigg]
 =\frac1{2\pi A}\int_G f(\zeta_g(h))\dd h .
\]
Substitute $r=L+s$ for the first identity in \eqref{eq:first}
and integrate over $r\le T$ for the second. Unfolding the second
frame gives both identities conditional on $X,x$.
\end{proof}

By \eqref{eq:first} the density of $\Lambda_g$ converges locally
uniformly to that of $\Lambda$. In particular,
$\E N\to(e^M-e^{-M})/4$.

Mirzakhani and Petri \cite[Theorem~4.1]{MP} used factorial moments
to obtain joint Poisson limits for counts of primitive unoriented
closed geodesics in disjoint bounded length intervals.
Huang \cite[Theorem~1.1]{GH} obtained a Poisson limit for
figure-eight lengths centered at $\log g-\log\log g$.

When the endpoints are shared, repeated turns around a short
geodesic obstruct this argument.

\begin{lemma}\label{lem:divergence}
For all sufficiently large $g$,
\begin{equation}\label{eq:fourth}
 \E[N(N-1)(N-2)(N-3)]=\infty .
\end{equation}
\end{lemma}

Appendix~\ref{sec:fourth} proves \eqref{eq:fourth}.

\subsection{Geometric tuples in a fixed window}

We restrict the factorial moments to tuples with an embedded convex
core and estimate the probability of losing any tuple.

Fix $k\ge2$ and take $g$ sufficiently large in terms of $k$.
Subscripts on $\lesssim$, $\gtrsim$ and $\asymp$ indicate the
parameters on which the constants may depend.

For an ordered tuple $\mathbf h=(h_1,\ldots,h_k)$ of distinct
elements of $G$ put
\[
 \lambda_j=h_jh_1^{-1}\quad(2\le j\le k),\qquad
 \Gamma_{\mathbf h}=\langle\lambda_2,\ldots,\lambda_k\rangle .
\]
For segments $h_i=\tilde x^{-1}\gamma_i\tilde y$ on $X$, the loop
following the $j$th segment and returning along the first has
deck transformation $\lambda_j=\tilde x^{-1}\gamma_j\gamma_1^{-1}\tilde x$.

Let $\Omega_k$ consist of tuples for which the $\lambda_j$ freely
generate a discrete convex cocompact group. For $k=2$ this means
that $\lambda_2$ is hyperbolic. For $\mathbf h\in\Omega_k$ write $F$
for the convex core of $\Gamma_{\mathbf h}\backslash\HH$.
A tuple of segments is \emph{geometric} if $\mathbf h\in\Omega_k$ and
the covering induced by $\tilde x$ embeds $F$ in $X$ with connected
complement.

Fix $0<\delta<\pi$. A tuple is \emph{$\delta$-separated} if the
initial directions are pairwise at circular distance at least $\delta$,
and likewise for the reversed terminal directions. A segment $h$
lies in $W_M$ if $\zeta_g(h)\in W_M$. All tuples consist of distinct
segments. In $W_M$ let $N_k$ count ordered geometric $k$-tuples and
$N_{k,\delta}$ those among them that are $\delta$-separated.
The exceptional events are
\[
 \begin{aligned}
 B_k&=\{\text{some $k$-tuple in $W_M$ is not geometric}\},\\
 A_\delta&=\{\text{some pair in $W_M$ is not $\delta$-separated}\}.
 \end{aligned}
\]

\begin{proposition}\label{prop:geometric}
The counts $N$ and $N_{k,\delta}$ are uniformly integrable, and
\[
 \PP(B_k)\longrightarrow0,\qquad
 \limsup_{g\to\infty}\PP(A_\delta)\lesssim_M\delta .
\]
\end{proposition}

\subsection{Integration over marked cores}

To compute $\E N_k$ we cut $X$ along the core and integrate
over the complement. For $k\ge3$ let $a,n,\mathbf b$ be the
genus, number of cuffs and boundary lengths of $F$. Then $n>0$
and $2a+n=k$ since the group is free of rank $k-1$.
For $k=2$ the core is the quotient of the axis of $\lambda_2$
by $\langle\lambda_2\rangle$, oriented by $\lambda_2$ and of length
$\ell=\inf_{z\in\HH}d_{\HH}(z,\lambda_2 z)$.

For $\mathbf h\in\Omega_k$ the connected surface $Y$ to be glued
to $F$ has parameters
\[
 (h_Y,n_Y,\mathbf b_Y)=
 \begin{cases}
 (g-a-n+1,n,\mathbf b),&k\ge3,\\
 (g-1,2,(\ell,\ell)),&k=2 .
 \end{cases}
\]
For geometric tuples, $Y$ is the closure of $X\setminus F$ if $k\ge3$
and the surface cut along $F$ if $k=2$. Write
$\mathbf b_Y=(b_1,\ldots,b_{n_Y})$ in a fixed order of the peripheral
classes, using the orientation of $F$ to order the two sides for $k=2$.

We first relate separation to the geometry of the core.
For $\mathbf h\in\Omega_k$ all $k$ segments on
$\Gamma_{\mathbf h}\backslash\HH$ join $p_0=\Gamma_{\mathbf h}o$
to $q_0=\Gamma_{\mathbf h}h_1o$.
Write $\dist$ for distance there and $n_R^{\mathbf h}(p_0,q_0)$
for the number of segments between these points of length at most $R$.

\begin{lemma}\label{lem:theta}
For large $g$ every $\delta$-separated tuple in the window belongs to
$\Omega_k$. With $C=C(k,M,\delta)$,
\begin{equation}\label{eq:separation}
 \begin{gathered}
 \dist(p_0,F)+\dist(q_0,F)\le C,\qquad n_{L+M}^{\mathbf h}(p_0,q_0)=k,\\
 2L-C\le b_j\le 2k(L+M)\qquad(1\le j\le n_Y).
 \end{gathered}
\end{equation}
\end{lemma}

The weight of a tuple involves the WP volume of $Y$.
For $2h+n>2$ write $V_{h,n}(\mathbf b)$ for the genus $h$ WP volume
with $n$ labeled boundary lengths $\mathbf b$ as in Appendix~\ref{sec:fourth},
and $V_{h,n}=V_{h,n}(\mathbf0)$.

With $J(t)=2\sinh(t/2)$, $B(t)=J(t)/t$ for $t>0$ and $B(0)=1$, put
\[
 w_g(\mathbf h)=\frac{V_{h_Y,n_Y}(\mathbf b_Y)}{V_{g,0}}
                  \prod_{j=1}^{n_Y}B(b_j)^{-1}
 \quad(\mathbf h\in\Omega_k),\qquad
 w_g=0\quad\text{off }\Omega_k .
\]
Measure twists $\mathbf t$ modulo the cuff lengths from seam endpoints
on $F$ and $Y$. For $k=2$ both origins of the single twist lie on $Y$.
On $Y$ use the first available chart in a countable marked atlas
off the null automorphism locus. At the prescribed lengths put
\[
 \dd\PP_{\mathbf h}(Y,\mathbf t)=
 \frac{\dd\operatorname{vol}_{\mathrm{WP},Y}}{V_{h_Y,n_Y}(\mathbf b_Y)}
 \begin{cases}
    \displaystyle\prod_{j=1}^n\frac{\dd t_j}{b_j},& k\ge3,\\[2mm]
    \dd t/\ell,& k=2 .
 \end{cases}
\]
Write $\E_{\mathbf h}$ for expectation under this law.
The sum below runs over ordered geometric $k$-tuples of all lengths.

\begin{lemma}\label{lem:campbell}
For every nonnegative measurable $f(\mathbf h,Y,\mathbf t)$,
\begin{equation}\label{eq:campbell}
 \E\sum_{\mathbf h\ \mathrm{geometric}}f(\mathbf h,Y,\mathbf t)
  =\frac1{(2\pi A)^2}\int_{\Omega_k}
    \E_{\mathbf h}[f(\mathbf h,Y,\mathbf t)]\,w_g(\mathbf h)
                    \prod_{j=1}^k\dd h_j .
\end{equation}
\end{lemma}

Appendices~\ref{sec:theta} and \ref{sec:campbell} prove
Lemmas~\ref{lem:theta} and \ref{lem:campbell}, respectively.

By \eqref{eq:first}, $\zeta_g$ sends $\dd h/(2\pi A)$ to $\Lambda_g$.
Thus \eqref{eq:campbell} gives the mean density of the ordered
geometric tuples in mark coordinates,
\begin{equation}\label{eq:density}
 (2\pi A)^{k-2}w_g(\mathbf h)
 \qquad\text{with respect to }\Lambda_g^{\otimes k}.
\end{equation}
Extend this density by zero if any centered length is at most $-L$.
For both types of core,
\[
 (2g-2)-(2h_Y-2+n_Y)=k-2 .
\]
Consequently \eqref{eq:vol} and \eqref{eq:length} give
\[
 (2\pi A)^{k-2}\frac{V_{h_Y,n_Y}}{V_{g,0}}\longrightarrow1,\qquad
 \frac{V_{h_Y,n_Y}(\mathbf b_Y)}{V_{h_Y,n_Y}\prod_{j=1}^{n_Y}B(b_j)}
 \le1 .
\]
The first limit is uniform over the finitely many types.
For $\delta$-separated tuples in $W_M$, \eqref{eq:length} and
\eqref{eq:separation} give $1+O_{k,M,\delta}(L^2/g)$ for the second
ratio. Thus \eqref{eq:density} is bounded by $C_k$ everywhere and
tends uniformly to one on these separated tuples. In particular,
\begin{equation}\label{eq:tuple-mean}
 \E N_k\le C_k\Lambda_g(W_M)^k=O_{k,M}(1).
\end{equation}

\subsection{An additional segment}

For a separated geometric tuple, \eqref{eq:separation} lets us
extend any additional segment in $W_M$ to a path from $F$ to $F$
of length at most $L+M+2C$. We estimate its excursions into $Y$.

An excursion is a subarc in $Y$ meeting $\partial Y$ precisely at
its endpoints. It is essential if it cannot be deformed into
$\partial Y$ with endpoints free to move on their boundary circles.
Its shortest representative is then an orthogeodesic, perpendicular
to the boundary at both ends.

Fix $R\in\R$, $n\ge1$, $C_0\ge1$ and $h_Y-g$. Sample $Y$ from
normalized WP volume in genus $h_Y$ with $n$ labeled boundary
lengths in $[L,C_0L]$.

Let $E_R(Y)$ be the event that every orthogeodesic of length
$r\le L+R$ is simple, with $r\ge L-6\log L$, and that thickening
it together with the cuffs it meets and straightening yields a pair
of pants with distinct new interior cuffs and connected complement.

\begin{lemma}\label{lem:returns}
Uniformly in the boundary lengths,
\begin{equation}\label{eq:short-returns}
 \PP\{E_R(Y)^c\}
 \lesssim_{C_0,R,n,h_Y-g} L^{-4}+L^2/g+L^4g^{-1/2}.
\end{equation}
\end{lemma}

For a separated geometric tuple, \eqref{eq:separation} gives
$L\le b_j\le4kL$ for large $g$. Apply Lemma~\ref{lem:returns}
under $\PP_{\mathbf h}$ with $R=M+2C$. On $E_R(Y)$ at most one
essential excursion can occur, since $2(L-6\log L)>L+R$.
Its pair of pants allows us to enlarge $F$.

Among the $N_{k,\delta}$ tuples, let $U_{k,\delta}$ count those
that cease to be geometric upon adjoining some further distinct
segment in $W_M$. The new segment need not be separated from the
others.

\begin{lemma}\label{lem:extend}
The expectation of $U_{k,\delta}$ satisfies
\[
 \E U_{k,\delta}\lesssim_{k,M,\delta}
 \big(L^{-4}+L^2/g+L^4g^{-1/2}\big)\E N_{k,\delta}=o(1).
\]
\end{lemma}

The proofs of Lemmas~\ref{lem:returns} and \ref{lem:extend} are
in Appendices~\ref{sec:return} and \ref{sec:extend}, respectively.

\subsection{Proof of Proposition~\ref{prop:geometric}}

Each tuple counted by $N_{k,\delta}-U_{k,\delta}$ has $N-k$
geometric extensions in the last coordinate. Thus
\[
 (N-k)(N_{k,\delta}-U_{k,\delta})\le N_{k+1},\qquad
 N_{k,\delta}\le N^k.
\]
For $K>k$ it follows that
\begin{equation}\label{eq:UI}
 \E[N_{k,\delta}\one_{\{N_{k,\delta}>K^k\}}]
 \le \E[N_{k,\delta}\one_{\{N>K\}}]
 \le \E U_{k,\delta}+\frac{\E N_{k+1}}{K-k}.
\end{equation}
By Lemma~\ref{lem:extend} and \eqref{eq:tuple-mean}, the limit superior
as $g\to\infty$ is $O_{k,M}((K-k)^{-1})$. Letting $K\to\infty$ gives
uniform integrability of $N_{k,\delta}$.

For $N$ we use the second moment bound in Lemma~\ref{lem:collision}.
The event $H_g$ there depends only on $X$ and satisfies $\PP(H_g)\to1$.
Under $\PP'=\PP(\,\cdot\mid H_g)$ the conditional law of the frames
given $X$ is unchanged. Write $\E'$ for expectation under $\PP'$. Put
\[
 Z=n_{L+M}(x(o),y(o)),\qquad
 C_X(T)=\int_{X^2}n_T(z,w)\big(n_T(z,w)-1\big)\dd A_z\dd A_w .
\]
By \eqref{eq:collision},
\[
 \limsup_{g\to\infty}\E'[Z(Z-1)]
 =\limsup_{g\to\infty}A^{-2}\E'C_X(L+M)
 \le \lim_{g\to\infty}\left(\frac{b(L+M)}A\right)^2
 =\frac{e^{2M}}{16}.
\]
By \eqref{eq:first}, $\E'Z=b(L+M)/A$, so $\E'Z^2=O_M(1)$.
Since $N\le Z$ and $\E[N\mid X]=\Lambda_g(W_M)$,
\[
 \E[N\one_{\{N>K\}}]
 \le K^{-1}\E'Z^2+\E[N\one_{H_g^c}]
 =K^{-1}\E'Z^2+\Lambda_g(W_M)\PP(H_g^c).
\]
Letting $g\to\infty$ and then $K\to\infty$ proves uniform
integrability of $N$.

For $R>M$ let $N_2(R,M,\delta)$ count $\delta$-separated geometric
pairs with both centered lengths in $[-R,M]$. It is bounded by
$N_{2,\delta}$ for the larger window $W_R$. Thus \eqref{eq:UI} gives
\[
 \E[N_2(R,M,\delta)\one_{H_g^c}]\longrightarrow0.
\]
It follows from \eqref{eq:density} and \eqref{eq:first} that
\[
 \lim_{g\to\infty}\E'N_2(R,M,\delta)
 =\lim_{g\to\infty}\E N_2(R,M,\delta)
 =\left(\frac{e^M-e^{-R}}4\right)^2
  \left(1-\frac\delta\pi\right)^2 .
\]
Pairs witnessing $B_2$ or $A_\delta$ are counted by $Z(Z-1)$
and omitted from $N_2(R,M,\delta)$. Hence
\[
 \PP(B_2\cup A_\delta)
 \le \E'\!\left[Z(Z-1)-N_2(R,M,\delta)\right]+\PP(H_g^c).
\]
Letting $g\to\infty$ and then $R\to\infty$ gives
\begin{equation}\label{eq:gaps}
 \limsup_{g\to\infty}\PP(B_2\cup A_\delta)
 \le\frac{e^{2M}}{16}\left[1-(1-\delta/\pi)^2\right].
\end{equation}
For $k\ge3$ take a tuple witnessing $B_k$ and stop at its first
nongeometric prefix of length at least two. Outside $A_\delta$ all
earlier prefixes are separated, so
\[
 B_k\subset
 A_\delta\cup B_2\cup
 \bigcup_{j=2}^{k-1}\{U_{j,\delta}>0\}.
\]
Letting $g\to\infty$ and then $\delta\downarrow0$ proves
$\PP(B_k)\to0$ for each fixed $k$.\qed

\subsection{Proof of Theorem~\ref{thm:ppp}}

We first identify the unconditional limit. By \eqref{eq:first},
$\sup_g\E\Xi_g(W_M)<\infty$ for every $M$, so the laws of $\Xi_g$
are tight. Pass to a subsequence along which $\Xi_g$ converges in
law to $\Xi$, retaining the index $g$.

Write $C_c$ for the continuous functions of compact support.
For $f\in C_c(E)$ supported in $W_M$,
$|\int f\dd\Xi_g|\le\|f\|_\infty N$.
Proposition~\ref{prop:geometric} and \eqref{eq:first} give
\[
 \E\int f\dd\Xi=\lim_{g\to\infty}\E\int f\dd\Xi_g
               =\int f\dd\Lambda .
\]
The event that two points in the interior of $W_M$, counted with
multiplicity, have an angular gap below $\delta$ at either end is open
in the vague topology. By \eqref{eq:gaps} its probability for $\Xi$
is $O_M(\delta)$. Letting $\delta\downarrow0$ and then $M\to\infty$
excludes almost surely any coincidence in either angular coordinate.

Fix $k\ge2$. For a point measure $\xi$, let $\xi^{[k]}$ count
ordered selections of $k$ distinct atoms, with coincident atoms
distinguished by their labels. Take $f\in C_c(E^k)$ supported in
$W_M^k$ and vanishing whenever a gap in either angular list is
smaller than $\delta$. Put
\[
 Y_g(f)=\sum_{\mathbf h\ \mathrm{geometric}}
                  f(\zeta_g(h_1),\ldots,\zeta_g(h_k)).
\]
Since $f$ vanishes at coincidences, $\int f\dd\xi^{[k]}$ equals
$\int f\dd\xi^{\otimes k}$ and depends continuously on $\xi$.
Along the subsequence,
\[
 \PP\left\{Y_g(f)\ne\int f\dd\Xi_g^{[k]}\right\}
       \le\PP(B_k)\longrightarrow0,\qquad
 Y_g(f)\ \xrightarrow{\mathrm{law}}\ \int f\dd\Xi^{[k]}.
\]
Since $|Y_g(f)|\le\|f\|_\infty N_{k,\delta}$, uniform integrability
from Proposition~\ref{prop:geometric} and \eqref{eq:density} give
\[
 \E\int f\dd\Xi^{[k]}=\lim_{g\to\infty}\E Y_g(f)
                      =\int f\dd\Lambda^{\otimes k}.
\]
Let $d$ be the smallest angular gap in either list of directions.
For any $0\le f\in C_c(E^k)$ apply the identity to
$f\min\{1,(nd-1)_+\}\uparrow f\one_{\{d>0\}}$ as $n\to\infty$.
Both measures vanish on $\{d=0\}$, so monotone convergence gives
$\E\Xi^{[k]}=\Lambda^{\otimes k}$.

For $0\le f\in C_c(E)$ put $v=1-e^{-f}$ and
$F_f(\xi)=\exp(-\int f\dd\xi)$. Expanding the product gives
\[
 \E F_f(\Xi)=\E\prod_{\zeta\in\Xi}(1-v(\zeta))
 =\sum_{k=0}^\infty\frac{(-1)^k}{k!}
   \left(\int v\dd\Lambda\right)^k
 =\E F_f(\mathcal P),
\]
since the expected sum of absolute terms is $\exp(\int v\dd\Lambda)$.
This identifies every subsequential limit.

To pass to the law conditional on $X,y$, we average over translates
of the first frame. For integers $j\ge0$, let $a_j$ be translation by
distance $j$ along the geodesic from $o$ toward angle zero.
Write $\Xi_{g,j}$ for the segment process with $\tilde x$ replaced by
$\tilde x a_j$ and put $m_f=\E F_f(\mathcal P)$. For each integer $n\ge1$,
right invariance of Haar measure gives
\[
 \E[F_f(\Xi_g)\mid X,y]=
 \E\!\left[\frac1n\sum_{j=0}^{n-1}F_f(\Xi_{g,j})\ \middle|\ X,y\right].
\]
Conditional Jensen's inequality gives
\begin{equation}\label{eq:conditional-variance}
 \E\left|\E[F_f(\Xi_g)\mid X,y]-m_f\right|^2
 \le \E\left|\frac1n\sum_{j=0}^{n-1}F_f(\Xi_{g,j})-m_f\right|^2.
\end{equation}
Define the maps $\Phi_j:E\to E$ by
\[
 c_j(\theta)=\cosh j-\sinh j\cos\theta,\qquad
 \Phi_j(s,\theta,\phi)=(s+\log c_j(\theta),a_j^{-1}\theta,\phi),
\]
where $a_j^{-1}$ acts on the boundary circle.
For $\zeta_g(h)=(s,\theta,\phi)$ with $r=L+s>j$, put
$\ell_j=d_{\HH}(o,a_j^{-1}ho)$ and let $\omega_j$ be the angle
at $o$ between $h^{-1}o$ and $h^{-1}a_j o$. The cosine law gives
\[
 \begin{aligned}
 \cosh \ell_j&=\tfrac12e^r c_j(\theta)
                +\tfrac12 e^{-r}(\cosh j+\sinh j\cos\theta),\\
 \sin^2(\omega_j/2)
    &=\frac{\cosh j-\cosh(r-\ell_j)}{2\sinh r\sinh \ell_j}
      =O_j(e^{-2r}).
 \end{aligned}
\]
For fixed $j$, the initial direction of $a_j^{-1}ho$ converges
uniformly to $a_j^{-1}\theta$ by continuity on the closed disk.
Thus $\zeta_g(a_j^{-1}h)=\Phi_j(\zeta_g(h))+o(1)$ uniformly on
compact windows, with angular errors measured on the circle.
Lengths change by at most $j$. If $\supp f\subset W_M$,
\[
 \E|F_f(\Xi_{g,j})-F_{f\circ \Phi_j}(\Xi_g)|
 \le \Lambda_g(W_{M+j})
 \sup_{\zeta_g(h)\in W_{M+j}}
  |f(\zeta_g(a_j^{-1}h))-f(\Phi_j(\zeta_g(h)))|\longrightarrow0.
\]
The boundary derivative $|(a_j^{-1})'(\theta)|=1/c_j(\theta)$
gives $\Lambda\circ\Phi_j^{-1}=\Lambda$ and, by the chain rule,
$\Phi_i\Phi_j=\Phi_{i+j}$.
By boundedness, the $L^1$ estimate and unconditional convergence
of $\Xi_g$, the right side of \eqref{eq:conditional-variance}
tends for fixed $n$ to
\[
 \frac1{n^2}\sum_{i,j=0}^{n-1}
 \Cov(F_{f\circ \Phi_i}(\mathcal P), F_{f\circ \Phi_j}(\mathcal P)).
\]
By the Poisson exponential formula each covariance is
\[
 m_f^2\left(\exp\left\{\int_E v(\zeta)\,
       v(\Phi_{|i-j|}(\zeta))\dd\Lambda(\zeta)\right\}-1\right).
\]
On $W_M\cap \Phi_j^{-1}W_M$, $c_j(\theta)\le e^{2M}$. Since
$c_j(\theta)=e^{-j}+2\sinh j\,\sin^2(\theta/2)$, this gives
\[
 \Lambda(W_M\cap \Phi_j^{-1}W_M)\lesssim_M e^{-j/2}.
\]
Consequently
\[
 \limsup_{g\to\infty}\E\left|\E[F_f(\Xi_g)\mid X,y]-m_f\right|^2
 \lesssim_f\frac{1}{n^2}\sum_{i,j=0}^{n-1}e^{-|i-j|/2}
 \lesssim_f n^{-1}.
\]
Letting $n\to\infty$ gives convergence in $L^2$ for each conditional
Laplace functional.

For $\eps>0$ choose positive integers $q_j$ with
$\sum_{j\ge1}e^j/(2q_j)<\eps$. The set
\[
 K_\eps=\overline{\{\xi:\xi(W_j)\le q_j\text{ for every }j\ge1\}}
\]
is compact by the local count bounds. By \eqref{eq:first}, almost surely
\[
 \PP\{\Xi_g\notin K_\eps\mid X,y\}
 \le\sum_{j\ge1}\frac{\Lambda_g(W_j)}{q_j}
 \le\sum_{j\ge1}\frac{e^j}{2q_j}<\eps .
\]
Thus the conditional laws on the product of the underlying probability
spaces are almost surely uniformly tight. For each $j\ge1$ take
a countable uniformly dense family of nonnegative continuous tests
supported in $W_j$. Every subsequence has a further subsequence on
which, almost surely,
\[
 \E[F_f(\Xi_g)\mid X,y]\longrightarrow \E F_f(\mathcal P)
 \quad\text{for all $f$ in the union of these families}.
\]
By density, every weak limit has the Laplace functional of
$\mathcal P$. This proves \eqref{eq:ppp}. Boundedness gives
convergence in $L^1$ as well, hence the same limit conditional on $X$
by the tower property.

For $H>|s|$ the boundary of $[-H,s]\times S^1\times S^1$ is
$\Lambda$-null. Thus
\[
 \PP\left\{\Xi_g([-H,s]\times S^1\times S^1)=0\mid X,y\right\}
 \pto \exp\left(-\frac{e^s-e^{-H}}4\right).
\]
By \eqref{eq:first}, the conditional probability of a mark below $-H$
is at most $b(L-H)/A\to e^{-H}/4$ for $L>H$. Since $x(o)$ has law
$dA/A$ given $X,y$, letting $H\to\infty$ proves \eqref{eq:void}.\qed

Equation~\eqref{eq:void} gives the distance profile on a scale of
order one about $\log g$. For surfaces with Laplace spectral gap at
least $1/4$, Golubev and Kamber \cite[Theorem~1.2]{GK} proved
concentration within $O(\log\log g)$ of $\operatorname{arcosh}(2g-1)$
for the distance from a basepoint of injectivity radius bounded below
to a uniform point.

\section{From the segment process to the curvature operator}\label{sec:bulk}

To prove Theorem~\ref{thm:mechanism}, we first pass from the
marks in Theorem~\ref{thm:ppp} to the two fields. We then compare
the resolvents by truncating the Green kernel.

\subsection{The fields in a length window}

With the lifts of Lemma~\ref{lem:segment-moments}, the same
$h\in\tilde x^{-1}\Gamma\tilde y$ indexes a segment as its endpoints
move from $(x(o),y(o))$ to $(x(z),y(w))$. Thus
\[
 D_g(z,w)=\min_h\{d_{\HH}(z,hw)-L\},\qquad
 V_g(z,w)=g^2\sum_h G_0(d_{\HH}(z,hw)).
\]
Fix $M>0$. Restricting to marks in $W_M$ gives
$D_g^{(M)},V_g^{(M)}$ here and $D^{(M)},V^{(M)}$ in
\eqref{eq:Vrandom}. In an empty window we set both fields to zero.
For $H>0$ put $C_H=B(o,H)\times B(o,H)$.

\begin{lemma}\label{lem:finite-window}
For every bounded continuous $f$ of the first three variables in \eqref{eq:joint},
\begin{equation}\label{eq:finite-window}
 \E\!\left[f\big(\Xi_g,D_g^{(M)},e^{-V_g^{(M)}}\big)\,\middle|\, X,y\right]
            \pto\E f\big(\mathcal P,D^{(M)},e^{-V^{(M)}}\big).
\end{equation}
\end{lemma}

\begin{proof}
For $h\in G$ with $r=d_{\HH}(o,ho)>0$ write
$\zeta=\zeta_g(h)=(s,\theta,\phi)$, so $r=L+s$. Use upper half-plane coordinates
\[
 Z=\mathrm i\frac{e^{\mathrm i \theta}+z}{e^{\mathrm i \theta}-z},\qquad
 W=\mathrm i\frac{e^{\mathrm i \phi}+w}{e^{\mathrm i \phi}-w}.
\]
Here $\operatorname{Im} Z=p_\theta(z)$ and $\operatorname{Im} W=p_\phi(w)$. The map $h$
takes $W$ to $-e^r/W$ in these charts, so
\[
 \cosh d_{\HH}(z,hw)
 =1+\frac{|ZW+e^r|^2}{2e^r\operatorname{Im} Z\operatorname{Im} W}
 =\frac{e^r}{2p_\theta(z)p_\phi(w)}\big(1+O_H(e^{-r})\big).
\]
The error is uniform in the angles, so
\begin{equation}\label{eq:buse}
 d_{\HH}(z,hw)-L=h_\zeta(z,w)+O_H(e^{-r})
 \qquad ((z,w)\in C_H,\ r\to\infty).
\end{equation}
For each fixed $M>0$, \eqref{eq:green-plane} now gives
\[
 \sup_{\substack{h\in G,\,\zeta_g(h)\in W_M\\(z,w)\in C_H}}
 \left|g^2G_0(d_{\HH}(z,hw))
     -\frac4{3\pi}e^{-2h_\zeta(z,w)}\right|\longrightarrow0.
\]
Almost surely $\mathcal P$ is simple and has no atom on
$\partial W_M$. Vague convergence then matches the finitely many
marks in $W_M$, and the two estimates give uniform convergence on
each $C_H$.

By Theorem~\ref{thm:ppp}, every subsequence has a further one along
which the conditional laws converge weakly almost surely. The extended
continuous mapping theorem on this subsequence gives \eqref{eq:finite-window}.
\end{proof}

\begin{lemma}\label{lem:field-error}
For $H,\eta>0$, the truncation error on $C_H$ satisfies
\[
 \lim_{M\to\infty}\limsup_{g\to\infty}
 \PP\left\{\sup_{C_H}\big(|D_g-D_g^{(M)}|
                 +|e^{-V_g}-e^{-V_g^{(M)}}|\big)>\eta\right\}=0 .
\]
\end{lemma}
\begin{proof}
Take $M>2H$ and $L>M+2H$. For each $h\in\tilde x^{-1}\Gamma\tilde y$
put $s_h=d_{\HH}(o,ho)-L$. The triangle inequality gives
$|d_{\HH}(z,hw)-L-s_h|\le2H$ on $C_H$. Summing over these $h$ using
\eqref{eq:first} and \eqref{eq:green-plane} gives
\begin{align}
 \PP\{\exists\,(s,\theta,\phi)\in\Xi_g:s<-M\mid X,y\}
   &\le b(L-M)/A\lesssim e^{-M},\notag\\
 \E\left[\sup_{C_H}\sum_{h:\,s_h>M}g^2G_0(d_{\HH}(z,hw))
           \ \middle|\ X,y\right]
   &\lesssim_H\int_M^\infty e^{-2s}e^s\dd s=e^{-M}.
       \label{eq:field-tail}
\end{align}
A pole in $C_H$ requires $s_h\le2H-L<-M$. If no mark lies below
$-M$ and $s_h\le M-4H$ for some $h$, then
\[
 d_{\HH}(z,hw)\le L+M-2H<d_{\HH}(z,h'w)
 \quad(s_{h'}>M,\ (z,w)\in C_H).
\]
Thus $D_g=D_g^{(M)}$ on this event. With no mark below $-M$ we also have
\[
 \sup_{C_H}|e^{-V_g}-e^{-V_g^{(M)}}|
 \le\sup_{C_H}\sum_{h:\,s_h>M}g^2G_0(d_{\HH}(z,hw)).
\]
By Theorem~\ref{thm:ppp},
\[
 \PP\{\Xi_g([-M,M-4H]\times S^1\times S^1)=0\mid X,y\}
 \pto\exp\left(-\frac{e^{M-4H}-e^{-M}}4\right).
\]
Averaging this conditional probability and applying Markov's
inequality to \eqref{eq:field-tail} give
\[
 \begin{aligned}
 &\limsup_{g\to\infty}\PP\left\{
 \sup_{C_H}\big(|D_g-D_g^{(M)}|+|e^{-V_g}-e^{-V_g^{(M)}}|\big)
                       >\eta\right\}\\
 &\qquad\lesssim_H (1+\eta^{-1})e^{-M}
       +\exp\left(-\frac{e^{M-4H}-e^{-M}}4\right).
 \end{aligned}
\]
The right side tends to zero as $M\to\infty$.
\end{proof}

\subsection{The limiting fields}

For the limiting process we can remove the window almost surely
and compute the laws of the two fields. For
$\beta=(\theta,\phi)\in S^1\times S^1$ and $u=(z,w)\in\HH^2$ write
\[
 \dd\beta=\frac{\dd\theta}{2\pi}\frac{\dd\phi}{2\pi},
 \qquad p_\beta(u)=p_\theta(z)p_\phi(w).
\]
Fix finitely many $u_j\in\HH^2$, $v_j\in\R$ and $t_j\ge0$.

\begin{lemma}\label{lem:limiting-fields}
Almost surely $(D^{(M)},V^{(M)})\to(D,V)$ locally uniformly as
$M\to\infty$. The finite-dimensional distributions satisfy
\begin{align}
 \PP\{D(u_j)>v_j\ \text{for all }j\}
   &=\exp\left(-\frac14\int\max_j(e^{v_j}p_\beta(u_j))\dd\beta\right),
      \label{eq:joint-void}\\
 \E\exp\left(-\sum_j t_j V(u_j)\right)
   &=\exp\left(-\frac1{\sqrt{12}}\int
                  \sqrt{\sum_j t_j p_\beta(u_j)^2}\dd\beta\right).
      \label{eq:stable}
\end{align}
\end{lemma}

\begin{proof}
By \eqref{eq:intensity},
\[
 \E\#\{(s,\beta)\in\mathcal P:s\le0\}=\frac14,\qquad
 \E\sum_{(s,\beta)\in\mathcal P:\,s>0}e^{-2s}=\frac14 .
\]
Almost surely $\mathcal P$ is nonempty and
$\sum_{(s,\beta)\in\mathcal P}e^{-2s}<\infty$. On $C_H$ we have
$|h_\zeta(u)-s|\le2H$. For any atom with first coordinate $s_0$,
\[
 D(u)=\min_{\zeta\in\mathcal P:\,s\le s_0+4H}h_\zeta(u),\qquad
 \sup_{u\in C_H}e^{-2h_\zeta(u)}\le e^{4H-2s}.
\]
The minimum is over finitely many marks and the bound is summable.
This proves local uniform convergence and continuity, with $0<V<\infty$.

The Poisson void formula gives \eqref{eq:joint-void} since the
excluded marks satisfy
$e^s\le\max_j(e^{v_j}p_\beta(u_j))$.
For \eqref{eq:stable} apply the Poisson exponential formula with
$a=4\sum_j t_jp_\beta(u_j)^2/(3\pi)$ and substitute $v=e^s$.
Integration by parts gives
\[
 \frac14\int_0^\infty(1-e^{-a/v^2})\dd v
 =\frac{\sqrt{\pi a}}4
 =\frac1{\sqrt{12}}\sqrt{\sum_jt_jp_\beta(u_j)^2}.
\]
Since $\int p_\beta(u)\dd\beta=1$, the Laplace transform in
\eqref{eq:stable} at a single site is $e^{-\sqrt{t/12}}$.
The corresponding density is
\begin{equation}\label{eq:Levy}
 \frac{1}{4\sqrt{3\pi}}v^{-3/2}\exp(-1/(48v)),\qquad v>0 .\qedhere
\end{equation}
\end{proof}

Since $e^{h_\zeta(u)}/4=(e^s/4)/p_\beta(u)$ for $\zeta=(s,\beta)$,
the regions where individual atoms attain the minimum are the cells
of the ideal Poisson--Voronoi tessellation of $\HH\times\HH$ with
the sum metric \cite[(2.4) and Proposition~2.2]{DA}.

\subsection{The form domain on the plane}

The first moment in Theorem~\ref{thm:mechanism} is a form value.
For positive self-adjoint $T$ and a unit vector $v\in\Dom(T^{1/2})$,
\[
 \int_0^\infty t\dd\mu(T,v)(t)=\|T^{1/2}v\|^2.
\]
Let $k_z$ be the normalized evaluation vector at $z$ in $H_0$,
so $\psi_{(z,w)}=k_z\otimes\overline{k_w}$ in the product frame.
Put $\rho_0=m/A=3/(4\pi)$ and $V\wedge K=\min\{V,K\}$ for $K>0$.
We first compute the contribution of a single direction to the form.

\begin{lemma}\label{lem:evaluation}
For $z\in\HH$ and $\theta\in S^1$,
\[
 \int_\HH p_\theta(v)^2|k_z(v)|^2\dd A_v=2p_\theta(z)^2 .
\]
Almost surely $q$ is closed and densely defined, $\psi_u\in\Dom q$
for every $u\in\HH^2$, and
\begin{equation}\label{eq:capped}
 (I+T_{V\wedge K})^{-1}\Pi_0\longrightarrow R_V
 \quad\text{strongly as }K\to\infty .
\end{equation}
\end{lemma}

\begin{proof}
For $z=o$, set $t=|v|^2$. The Fourier series of the Poisson kernel
has coefficients $t^{|n|/2}$ up to phase, so its mean square is
$\sum_{n\in\mathbb Z}t^{|n|}=(1+t)/(1-t)$. By \eqref{eq:bergman-plane},
\[
 \int_\HH p_\theta(v)^2|k_o(v)|^2\dd A_v
   =4\pi\rho_0\int_0^1(1-t)^2\frac{1+t}{1-t}\dd t=2.
\]
For an isometry $a$ taking $o$ to $z$,
$p_\theta(av)=p_\theta(z)p_{a^{-1}\theta}(v)$ and
$|k_z(av)|=|k_o(v)|$. The substitution $v\mapsto av$ gives the
integral identity.

For each $H>0$ the product formula for $\psi_u$ gives
\[
 \sup_{u\in C_H}q[\psi_u]
 \lesssim_H\sum_{(s,\beta)\in\mathcal P}e^{-2s}<\infty.
\]
Thus $\Dom q$ contains the span of the evaluation vectors. Its
orthogonal complement is zero, since a tensor orthogonal to all
evaluations vanishes everywhere. Passing to a subsequence converging
almost everywhere gives
\[
 f_n\to f\text{ in }H_0^{(2)},\quad
 \sqrt V f_n\to h\text{ in }L^2(\HH^2)
 \quad\Longrightarrow\quad h=\sqrt V f .
\]
Hence $q$ is closed, and $V>0$ gives $\ker T_V=\{0\}$.

As $K>0$ tends to infinity, the forms with symbols $V\wedge K$ increase to
$q$, so monotone convergence of closed forms gives \eqref{eq:capped}.
Integration gives measurable matrix elements for the bounded
compressions. Polynomial approximation and \eqref{eq:capped} then
give measurable resolvents and vector spectral measures.
\end{proof}

\subsection{Local projections and bounded compressions}

We compare the projections on $X$ and $\HH$ on disks of fixed
radius. Let $\inj(z)$ be the injectivity radius at $z$ and
$\rho(z)=B_X(z,z)$ the diagonal of the projection kernel onto $H_X$.
The distance profile \eqref{eq:void} controls both the thin part and
the deviation of $\rho$ from $\rho_0$.

\begin{lemma}\label{lem:area}
For each fixed $r_*>0$,
\begin{equation}\label{eq:rho}
 \frac{\vol\{\inj\le r_*\}}A\pto0,\qquad
 \frac{\|\rho-\rho_0\|_1}A\pto0 .
\end{equation}
\end{lemma}

Appendix~\ref{sec:balls} proves Lemma~\ref{lem:area}.
Given $X$, the variables $\rho(x(o))$ and
$\rho(y(o))$ are independent, each with mean
$A^{-1}\int_X\rho\dd A=m/A=\rho_0$ by Lemma~\ref{lem:bergman-kernels}.
Expanding the difference of products gives
\begin{equation}\label{eq:weight}
 \E\!\left[\left|\frac{\rho(x(o))\rho(y(o))}{\rho_0^2}-1\right|
           \,\middle|\,X\right]
 \le\frac{2\|\rho-\rho_0\|_1}{m}\pto0 .
\end{equation}

We now cap the rescaled kernel $g^2G_X$ at height $K>0$ and omit the
diagonal term of \eqref{eq:form}. Write $\Pi_g=J_gJ_g^*$ and let $M_v$ denote
multiplication by $v$. Choose the phases of the evaluation vectors
using the frames defining $J_g$. Put
\[
 A_g=g^2S_X,\qquad B_{g,K}=T_{g^2G_X\wedge K},\qquad
 v_{g,K}=V_g\wedge K .
\]

Strong convergence of the projections lets us pass from the
capped field to its compression.

\begin{lemma}\label{lem:bounded-compressions}
For each $f\in L^2(\HH^2)$,
\begin{equation}\label{eq:projection}
 \Pi_g f\pto\Pi_0 f,\qquad J_g\psi_g\pto\psi
 \quad\text{in }L^2(\HH^2).
\end{equation}
The bounded compressions satisfy
\begin{align}
 J_gB_{g,K}J_g^*&=\Pi_gM_{v_{g,K}}\Pi_g,\notag\\
 J_g(I+B_{g,K})^{-1}J_g^*&=(I+\Pi_gM_{v_{g,K}}\Pi_g)^{-1}\Pi_g.
       \label{eq:compressed}
\end{align}
Both right sides are strongly continuous in $(\Pi_g,e^{-V_g})$
for strong convergence of projections and local uniform convergence
of fields.
\end{lemma}

\begin{proof}
In local marked charts choose lifts of the frames and a local
orthonormal basis of $H_X$. The Dirichlet domain
\[
 F_x=\{z\in\HH:d_{\HH}(o,z)=d_X(x(o),x(z))\}
\]
is given by countably many distance inequalities and has null
boundary, and likewise for $F_y$. Integration in these coordinates
and finite-dimensional spectral calculus give measurable matrix
elements independent of the marking.

By \eqref{eq:rho}, $\min(\inj(x(o)),\inj(y(o)))\to\infty$ in
probability. Thus $\PP\{C_H\subset F_x\times F_y\}\to1$ for fixed
$H$. Applying \eqref{eq:kernel-local} in each factor gives,
for compactly supported $f,h$ in $L^2(\HH^2)$,
\[
 \langle\Pi_g f,h\rangle\pto\langle\Pi_0 f,h\rangle,\qquad
 \langle J_ge_{x(o),y(o)},h\rangle\pto\langle e_{o,o},h\rangle .
\]
Since
\[
 \|\Pi_g\|\le1,\qquad
 \|J_ge_{x(o),y(o)}\|^2=\rho(x(o))\rho(y(o))\pto\rho_0^2=\|e_{o,o}\|^2,
\]
both limits extend by density to all $f,h\in L^2(\HH^2)$.
Together with $\|\Pi_g f\|^2=\langle\Pi_g f,f\rangle$ this gives
\eqref{eq:projection}.

Extension by zero gives the first identity in \eqref{eq:compressed}.
Inverting on the range of $\Pi_g$ gives the second. The map
$t\mapsto\min(-\log t,K)$ extends continuously to $[0,1]$ with
value $K$ at zero and takes $e^{-V_g}$ to $v_{g,K}$.

If $0\le v_n,v\le K$ and $v_n\to v$ locally uniformly, then
\[
 \|(M_{v_n}-M_v)f\|_2
 \le\|v_n-v\|_{L^\infty(C_H)}\|f\|_2
       +K\|\one_{C_H^c}f\|_2\longrightarrow0
\]
by letting $n\to\infty$ and then $H\to\infty$.
Products are strongly continuous on norm-bounded sets. For bounded
positive operators $T,U$, continuity of the resolvent follows from
\[
 (I+T)^{-1}-(I+U)^{-1}=(I+T)^{-1}(U-T)(I+U)^{-1}.\qedhere
\]
\end{proof}

\subsection{Removing the truncation}

To estimate the truncation error, we split \eqref{eq:form} by segment
length. For an interval $J\subset[0,\infty)$ put
\[
 G_X^J(z,w)=\sum_{\gamma:z\to w,\ \ell(\gamma)\in J}G_0(\ell(\gamma)).
\]
For $0\le M\le R$ write $e^{2R}S_X=E_-+Q_{R,M}+E_+$, where
\begin{equation}\label{eq:split}
 \begin{aligned}
 E_-&=e^{2R}\big(\delta_X^*P_X\delta_X+T_{G_X^{[0,R-M)}}\big),\\
 Q_{R,M}&=e^{2R}T_{G_X^{[R-M,R+M]}},\qquad
 E_+=e^{2R}T_{G_X^{(R+M,\infty)}} .
 \end{aligned}
\end{equation}

We estimate $E_-$ and $E_+$ on surfaces where the shortest closed
geodesic has length $\sys(X)$ bounded away from zero.
By Mirzakhani's estimate \cite[Theorem~4.2]{Mir13},
\begin{equation}\label{eq:thick}
 \lim_{\eps\downarrow0}\limsup_{g\to\infty}
        \PP\{\sys(X_g)<\eps\}=0 .
\end{equation}

For $R=L$, define the errors in the operator and its resolvent by
\[
 E_{g,K}=A_g-B_{g,K}\ge0,\qquad
 0\le\Delta_{g,K}=(I+B_{g,K})^{-1}-(I+A_g)^{-1}\le I.
\]

We control the first moment at $\psi_g$ and use the normalized
trace of $\Delta_{g,K}$ to estimate its action on local test functions.
Fix a compactly supported $f\in L^2(\HH^2)$.

\begin{lemma}\label{lem:truncation}
For every $\eta>0$,
\begin{equation}\label{eq:res-trace}
 \lim_{K\to\infty}\limsup_{g\to\infty}
 \PP\left\{\langle E_{g,K}\psi_g,\psi_g\rangle+
                \frac{\tr\Delta_{g,K}}{m^2}>\eta\right\}=0 .
\end{equation}
Moreover,
\[
 \lim_{K\to\infty}\limsup_{g\to\infty}
        \E\|J_g\Delta_{g,K}J_g^*f\|^2=0 .
\]
\end{lemma}

\begin{proof}
Fix $M>0$. In \eqref{eq:split} take $R=L\ge M$ and put
$U_0=g^2G_X^{[L-M,L+M]}$.
For nonnegative $a,b,c$ the inequality
$(a+b+c-K)_+\le a+(b-K)_++c$ gives
\begin{equation}\label{eq:three}
 0\le E_{g,K}\le E_-+T_{(U_0-K)_+}+E_+ .
\end{equation}
Fix $\eps>0$ and $1/4<\alpha<1/2$, put $\kappa=1-2\alpha$ and
write $e_g=e_{x(o),y(o)}$. On $\{\sys(X)\ge\eps\}$,
Lemma~\ref{lem:short} and \eqref{eq:evaluation-resolution}
bound the two outer terms of \eqref{eq:three} by
\begin{align*}
 \E[\langle E_-e_g,e_g\rangle^\alpha\mid X]
   &=\frac{1}{A^2}\int_{X^2}
       \langle E_-e_{z,w},e_{z,w}\rangle^\alpha\dd A_z\dd A_w\\
   &\lesssim_{\eps,\alpha} g^{-\kappa}+e^{-\kappa M},\\
 \E[\langle E_+e_g,e_g\rangle\mid X]
   &=A^{-2}\tr E_+\lesssim_\eps e^{-M}.
\end{align*}
For the middle term recall $N=\Xi_g(W_M)$ from Section~\ref{sec:arcs}.
By \eqref{eq:green-plane}, there is a constant $c_M>0$ such that
for all large $g$,
\[
 U_0(x(o),y(o))=V_g^{(M)}(o,o)\le c_M N .
\]
Using the trace formula in Lemma~\ref{lem:evaluation-bounds}
and $\|\rho\|_\infty\lesssim_\eps1$ on $\{\sys(X)\ge\eps\}$ gives
\[
 \E[\langle T_{(U_0-K)_+}e_g,e_g\rangle\mid X]
   = A^{-2}\tr T_{(U_0-K)_+}
   \lesssim_\eps c_M\E[(N-K/c_M)_+\mid X].
\]
Integrating over $X$ and applying Markov's inequality gives, for $\eta>0$,
\[
 \begin{aligned}
 &\PP\{\langle E_{g,K}e_g,e_g\rangle>\eta,\ \sys(X)\ge\eps\}\\
 &\quad\lesssim_{\eps,\alpha}
   \eta^{-\alpha}(g^{-\kappa}+e^{-\kappa M})+\eta^{-1}e^{-M}
   +\eta^{-1}c_M\E[(N-K/c_M)_+] .
 \end{aligned}
\]
For fixed $M$, Proposition~\ref{prop:geometric} gives
\[
 \lim_{K\to\infty}\limsup_{g\to\infty}\E[(N-K/c_M)_+]=0
\]
by uniform integrability. Take the limits in the order
$g\to\infty$, $K\to\infty$, $M\to\infty$, $\eps\downarrow0$.
Equation~\eqref{eq:thick} and $\|e_g\|^2\pto\rho_0^2$ give the
form estimate at $\psi_g$.

Put $Q=(I+B_{g,K})^{-1}$ and $\chi(t)=t/(1+t)$. Then
\[
 \begin{aligned}
 I+A_g&=Q^{-1/2}(I+Q^{1/2}E_{g,K}Q^{1/2})Q^{-1/2},\\
 \Delta_{g,K}&=Q^{1/2}\chi(Q^{1/2}E_{g,K}Q^{1/2})Q^{1/2}.
 \end{aligned}
\]
Since $Q\le I$, the matrix $C=E_{g,K}^{1/2}Q^{1/2}$ satisfies
$CC^*\le E_{g,K}$. The equality of the spectra of $C^*C$ and $CC^*$
and the min--max principle give
\[
 \tr\Delta_{g,K}
 \le\tr\chi(Q^{1/2}E_{g,K}Q^{1/2})
 =\tr\chi(E_{g,K}^{1/2}QE_{g,K}^{1/2})\le\tr\chi(E_{g,K}).
\]
Concavity of $\chi$, \eqref{eq:evaluation-resolution} and
\eqref{eq:weight} give
\begin{align*}
 \frac{\tr\chi(E_{g,K})}{m^2}
 &\le \E\!\left[
  \frac{\rho(x(o))\rho(y(o))}{\rho_0^2}
   \chi(\langle E_{g,K}\psi_g,\psi_g\rangle)\ \middle|\ X\right]\\
 &\le \E[\chi(\langle E_{g,K}\psi_g,\psi_g\rangle)\mid X]
                  +\frac{2\|\rho-\rho_0\|_1}{m}.
\end{align*}
For every $\eta>0$,
\[
 \E\chi(\langle E_{g,K}\psi_g,\psi_g\rangle)
 \le \eta+\PP\{\langle E_{g,K}\psi_g,\psi_g\rangle>\eta\}.
\]
The form estimate, Markov's inequality and \eqref{eq:rho}
give \eqref{eq:res-trace}.

Since $\Delta_{g,K}$ depends only on $X$, we can average over both
frames. For each $u=(z,w)$, right invariance gives
$\Law((x(z),y(w))\mid X)=(dA/A)^{\otimes2}$. Thus
\[
 \E[\|\Delta_{g,K}e_{x(z),y(w)}\|^2\mid X]
 =A^{-2}\tr\Delta_{g,K}^2\le A^{-2}\tr\Delta_{g,K}.
\]
In the lifted frames, for every compactly supported $f\in L^2(\HH^2)$,
\[
 J_g^*f=\int_{F_x\times F_y} f(z,w)e_{x(z),y(w)}\dd A_z\dd A_w .
\]
Cauchy--Schwarz with weight $|f|$ and enlargement to the whole
product give
\begin{align}
 \E[\|J_g\Delta_{g,K}J_g^*f\|^2\mid X]
 &\le \|f\|_1\int_{\HH^2}|f(u)|\,
       \E[\|\Delta_{g,K}e_{x(z),y(w)}\|^2\mid X]\dd A_z\dd A_w\notag\\
 &\le \rho_0^2\|f\|_1^2\,\frac{\tr\Delta_{g,K}}{m^2}.
       \label{eq:local-res}
\end{align}
By \eqref{eq:res-trace} and $0\le\Delta_{g,K}\le I$,
\[
 \lim_{K\to\infty}\limsup_{g\to\infty}
 \E\frac{\tr\Delta_{g,K}}{m^2}=0.
\]
Taking expectations in \eqref{eq:local-res} proves the last assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mechanism}}

We remove the length and height cutoffs in turn. For random elements
$Y_{g,n},Y_g,Y^{(n)},Y$ in a separable metric space with metric $d$,
suppose that for every bounded continuous $f$,
\[
 \E[f(Y_{g,n})\mid X,y]\pto\E f(Y^{(n)})\quad(n\text{ fixed}),\qquad
 Y^{(n)}\xrightarrow{\mathrm{law}}Y\quad(n\to\infty).
\]
If $|f|\le1$ and $f$ is $1$-Lipschitz, then for $\eta>0$,
\[
 \left|\E[f(Y_g)-f(Y_{g,n})\mid X,y]\right|
 \le\eta+2\PP\{d(Y_{g,n},Y_g)>\eta\mid X,y\}.
\]
Markov's inequality and the triangle inequality give
\begin{equation}\label{eq:approx}
 \begin{aligned}
 &\lim_{n\to\infty}\limsup_{g\to\infty}
 \PP\{d(Y_{g,n},Y_g)>\eta\}=0\quad(\eta>0)\\
 &\hspace{20mm}\Longrightarrow\quad\E[f(Y_g)\mid X,y]\pto\E f(Y).
 \end{aligned}
\end{equation}
The conclusion extends to every bounded continuous $f$ by a
countable convergence-determining family of bounded Lipschitz
functions and the subsequence criterion.

Apply \eqref{eq:approx} with $n=M$ using
Lemmas~\ref{lem:finite-window}--\ref{lem:limiting-fields}.
For every bounded continuous $f$ on the resulting product space,
\[
 \E[f(\Xi_g,D_g,e^{-V_g})\mid X,y]
       \pto\E f(\mathcal P,D,e^{-V}).
\]
For fixed $K$, adjoin the coordinates
\[
 J_g(I+B_{g,K})^{-1}J_g^*,\qquad J_g\psi_g,\qquad
 \langle B_{g,K}\psi_g,\psi_g\rangle .
\]
Their limits, jointly with the process and the fields, are
\[
 (I+T_{V\wedge K})^{-1}\Pi_0,\qquad\psi,\qquad
                 \langle T_{V\wedge K}\psi,\psi\rangle .
\]
To see this, take $(f_j)_{j\ge1}$ compactly supported and dense in
the unit ball of $L^2(\HH^2)$. On positive contractions use the
metric
\[
 d(S,T)=\sum_{j\ge1}2^{-j}\min\{1,\|(S-T)f_j\|\}.
\]
For every $\eta>0$, \eqref{eq:projection} gives
\[
 \PP\{d(\Pi_g,\Pi_0)+\|J_g\psi_g-\psi\|>\eta\mid X,y\}\pto0
\]
by taking expectations and applying Markov's inequality.
The claim follows from Lemma~\ref{lem:bounded-compressions}
and continuity of the inner product.

For the resolvent error, Cauchy--Schwarz gives
\[
 \E d\big(J_g(I+B_{g,K})^{-1}J_g^*,R_g\big)
 \le\sum_{i=1}^j2^{-i}\big(\E\|J_g\Delta_{g,K}J_g^*f_i\|^2\big)^{1/2}
    +2^{-j}.
\]
Apply Lemma~\ref{lem:truncation}, letting $g\to\infty$, $K\to\infty$
and then $j\to\infty$. Markov's inequality gives the approximation
in \eqref{eq:approx} for the resolvent, and \eqref{eq:res-trace}
gives it for the first moment. On the plane,
Lemma~\ref{lem:evaluation} gives \eqref{eq:capped} and
\[
 \langle T_{V\wedge K}\psi,\psi\rangle\uparrow q[\psi]
 =\frac4{3\pi}\sum_{(s,\beta)\in\mathcal P}e^{-2s}\cdot 2^2=4V(o,o).
\]
Applying \eqref{eq:approx} with $n=K$ now gives, for every
bounded continuous $f$ on the enlarged product space,
\[
 \begin{aligned}
 &\E\!\left[f\big(\Xi_g,D_g,e^{-V_g},R_g,J_g\psi_g,
            \langle A_g\psi_g,\psi_g\rangle\big)\,\middle|\,X,y\right]\\
 &\hspace{18mm}\pto\E f\big(\mathcal P,D,e^{-V},R_V,\psi,4V(o,o)\big).
 \end{aligned}
\]
Since $e^{-V(o,o)}>0$ almost surely, we may take the logarithm
of the third coordinate at $(o,o)$. Averaging the conditional
laws then yields \eqref{eq:root-moment} from
\[
 \langle A_g\psi_g,\psi_g\rangle-4V_g(o,o)
            \ \xrightarrow{\mathrm{law}}\ 4V(o,o)-4V(o,o)=0 .
\]

It remains to recover the spectral measure from the resolvent.
Put $h(\lambda)=(1+\lambda)^{-1}$ for $\lambda\ge0$. Spectral calculus gives
\[
 h_*\mu(A_g,\psi_g)=\mu(R_g,J_g\psi_g),\qquad
 h_*\mu(T_V,\psi)=\mu(R_V,\psi).
\]
For a polynomial $p$, $(T,v)\mapsto\langle p(T)v,v\rangle$ is
continuous for strong convergence of positive contractions and norm
convergence of unit vectors. By polynomial approximation on $[0,1]$,
$(T,v)\mapsto\mu(T,v)$ is weakly continuous. We may therefore
adjoin $h_*\mu(A_g,\psi_g)$ to the preceding conditional limit.

Since $\psi\in H_0^{(2)}$ and $(I+T_V)^{-1}$ is injective there,
$\mu(R_V,\psi)(\{0\})=0$. The inverse $t\mapsto t^{-1}-1$ is
continuous off zero. The mapping theorem thus recovers the original
spectral measures in the weak topology, jointly with their first moments.

The $1$-Wasserstein topology is the relative topology under the embedding
\[
 \mu\longmapsto\left(\mu,\int_0^\infty t\dd\mu(t)\right),
\]
with the weak topology in the first coordinate. Along a further
subsequence of any subsequence, the joint conditional laws converge
weakly almost surely. The measure and moment coordinates lie in the image
almost surely before and after passage to the limit. The open-set
inequality in the relative topology now gives \eqref{eq:joint}.\qed

\section{Recovering the marked segments}\label{sec:recovery}

Theorem~\ref{thm:mechanism} expresses the two limiting fields
in terms of the same marks. We first ask what the value of $D$
at one point tells us about $V$ there.

\subsection{The Green field given the first arrival}\label{sec:first-arrival}

By \eqref{eq:intensity}, the change of variables $r=e^s/4$ gives
$\dd\Lambda=\dd r\dd\beta$. The ordered times $r_1<r_2<\cdots$
form a rate-one Poisson process. Conditional on the times, the
angular pairs are independent and uniform.

At $u\in\HH^2$, $e^{D(u)}/4$ is the first arrival after displacement.
Let $(\tilde r_j)_{j\ge1}$ be the arrival times of an independent
rate-one Poisson process.

\begin{lemma}\label{lem:conditional-field}
For $a>0$, the conditional law of $V(u)$ is given by
\[
 \Law\big(V(u)\mid D(u)=\log(4a)\big)
 =\Law\left(\frac1{12\pi}\left(a^{-2}
              +\sum_{j\ge1}(a+\tilde r_j)^{-2}\right)\right),
\]
with conditional moments
\begin{equation}\label{eq:condvar}
 \begin{aligned}
 \E[V(u)\mid D(u)=\log(4a)]&=\frac{a^{-2}+a^{-1}}{12\pi},\\
 \Var(V(u)\mid D(u)=\log(4a))&=\frac1{432\pi^2a^3}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The map
\[
 \zeta=(s,\beta)\longmapsto \frac{e^{h_\zeta(u)}}4
                        =\frac{e^s}{4p_\beta(u)}
\]
sends $\mathcal P$ to a Poisson process on $(0,\infty)$. Its mean
count on $(0,t]$ is
\[
 \int\!\int_{-\infty}^{\log(4t p_\beta(u))}
       \frac{e^s}4\dd s\dd\beta=t\int p_\beta(u)\dd\beta=t .
\]
Thus the image has rate one. By \eqref{eq:Vrandom},
\[
 (D(u),V(u))\ \stackrel{\mathrm{law}}{=}\ (D(o,o),V(o,o))
 =\left(\log(4r_1),\,\frac1{12\pi}\sum_{j\ge1}r_j^{-2}\right).
\]
Given $r_1=a$, the remaining arrivals have the law of
$(a+\tilde r_j)_{j\ge1}$ by independence of the interarrival times.
The Poisson moment formulas now give
\begin{align*}
 \E\sum_{j\ge1}(a+\tilde r_j)^{-2}
   &=\int_a^\infty t^{-2}\dd t=a^{-1},\\
 \Var\left(\sum_{j\ge1}(a+\tilde r_j)^{-2}\right)
   &=\int_a^\infty t^{-4}\dd t=\frac1{3a^3}.
\end{align*}
Substitution gives \eqref{eq:condvar}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:recovery}}

To recover a mark from the full field, follow the rays $u_r$
of Section~\ref{sec:rays}. By \eqref{eq:intensity} and the proof of
Lemma~\ref{lem:limiting-fields}, almost surely $\mathcal P$ is
nonempty, its angular pairs are distinct and
$\sum_{(s,\beta)\in\mathcal P}e^{-2s}<\infty$.
Fix such a configuration. For $\theta,\theta'\in S^1$,
\begin{equation}\label{eq:radial}
 e^{-r}p_{\theta'}(z_r(\theta))
  =\frac{2e^{-2r}}{1-\cos(\theta-\theta')
               +e^{-2r}(1+\cos(\theta-\theta'))}
  \longrightarrow\one_{\{\theta=\theta'\}} .
\end{equation}
For a fixed pair $(\theta,\phi)$ and $\zeta=(s,\theta',\phi')$ put
\[
 a_\zeta(r)=e^{-2r}p_{\theta'}(z_r(\theta))p_{\phi'}(z_r(\phi)).
\]
By \eqref{eq:radial}, $0<a_\zeta(r)\le1$. If the two pairs
agree, $a_\zeta(r)=1$ for all $r$. Otherwise $a_\zeta(r)\to0$.

By \eqref{eq:Vrandom},
\[
 D(u_r)+2r=\min_\zeta\{s-\log a_\zeta(r)\},\qquad
 e^{-4r}V(u_r)=\frac4{3\pi}\sum_\zeta e^{-2s}a_\zeta(r)^2.
\]
For each $b\in\R$,
\[
 \#\{\zeta:s\le b\}\le e^{2b}\sum_\zeta e^{-2s}<\infty,\qquad
 s-\log a_\zeta(r)\ge s .
\]
Only these finitely many marks can give $D(u_r)+2r\le b$.
By \eqref{eq:radial} each of their terms tends to infinity unless
the angles agree. Taking $b=s(\theta,\phi)<\infty$ proves eventual
uniqueness and equality. If the pair is absent, $D(u_r)+2r$ eventually
exceeds each $b\in\R$. Dominated convergence gives
\[
 \lim_{r\to\infty}\sum_\zeta e^{-2s}a_\zeta(r)^2
 =\sum_\zeta e^{-2s}\one_{\{(\theta',\phi')=(\theta,\phi)\}}
 =e^{-2s(\theta,\phi)}.
\]
This proves \eqref{eq:recover} simultaneously for all angular pairs.

To recover $V$ from $R_V$, fix $u=(z,w)$. Tonelli's theorem and
Lemma~\ref{lem:evaluation}
give
\begin{align*}
 \|T_V^{1/2}\psi_u\|^2
 &=\frac4{3\pi}\sum_{(s,\theta',\phi')\in\mathcal P}e^{-2s}
    \int_\HH p_{\theta'}(v)^2|k_z(v)|^2\dd A_v
    \int_\HH p_{\phi'}(v')^2|k_w(v')|^2\dd A_{v'}\\
 &=\frac{16}{3\pi}\sum_{(s,\theta',\phi')\in\mathcal P}
          e^{-2s}p_{\theta'}(z)^2p_{\phi'}(w)^2=4V(u).
\end{align*}
Set $f_n(0)=n$ and $f_n(t)=\min(t^{-1}-1,n)$ for $0<t\le1$.
By monotone convergence for the spectral measure of $R_V$ at $\psi_u$,
\[
 4V(u)=\lim_{n\to\infty}
            \langle f_n(R_V)\psi_u,\psi_u\rangle .
\]
Each $f_n$ is continuous on $[0,1]$. In fixed coordinates, $R_V$
therefore determines $V$ measurably on a countable dense set and
hence, by continuity, on $\HH^2$.

For measurability of the inverse maps, write $\zeta=(s,\beta)$,
$\zeta'=(s',\beta')$ and recall the factorial measure $\xi^{[2]}$
from the proof of Theorem~\ref{thm:ppp}. The configurations used
above are exactly the locally finite point measures $\xi$ satisfying
\[
 0<\int_E e^{-2s}\dd\xi<\infty,\qquad
 \int_{W_n^2}\one_{\{\beta=\beta'\}}\,
    \xi^{[2]}(d\zeta\,d\zeta')=0\quad(n\ge1).
\]
These conditions are measurable by restriction to integer windows.
As in Lemma~\ref{lem:limiting-fields}, the truncated fields converge
locally uniformly. Evaluation on a countable dense set therefore gives
two measurable maps into $C(\HH^2)$ with the compact-open topology.
Both are injective by \eqref{eq:recover}, so the Lusin--Souslin theorem
gives measurable inverses on their images.

Finally, for fixed $u$ take $a=e^s/4$ in Lemma~\ref{lem:conditional-field}.
Equation~\eqref{eq:condvar} gives
\[
 \Var(V(u)\mid D(u)=s)=\frac{1}{432\pi^2(e^s/4)^3}
                     =\frac{4e^{-3s}}{27\pi^2}.\tag*{\qedsymbol}
\]

\section{Eigenvalue counts and the moment transition}\label{sec:spectrum}

We now pass from the local spectral measure in
Theorem~\ref{thm:mechanism} to the full spectrum of $S_X$.
Which eigenvalues carry most of the trace, and how does the answer
change for other powers? List the eigenvalues $s_j=s_j(X)$ with
multiplicity and set, for $t\ge0$ and $p>0$,
\[
 s_1(X)\ge\cdots\ge s_{m^2}(X)>0,\qquad
 N_X(t)=\#\{j:s_j(X)>t\},\qquad
 Z_X(p)=\sum_{j=1}^{m^2}s_j(X)^p .
\]
When $g$ varies, an index $j=j(g)$ is understood to be deterministic.

\subsection{The bulk distribution}

At scale $g^{-2}$ we compare the empirical distribution with the
mean spectral measure at $\psi$. For $f\in C_b([0,\infty))$ put
\begin{equation}\label{eq:nu}
 \int f\dd\nu=\E\langle f(T_V)\psi,\psi\rangle,\qquad
 \nu_g=m^{-2}\sum_{j=1}^{m^2}\delta_{g^2s_j(X_g)} .
\end{equation}
Set $F(v)=\nu((v,\infty))$, $\cstar=\sqrt{12/\pi}$ and
$q_a=\inf\{v\ge0:F(v)\le a\}$ for $0<a<1$.
We use the weak topology on probability measures.

\begin{proposition}\label{prop:bulk}
The measure $\nu$ has a bounded density and support $[0,\infty)$.
As $g\to\infty$,
\begin{equation}\label{eq:bulk}
 \nu_g\pto\nu,\qquad
 \sup_{v\ge0}\left|m^{-2}N_{X_g}(v/g^2)-F(v)\right|\pto0 .
\end{equation}
If $j/m^2\to a\in(0,1)$, then $g^2s_j(X_g)\pto q_a$.
Moreover,
\begin{equation}\label{eq:distinction}
 \lim_{v\to\infty}\sqrt v\,F(v)=\frac{\cstar}{9},
 \qquad
 \lim_{v\to\infty}\frac{F(v)}{\PP\{V(o,o)>v\}}=\frac43 .
\end{equation}
\end{proposition}

\begin{proof}
Since $\|e_{z,w}\|^2=\rho(z)\rho(w)$, the resolution of the
identity \eqref{eq:evaluation-resolution} gives for bounded continuous $f$
\[
 \int f\dd\nu_g=
 \E\!\left[
   \frac{\rho(x(o))\rho(y(o))}{\rho_0^2}
     \int f\dd\mu(g^2 S_X,\psi_g)\ \middle|\ X\right].
\]
By \eqref{eq:weight}, the error in dropping the weight is at most
$2\|f\|_\infty\|\rho-\rho_0\|_1/m\pto0$.
Apply Theorem~\ref{thm:mechanism} to the bounded continuous map
$\mu\mapsto\int f\dd\mu$. Conditional Jensen's inequality and
boundedness give
\[
 \begin{aligned}
 &\E\left|\E\!\left[\int f\dd\mu(g^2S_X,\psi_g)\mid X\right]
                       -\int f\dd\nu\right|\\
 &\quad\le\E\left|\E\!\left[\int f\dd\mu(g^2S_X,\psi_g)\mid X,y\right]
                       -\int f\dd\nu\right|\longrightarrow0.
 \end{aligned}
\]
Thus $\int f\dd\nu_g\pto\int f\dd\nu$. A countable
convergence-determining family gives the first limit in \eqref{eq:bulk}.

Lemma~\ref{lem:poissonlaw} gives the density, the support and
\eqref{eq:distinction}. Hence $F$ is continuous and strictly
decreasing from one to zero. Given $\eta>0$, choose
$0=v_0<\cdots<v_n$ with $F(v_n)<\eta$ and
$F(v_i)-F(v_{i+1})<\eta$ for $0\le i<n$. Monotonicity gives
\[
 \sup_{v\ge0}|\nu_g((v,\infty))-F(v)|
 \le \eta+\max_{0\le i\le n}|\nu_g((v_i,\infty))-F(v_i)|.
\]
Since $\nu$ has no atoms, the maximum tends to zero in probability.
Letting $\eta\downarrow0$ proves the second limit in \eqref{eq:bulk}.
For $0<\delta<q_a$ the inequalities
$F(q_a+\delta)<a<F(q_a-\delta)$ imply
\[
 \PP\{N_X((q_a+\delta)/g^2)<j
              \le N_X((q_a-\delta)/g^2)\}\longrightarrow 1.
\]
This places $g^2s_j$ in $(q_a-\delta,q_a+\delta]$ with
probability tending to one.
\end{proof}

The weak limit alone cannot account for the trace.
Indeed, \eqref{eq:coherent} and \eqref{eq:stable} give
\[
 \int t\dd\mu(T_V,\psi)(t)=4V(o,o),\qquad
 \int v\dd\nu(v)=4\E V(o,o)
 =4\lim_{t\downarrow0}\frac{1-e^{-\sqrt{t/12}}}{t}=\infty.
\]

The first moment at $\psi$ depends only on the lengths, whereas
the local spectral measure also depends on the angles
by \eqref{eq:angular-variance}. For the tail of the first moment,
\eqref{eq:distinction} and \eqref{eq:Levy} give
\[
 \lim_{v\to\infty}\frac{F(v)}
      {\PP\{\|T_V^{1/2}\psi\|^2>v\}}
 =\lim_{v\to\infty}\frac{F(v)}{\PP\{V(o,o)>v/4\}}
 =\frac23.
\]

\subsection{Counting at intermediate thresholds}\label{sec:thresholds}

For $t_g\to0$ with $g^2t_g\to\infty$, \eqref{eq:distinction} gives
\[
 m^2F(g^2t_g)\sim\cstar g/\sqrt{t_g}=o(m^2).
\]
At these thresholds \eqref{eq:bulk} gives no relative error bound.
Write $t=e^{-2R}$. For deterministic $a_g,b_g\to\infty$
with $a_g+b_g\le L$, let $I_g=[a_g,L-b_g]$.
We first bound the count on each fixed thick part and then obtain
its asymptotic value uniformly on $I_g$.

\begin{proposition}\label{prop:count}
For $\sys(X)\ge\eps>0$,
\begin{align}
 N_X(t)&\lesssim_\eps g\,t^{-1/2} &&(t>0),\label{eq:weak}\\
 Z_X(p)&\asymp_{\eps,p}g &&(p>1/2).\label{eq:comparable}
\end{align}
For the random surface,
\begin{equation}\label{eq:window}
 \sup_{R\in I_g}\left|
      \frac{N_{X_g}(e^{-2R})}{ge^R}-\cstar\right|\pto0 .
\end{equation}
If $j/g\to\infty$ and $j/g^2\to0$, then
$s_j(X_g)(j/g)^2\pto12/\pi$.
\end{proposition}

Replacing segment lengths by distances in \eqref{eq:window}
requires a bound on pairs with multiple lifts. With $n_T$ as in
Section~\ref{sec:arcs}, put
\[
 M_T=\int_{X^2}n_T\one_{\{n_T\ge2\}}\dd A_z\dd A_w .
\]

\begin{lemma}\label{lem:multi}
For every fixed $c\ge0$,
\begin{equation}\label{eq:multi}
 \sup_{R\in I_g}\frac{M_{R+c}}{Ae^R}\pto0 .
\end{equation}
\end{lemma}

Appendix~\ref{sec:multi} proves Lemma~\ref{lem:multi} using the
area deficit in \eqref{eq:deficit}.

\begin{proof}[\upshape\bfseries Proof of Proposition~\ref{prop:count}]
Use the decomposition $e^{2R}S_X=E_-+Q_{R,M}+E_+$ in
\eqref{eq:split}, with $0\le M\le R$.
Write $N(T;t)$ for the number of eigenvalues of a finite-dimensional
self-adjoint $T$ strictly above $t$. Fix $1/4<\alpha<1/2$ and let
$\kappa=1-2\alpha$. On $\{\sys(X)\ge\eps\}$, Lemma~\ref{lem:short}
gives for $\eta>0$
\begin{align}
 \frac{N(E_-;\eta)}{Ae^R}
 &\le \frac{\tr E_-^\alpha}{\eta^\alpha Ae^R}
 \lesssim_{\eps,\alpha}\eta^{-\alpha}(e^{-\kappa R}+e^{-\kappa M}),
 \notag\\
 \frac{N(E_+;\eta)}{Ae^R}
 &\le \frac{\tr E_+}{\eta Ae^R}\lesssim_\eps\eta^{-1}e^{-M}.
 \label{eq:count-errors}
\end{align}
For $0<t\le1$ take $R=-\tfrac12\log t$ and $M=0$. Distance spheres
in the cover have zero area, so $Q_{R,0}=0$. The min--max principle gives
\[
 N_X(t)\le N(E_-;1/2)+N(E_+;1/2)\lesssim_\eps Ae^R
 \lesssim_\eps g/\sqrt t .
\]
For $t>1$ use $N_X(t)\le t^{-1}\tr S_X$ and \eqref{eq:norm}.

Since $P_X1=1$ and $P_X$ is positive, projection of $\rho$ onto
constants gives
\[
 \tr S_X\ge\tr T_{G_X}=\langle P_X\rho,\rho\rangle
       \ge\frac1A\left(\int_X\rho\dd A\right)^2
       =\frac{m^2}{A}\ge\frac9{8\pi}g .
\]
With $C_\eps$ the constant in \eqref{eq:weak}, for $t>0$,
\[
 \sum_{s_j\le t}s_j\le\int_0^t N_X(v)\dd v
                        \le 2C_\eps g\sqrt t .
\]
Choose $t_\eps>0$ so that $2C_\eps\sqrt{t_\eps}\le9/(16\pi)$.
It follows that $\|S_X\|N_X(t_\eps)\ge9g/(16\pi)$, hence
$N_X(t_\eps)\gtrsim_\eps g$ by \eqref{eq:norm}. For $p>1/2$,
\[
 t_\eps^pN_X(t_\eps)\le Z_X(p)
 =p\int_0^{\|S_X\|}v^{p-1}N_X(v)\dd v
 \le\frac{p C_\eps g}{p-1/2}\|S_X\|^{p-1/2}.
\]
This proves \eqref{eq:comparable}. In particular
$Z_X(p)^{1/p}\asymp_\eps g^{1/p}$ uniformly for $1\le p<\infty$.

For \eqref{eq:window} we may work on $\{\sys(X)\ge\eps\}$ by
\eqref{eq:thick}. There $Y_g=o_\PP(c_g)$ for $c_g>0$ means
$\one_{\{\sys(X)\ge\eps\}}Y_g/c_g\pto0$. Since $R\mapsto N_X(e^{-2R})$
is left-continuous, the supremum in \eqref{eq:window} may be taken
over a countable dense subset of $I_g$ containing both endpoints.

Fix $M>0$ and $R\in I_g$. If $n_{R+M}(z,w)=1$, the unique segment
realizes $d_X(z,w)$. By \eqref{eq:multi} and \eqref{eq:green-plane}
we can therefore approximate $Q_{R,M}$ using
\[
 v_M(s)=\frac{4e^{-2s}}{3\pi}\one_{\{|s|\le M\}},\qquad
 T_{R,M}=T_{v_M(d_X-R)} .
\]
Write $\|\cdot\|_{\mathrm{tr}}$ for the trace norm. For $0<\eta<1/4$,
\eqref{eq:middle-error} gives uniformly on $I_g$
\[
 d=N(|Q_{R,M}-T_{R,M}|;\eta/3)
 \le\frac3\eta\|Q_{R,M}-T_{R,M}\|_{\mathrm{tr}}=o_\PP(Ae^R).
\]
Since $E_\pm\ge0$, min--max in \eqref{eq:split} gives
\[
 \begin{aligned}
 N(T_{R,M};1+\eta)&\le N_X(e^{-2R})+d,\\
 N_X(e^{-2R})&\le N(T_{R,M};1-\eta)+d
                          +N(E_-;\eta/3)+N(E_+;\eta/3).
 \end{aligned}
\]
By \eqref{eq:count-errors}, uniformly on $I_g$,
\begin{align}
 \frac{N(T_{R,M};1+\eta)}{Ae^R}-o_\PP(1)
 &\le \frac{N_X(e^{-2R})}{Ae^R}\notag\\
 &\le\frac{N(T_{R,M};1-\eta)}{Ae^R}
     +C_{\eps,\alpha,\eta}e^{-\kappa M}+o_\PP(1).
 \label{eq:sandwich}
\end{align}
Here the error estimates hold on $\{\sys(X)\ge\eps\}$.

For a segment of length $R+s$ the limiting symbol in the half-plane
charts of Lemma~\ref{lem:finite-window} is $v_M(s-\log(vv'))$,
where $v,v'$ are the heights. At frequencies $-\xi_1,\xi_2$ with
$\xi_1,\xi_2>0$ put
\[
 u=s+\log(\xi_1\xi_2),\qquad U_1=\xi_1v,\quad U_2=\xi_2v'.
\]
Under the product of the normalized weights in \eqref{eq:frequency},
$U_1,U_2$ are independent gamma variables of shape $3$ and rate $2$.
Since $\E U_i^2=3$, the multiplier satisfies
\[
 m_M(u):=\E v_M(u-\log(U_1U_2))
 \uparrow\frac4{3\pi}e^{-2u}\E[U_1^2U_2^2]=\cstar^2e^{-2u}
 \qquad(M\to\infty).
\]
For fixed $M$ and continuous $f$ vanishing near zero,
the trace formula \eqref{eq:window-multiplier} gives uniformly on $I_g$
\[
 \frac{\tr f(T_{R,M})}{Ae^R}
   =\frac1{4\pi}\int_\R e^u f(m_M(u))\dd u+o_\PP(1).
\]
In \eqref{eq:sandwich} bound the two indicators by continuous
piecewise linear functions $f_-,f_+$ with
\[
 \one_{(1+2\eta,\infty)}\le f_-\le\one_{(1+\eta,\infty)},\qquad
 \one_{(1-\eta,\infty)}\le f_+\le\one_{(1-2\eta,\infty)}.
\]
Both integrands are bounded by $e^u\one_{\{\cstar^2e^{-2u}\ge1-2\eta\}}$.
Let $g\to\infty$, $M\to\infty$ and $\eta\downarrow0$ in order.
By dominated convergence the bounds on the thick part have common limit
\[
 \frac1{4\pi}\int_{\{\cstar^2e^{-2u}>1\}}e^u\dd u
     =\frac{\cstar}{4\pi}.
\]
Since $A/g\to4\pi$, \eqref{eq:thick} now gives \eqref{eq:window}.

Finally, fix $0<\eta<1$ and put $t_\pm=(1\pm\eta)\cstar^2(g/j)^2$
and $R_\pm=-\frac12\log t_\pm$. Since $j/g\to\infty$ and $j/g^2\to0$,
both $R_\pm$ and $L-R_\pm$ tend to infinity. Choose $I_g$ containing
both lengths. Then
\[
 \frac{N_X(t_\pm)}{j}\pto(1\pm\eta)^{-1/2},\qquad
 \PP\{t_-<s_j(X)\le t_+\}
 =\PP\{N_X(t_+)<j\le N_X(t_-)\}\longrightarrow1 .
\]
Let $\eta\downarrow0$.
\end{proof}

Wolf and Wu order the negative eigenvalues by increasing absolute
value, so our index $j$ corresponds to $m^2+1-j$ in
\cite[\S1.4]{WW}. On each fixed thick part $\{\sys(X)\ge\eps\}$,
their bounds \cite[Theorems~1.6--1.7]{WW} read
\[
 Z_X(p)^{1/p}\lesssim_\eps g^{1/p}\quad(1<p<\infty),\qquad
 s_{\lceil a m^2\rceil}(X)\lesssim_{\eps,a}g^{-1}
                       \quad(0<a<1).
\]
The lower bound in \eqref{eq:comparable} settles the question of
sharp order raised after their Theorem~1.6.

\subsection{Fixed thresholds and matching of the three scales}\label{sec:fixed}

The diagonal term in \eqref{eq:form} disappears from the local
limit, yet it accounts asymptotically for $4/13$ of the trace
by Lemma~\ref{lem:trace-constant}. At fixed thresholds we retain
both terms.
With $\delta_0$ denoting diagonal restriction on $H_0^{(2)}$, set
\[
 S_0=\delta_0^*P_0\delta_0+T_{G_0}.
\]
By Lemma~\ref{lem:plane}, $S_0$ is unitarily equivalent to
$\sigma(\sqrt{-\Delta_{\HH}-1/4})$, where for $\tau\ge0$
and $\lambda=1/4+\tau^2$,
\begin{equation}\label{eq:sigma}
 \sigma(\tau)=\frac{12(\lambda+1)}
                  {\pi\lambda(\lambda+2)(\lambda+6)}
                -\frac{\lambda+4}{4\cosh(\pi\tau)} .
\end{equation}
To match the count at fixed $t>0$ with \eqref{eq:window}, set
\[
 W(t)=2\int_{\{\tau\ge0:\,\sigma(\tau)>t\}}
            \tau\tanh(\pi\tau)\dd\tau,\qquad
 \widetilde W(t)=\frac{\sqrt t\,W(t)}{\cstar}.
\]

\begin{proposition}\label{prop:match}
Locally uniformly for $t\in(0,\infty)$,
\begin{equation}\label{eq:fixed}
 g^{-1}N_{X_g}(t)\pto W(t).
\end{equation}
For every $0<t_0<\sigma(0)$,
\begin{equation}\label{eq:match}
 \sup_{0<t\le t_0}
 \left|\frac{N_{X_g}(t)}{m^2 F(g^2t)\widetilde W(t)}-1\right|\pto0 .
\end{equation}
\end{proposition}

\begin{proof}
For continuous $f$ vanishing near zero we first show
\begin{equation}\label{eq:fixed-test}
 \frac1g\tr f(S_X)\pto
       2\int_0^\infty f(\sigma(\tau))\,\tau\tanh(\pi\tau)\dd\tau .
\end{equation}
For polynomials with zero constant term this follows from
\eqref{eq:plane-limit} and $A/g\to4\pi$. On $\{\sys(X)\ge\eps\}$
choose a common spectral bound $B$ by \eqref{eq:norm} and
Lemma~\ref{lem:plane}. Approximate $f(v)/v$, extended by zero at
$v=0$, on $[0,B]$ by a polynomial $P$ within $\eta$.
For $h(v)=f(v)-vP(v)$,
\[
 \frac1g|\tr h(S_X)|\le\frac{\eta}g\tr S_X\lesssim_\eps\eta,
 \qquad
 2\int_0^\infty |h(\sigma(\tau))|\tau\tanh(\pi\tau)\dd\tau
 \le \frac{13\eta}{4\pi}
\]
by \eqref{eq:norm} and \eqref{eq:plane-first}. Let $\eta\downarrow0$
and use \eqref{eq:thick}.

Strict monotonicity of $\sigma$ implies that the limiting measure
in \eqref{eq:fixed-test} has no atoms in $(0,\infty)$. Approximating
$\one_{(t,\infty)}$ from both sides gives \eqref{eq:fixed}.
Since $N_X$ is nonincreasing and $W$ is continuous on $(0,\infty)$,
the finite mesh argument in the proof of Proposition~\ref{prop:bulk}
gives uniform convergence on compact subintervals of $(0,\infty)$.

By $\sigma(\tau)\sim\cstar^2\tau^{-4}$ and
$2\int_0^v\tau\tanh(\pi\tau)\dd\tau\sim v^2$ as $v\to\infty$,
\[
 W(t)\sim \cstar t^{-1/2},\qquad \widetilde W(t)\longrightarrow1
                 \qquad(t\downarrow0).
\]
We first match the two outer ranges of thresholds. For fixed $B>0$,
\eqref{eq:bulk}, $F(B)>0$ and $\widetilde W(0+)=1$ give \eqref{eq:match}
on $0<t\le B/g^2$. For fixed $0<a<t_0$, apply \eqref{eq:fixed}
uniformly on $[a,t_0]$. There $W\ge W(t_0)>0$, and
\eqref{eq:distinction} gives
\[
 \frac{m^2F(g^2t)\widetilde W(t)}{g W(t)}
       =\frac{m^2}{g^2}\frac{\sqrt{g^2t}\,F(g^2t)}{\cstar}
       \longrightarrow 1\qquad\text{uniformly for }a\le t\le t_0.
\]

For integers $n>1/t_0$ choose $g_n>n$ strictly increasing so that
for $g\ge g_n$ the probability of a relative error greater than $1/n$
on $(0,n/g^2]\cup[1/n,t_0]$ is below $1/n$. Put $K_g=n$ for
$g_n\le g<g_{n+1}$. The remaining interval
$K_g/g^2\le t\le1/K_g$ corresponds to
\[
 \tfrac12\log K_g\le R\le L-\tfrac12\log K_g .
\]
On this interval write
\[
 \frac{N_X(t)}{m^2 F(g^2t)\widetilde W(t)}
 =\frac{\sqrt t\,N_X(t)}g\,
   \frac{g^2}{m^2}\,
   \frac1{\sqrt{g^2t}\,F(g^2t)\widetilde W(t)} .
\]
By \eqref{eq:window}, \eqref{eq:distinction} and $\widetilde W(0+)=1$, the three
factors converge uniformly in probability to $\cstar$, $1/9$ and
$9/\cstar$, respectively.
\end{proof}

Huang and Wu \cite[Theorem~1.5]{HW} proved that the universal WP
curvature operator is noncompact with nondiscrete negative spectrum.
In the normalization of Section~\ref{sec:wpoperator}, its complexification
off the kernel is unitarily equivalent to $-S_0$. By Lemma~\ref{lem:plane},
$S_0$ has purely absolutely continuous spectrum
\[
 [0,\sigma(0)],\qquad \sigma(0)=\frac{64}{15\pi}-\frac{17}{16}.
\]

\subsection{The phase transition at \texorpdfstring{$p=1/2$}{p = 1/2}}

The two outer scales give finite moments on opposite sides of
$p=1/2$. In view of \eqref{eq:distinction} and
$\sigma(\tau)\sim\cstar^2\tau^{-4}$, define
\begin{equation}\label{eq:moment-constants}
 \begin{aligned}
 D_p&=9\int_0^\infty v^p\dd\nu(v) &&(0<p<1/2),\\
 C_p&=2\int_0^\infty \sigma(\tau)^p\tau\tanh(\pi\tau)\dd\tau
                                      &&(p>1/2).
 \end{aligned}
\end{equation}
In the intermediate range, \eqref{eq:window} gives a contribution
of order $ge^{(1-2p)R}$ per unit length. At $p=1/2$ every such
interval contributes at the same order. For the transition put
\[
 H_L(v)=\int_0^L e^{-vR}\dd R\qquad(v\in\R).
\]
The notation $\sim_{\PP}$ means that the ratio tends to one in
probability. Let $\eta_g$ be any positive sequence tending to zero.

\begin{proposition}\label{prop:mom}
For fixed $p>0$,
\begin{equation}\label{eq:mom}
 Z_{X_g}(p)\sim_{\PP}
 \begin{cases}
 D_pg^{2-2p}, & 0<p<1/2,\\
 \cstar g\log g, &p=1/2,\\
 C_pg, &p>1/2 .
 \end{cases}
\end{equation}
At the transition,
\begin{equation}\label{eq:transition}
 \sup_{|2p-1|\le\eta_g}
 \left|\frac{Z_{X_g}(p)}{2p\cstar g H_L(2p-1)}-1\right|
       \pto0 .
\end{equation}
In particular, locally uniformly in $u\in\R$,
\begin{equation}\label{eq:profile}
 \frac{Z_{X_g}(1/2+u/(2L))}{\cstar gL}
   \pto \int_0^1 e^{-uv}\dd v .
\end{equation}
\end{proposition}

\begin{proof}
Integrating the counting function and substituting $t=e^{-2R}$ gives
\begin{equation}\label{eq:power-layer}
 Z_X(p)=p\int_0^\infty t^{p-1}N_X(t)\dd t
       =2p\int_\R e^{-2pR}N_X(e^{-2R})\dd R .
\end{equation}
We first work away from the transition. For $0<\delta<1/2$
and $p_0\ge1$ we claim
\begin{equation}\label{eq:away-critical}
 \begin{aligned}
 \sup_{0<p\le1/2-\delta}|g^{2p-2}Z_X(p)-D_p|&\pto0,\\
 \sup_{1/2+\delta\le p\le p_0}|g^{-1}Z_X(p)-C_p|&\pto0.
 \end{aligned}
\end{equation}
By Tonelli's theorem,
\begin{equation}\label{eq:moment-counts}
 D_p=9p\int_0^\infty v^{p-1}F(v)\dd v,\qquad
 C_p=p\int_0^\infty t^{p-1}W(t)\dd t
\end{equation}
in the respective ranges of \eqref{eq:moment-constants}.

On $\{\sys(X)\ge\eps\}$, \eqref{eq:weak} and \eqref{eq:distinction}
give
\begin{equation}\label{eq:bulktail}
 \nu_g((v,\infty))+F(v)\lesssim_\eps v^{-1/2}\qquad(v>0).
\end{equation}
For $B\ge1$ and $0<p\le1/2-\delta$,
\[
 \begin{aligned}
 \left|\int v^p\dd\nu_g(v)-\frac{D_p}{9}\right|
 &\le B^p\sup_{v\ge0}|\nu_g((v,\infty))-F(v)|
      +p\int_B^\infty v^{p-1}\big(\nu_g((v,\infty))+F(v)\big)\dd v\\
 &\le\sqrt B\sup_{v\ge0}|\nu_g((v,\infty))-F(v)|
      +C_{\eps,\delta}B^{-\delta}.
 \end{aligned}
\]
Now $g^{2p-2}Z_X(p)=(m^2/g^2)\int v^p\dd\nu_g(v)$ and $m^2/g^2\to9$.
The $D_p$ are bounded on this range by \eqref{eq:bulktail}.
Apply \eqref{eq:bulk}, then let $B\to\infty$ and $\eps\downarrow0$.

For the second estimate take $B\ge1$ larger than $\sigma(0)$ and
the bound on $\|S_X\|$ in \eqref{eq:norm} on the same thick part.
For $0<a<1$ and $1/2+\delta\le p\le p_0$,
\[
 \begin{aligned}
 |g^{-1}Z_X(p)-C_p|
 &\le p\int_0^a t^{p-1}\big(g^{-1}N_X(t)+W(t)\big)\dd t\\
 &\qquad+B^{p_0}\sup_{a\le t\le B}|g^{-1}N_X(t)-W(t)|\\
 &\le C_{\eps,\delta,p_0}a^\delta
        +B^{p_0}\sup_{a\le t\le B}|g^{-1}N_X(t)-W(t)|.
 \end{aligned}
\]
Here we used \eqref{eq:weak} and $W(t)\sim\cstar t^{-1/2}$ as
$t\downarrow0$. Apply \eqref{eq:fixed} uniformly on $[a,B]$
as $g\to\infty$, then let
$a\downarrow0$ and $\eps\downarrow0$.

For the transition fix $\eps>0$ and work on $\{\sys(X)\ge\eps\}$.
Set $c_g(R)=N_X(e^{-2R})/(ge^R)$. For all large $g$,
$|2p-1|\le\eta_g$ implies $1/4\le p\le3/4$.
Splitting \eqref{eq:power-layer} at $R=0$ gives
\begin{equation}\label{eq:layer}
 \frac{Z_X(p)}{2pg}
 =\int_0^\infty e^{(1-2p)R}c_g(R)\dd R
        +\frac1{2pg}\sum_{s_j>1}(s_j^p-1).
\end{equation}
The last term is $O_\eps(1)$ by \eqref{eq:norm}.
The rank bound $N_X(t)\le m^2$ and \eqref{eq:weak} give
\[
 \int_L^\infty e^{(1-2p)R}c_g(R)\dd R
  \le\frac{m^2e^{-2pL}}{2pg}\lesssim e^{(1-2p)L},\qquad
 \sup_{0\le R\le L}c_g(R)\lesssim_\eps1 .
\]
Put $d_g=(\eta_g+L^{-1})^{-1/2}$. Then $d_g\to\infty$ and
$2d_g\le L$ eventually. For $v\in\R$,
\[
 \frac{\max(1,e^{-vL})}{H_L(v)}
 =\frac{|v|}{1-e^{-|v|L}}\le |v|+L^{-1},
\]
with the continuous value at zero. Applying this bound at $v=2p-1$
to the tails and the two end intervals of length $d_g$ gives
\[
 \sup_{|2p-1|\le\eta_g}
 \left|\frac{Z_X(p)}{2pg H_L(2p-1)}-\cstar\right|
 \le \sup_{d_g\le R\le L-d_g}|c_g(R)-\cstar|
       +C_\eps(1+d_g)(\eta_g+L^{-1}).
\]
Equations \eqref{eq:window} and \eqref{eq:thick} prove
\eqref{eq:transition}, including $p=1/2$. For $p=1/2+u/(2L)$,
\[
 \frac{2pH_L(2p-1)}L
   =\left(1+\frac uL\right)\int_0^1e^{-uv}\dd v .
\]
Taking $\eta_g=K/L$ for each $K>0$ proves \eqref{eq:profile}.
\end{proof}

Lemmas~\ref{lem:poisson-laplace} and \ref{lem:poisson-moments} give
explicit bounds on $D_p$ and show that its values on any countable
dense subset of $(0,1/2)$ determine $\nu$.

\subsection{Uniform moments and concentration of the trace}

We combine the three regimes of Proposition~\ref{prop:mom}
and ask how many eigenvalues carry a given fraction of the trace.
Put
\[
 c(p)=\begin{cases}
  (1-2p)D_p,&0<p<1/2,\\
  \cstar,&p=1/2,\\
  (2p-1)C_p,&p>1/2 .
 \end{cases}
\]
For $0<r<1$ let $k_X(r)$ be the number of largest eigenvalues
of $S_X$ needed to account for a fraction $r$ of the trace,
\[
 k_X(r)=\min\left\{1\le k\le m^2:
                  \sum_{j=1}^k s_j(X)\ge r\tr S_X\right\}.
\]
By \eqref{eq:plane-first}, $C_1=13/(4\pi)$. Let $\tau_r>0$ be the
unique solution of
\[
 2\int_0^{\tau_r}\sigma(\tau)\tau\tanh(\pi\tau)\dd\tau=r C_1.
\]

\begin{proposition}\label{prop:uniform}
For each fixed $p_0>0$ and $0<r<1$,
\begin{align}
 \sup_{0<p\le p_0}
    \left|\frac{Z_{X_g}(p)}{gH_L(2p-1)c(p)}-1\right|&\pto0,\label{eq:uniform-moments}\\
 \frac{k_{X_g}(r)}{g}
    &\pto W(\sigma(\tau_r))=2\int_0^{\tau_r}\tau\tanh(\pi\tau)\dd\tau .\label{eq:concentration}
\end{align}
\end{proposition}

\begin{proof}
To obtain a single estimate uniform in $p$, we first compare the
constants in \eqref{eq:moment-counts} at $p=1/2$. They satisfy
\begin{equation}\label{eq:residues}
 \lim_{p\uparrow1/2}(1-2p)D_p
  =\cstar=\lim_{p\downarrow1/2}(2p-1)C_p .
\end{equation}
Indeed, as $B\to\infty$, \eqref{eq:distinction} and
$W(t)\sim\cstar t^{-1/2}$ at zero give
\begin{align*}
 9p\int_B^\infty v^{p-1}F(v)\dd v
 &=\big(1+o(1)\big)\frac{2p\cstar B^{p-1/2}}{1-2p}
                  &&(1/4\le p<1/2),\\
 p\int_0^{1/B}t^{p-1}W(t)\dd t
 &=\big(1+o(1)\big)\frac{2p\cstar B^{1/2-p}}{2p-1}
                  &&(1/2<p\le3/4).
\end{align*}
The relative errors are uniform in the indicated ranges.
For fixed $B$ the complementary integrals are bounded there.
Multiply by $|2p-1|$, let $p\to1/2$ from the appropriate side
and then let $B\to\infty$ to obtain \eqref{eq:residues}.
Together with dominated convergence in \eqref{eq:moment-constants},
this proves continuity of $c$ on $(0,\infty)$. Since
$\nu(\{0\})=0$, we also have $D_p\to9$ as $p\downarrow0$.

By enlarging $p_0$ we may assume $p_0\ge1$. Fix $0<\delta<1/2$.
For $p\ne1/2$,
\[
 gH_L(2p-1)c(p)
 =\big(1-g^{-|2p-1|}\big)
 \begin{cases}
  D_pg^{2-2p},&p<1/2,\\
  C_pg,&p>1/2.
 \end{cases}
\]
On the two ranges in \eqref{eq:away-critical}, $D_p$ and $C_p$
are bounded away from zero and $g^{-|2p-1|}\le g^{-2\delta}$.
By a diagonal argument, choose a deterministic $\eta_g\downarrow0$
so slowly that $g^{-\eta_g}\to0$ and both limits in
\eqref{eq:away-critical} hold with $\delta=\eta_g/2$. Then
\[
 \sup_{\substack{0<p\le p_0\\|2p-1|>\eta_g}}
       \left|\frac{Z_X(p)}{gH_L(2p-1)c(p)}-1\right|\pto0.
\]
On the remaining interval, continuity of $c$ gives
\[
 \sup_{|2p-1|\le\eta_g}
 \left|\frac{c(p)}{2p\cstar}-1\right|\longrightarrow0.
\]
Together with \eqref{eq:transition}, this proves
\eqref{eq:uniform-moments}.

Fix $v>0$. Since the limiting measure in \eqref{eq:fixed-test} has
no atom at $\sigma(v)$, continuous upper and lower approximations
to $t\one_{\{t>\sigma(v)\}}$ give, by \eqref{eq:mom} at $p=1$,
\[
 \frac{\sum_{s_j>\sigma(v)}s_j}{\tr S_X}
       \pto\frac{2}{C_1}\int_0^v\sigma(\tau)\tau\tanh(\pi\tau)\dd\tau .
\]
For $0<\tau_-<\tau_r<\tau_+$ the limits at $\tau_-$ and $\tau_+$ lie on opposite
sides of $r$. Thus with probability tending to one,
\[
 N_X(\sigma(\tau_-))< k_X(r)\le N_X(\sigma(\tau_+)).
\]
Apply \eqref{eq:fixed}, then send $\tau_\pm\to \tau_r$ to obtain
\eqref{eq:concentration}.
\end{proof}

If $j_g=o(g)$, then
$\sum_{j\le j_g}s_j/\tr S_X\pto0$ by \eqref{eq:norm},
\eqref{eq:thick} and \eqref{eq:mom}. For $0<a<1$, \eqref{eq:bulk}
and \eqref{eq:mom} also give
\[
 \frac{\sum_{j>a m^2}s_j}{\tr S_X}
 \le\frac{m^2s_{\lceil a m^2\rceil}}{\tr S_X}\pto0 .
\]

\appendix

\section{Integrating families of geodesic segments}\label{app:geometry}
\subsection{Volume estimates and the fourth moment}\label{sec:fourth}

We use Fenchel--Nielsen measure $\prod_\alpha\dd\ell_\alpha\dd\tau_\alpha$
with twists in length units \cite[Theorem~2.1]{MP},
\cite[Theorem~7]{WX}. A constant rescaling of the WP metric cancels
in the normalized measure at fixed topological type.

The generic stabilizer of an unmarked one-holed torus has order two.
We use $V_{1,1}(b)=(b^2+4\pi^2)/48$ as in \cite[Remark~2.7]{AM},
half the effective quotient volume in \cite[Table~1]{Mir}.

Write $d=2h-2+n>0$ and recall $B(t)=2\sinh(t/2)/t$ for $t>0$,
with $B(0)=1$. For fixed $n$, the asymptotic formula of
Mirzakhani and Zograf \cite[Theorem~1.2]{MZ} and the boundary
estimate of Wu and Xue \cite[Theorem~12]{WX} give, with a
universal constant $c_0>0$,
\begin{align}
 V_{h,n}&=c_0\frac{(4\pi^2)^{d-1}(d-1)!}{\sqrt h}
       \big(1+O_n(h^{-1})\big)\qquad(h\to\infty),\label{eq:vol}\\
 1-\frac{C_n}{h}\sum_{j=1}^n b_j^2
 &\le\frac{V_{h,n}(\mathbf b)}{V_{h,n}\prod_j B(b_j)}
       \le1\qquad(h\ge1).\label{eq:length}
\end{align}
For $h=0$, the volume polynomial \cite[Theorem~1.1]{Mir} and
the exponential growth of $B$ imply
\[
 \sup_{\mathbf b\in[0,\infty)^n}
 \frac{V_{0,n}(\mathbf b)}{V_{0,n}\prod_j B(b_j)}<\infty.
\]

Suppose a cut leaves $r\ge1$ components. Fix integers $q\ge0$
and $n,n_1,\ldots,n_r\ge0$. Take $h=g+O(1)$ and set
$d_i=2h_i-2+n_i$ for $h_i\ge0$.

\begin{lemma}\label{lem:volume-ratio}
The sum of the volume ratios over the possible genera satisfies
\begin{equation}\label{eq:ratio}
 \sum_{\substack{h_1,\ldots,h_r\ge0\\
                  d_i\ge1,\ \sum_i d_i=d-q}}
 \frac{\prod_{i=1}^rV_{h_i,n_i}}{V_{h,n}}
 =O(g^{-q-r+1}).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:vol}, enlarging the constant for bounded genera,
\[
 V_{h_i,n_i}\lesssim
 \frac{(4\pi^2)^{d_i-1}(d_i-1)!}{\sqrt{1+h_i}},\qquad
 \frac{\sqrt h}{\prod_i\sqrt{1+h_i}}
 \le\sqrt{\frac h{1+\max_i h_i}}\lesssim1 ,
\]
since $\max_i d_i\ge(d-q)/r$. Put $a_i=d_i-1$ and $D=d-q-r$.
The factorial convolution satisfies
\[
 \sum_{j=0}^D j!(D-j)!
 =D!\sum_{j=0}^D\binom{D}{j}^{-1}\le3D!,
 \qquad
 \sum_{\substack{a_i\ge0\\\sum_i a_i=D}}\prod_i a_i!
 \le3^{r-1}D!.
\]
Consequently,
\[
 \sum_{\substack{h_1,\ldots,h_r\ge0\\
                   d_i\ge1,\ \sum_i d_i=d-q}}
 \frac{\prod_iV_{h_i,n_i}}{V_{h,n}}
 \lesssim
 \frac{1}{(d-1)!}
 \sum_{\substack{a_i\ge0\\\sum_i a_i=D}}\prod_i a_i!
 \le3^{r-1}\frac{(d-q-r)!}{(d-1)!}
 \lesssim g^{-q-r+1}.
\]
For $r=1$ and $d_1=d-q$, \eqref{eq:vol} also gives
\[
 \frac{V_{h_1,n_1}}{V_{h,n}}
 =(4\pi^2)^{-q}\frac{(d-q-1)!}{(d-1)!}
 \sqrt{\frac h{h_1}}\big(1+O(g^{-1})\big)
 =(8\pi^2g)^{-q}\big(1+O(g^{-1})\big).\qedhere
\]
\end{proof}

\begin{proof}[\upshape\bfseries Proof of Lemma~\ref{lem:divergence}]
Recall $N=\Xi_g(W_M)$ from Section~\ref{sec:arcs}.
Set $w=M/8$ and choose
\[
 0<\ell_0<M/32,\qquad \sinh(\ell_0/2)\sinh w<1 .
\]
Let $c$ range over unoriented simple nonseparating geodesics of
length $\ell=\ell(c)<\ell_0$. Their collars $C(c)$ of half-width $w$
are embedded by the collar lemma \cite[\S2, Proposition~1]{Wol}.
A crossing would have length at least $2w>\ell_0$, so the same
lemma gives disjoint collars.

For the disjoint events $E_c=\{x(o),y(o)\in C(c)\}$,
\[
 \vol C(c)=\ell\int_{-w}^w\cosh r\dd r=2\ell\sinh w,\qquad
 \PP(E_c\mid X)=\left(\frac{2\ell\sinh w}{A}\right)^2 .
\]
On $E_c$ choose lifts $\tilde p,\tilde q$ within $w$ of the same lift
of $c$. Let $a_c$ generate its stabilizer and $t$ be the signed
displacement between the two projections in the direction of $a_c$.
Projection and the triangle inequality give
\[
 |t+j\ell|\le d_{\HH}(\tilde p,a_c^j\tilde q)
             \le |t+j\ell|+2w\qquad(j\in\mathbb Z).
\]
Distinct $j$ give distinct segments. Since $2w=M/4$,
\[
 N\ge\#\{j\in\mathbb Z:L\le t+j\ell\le L+M/2\}
 \ge\frac M{2\ell}-1\ge\frac M{4\ell}>8 .
\]
Summing over the collars yields
\[
 A^2\E[N(N-1)(N-2)(N-3)\mid X]
 \gtrsim_M A^2\sum_c\ell(c)^{-4}\PP(E_c\mid X)
 \asymp_M\sum_c\ell(c)^{-2}.
\]
By monotone convergence in the oriented integration formula
\cite[\S1]{LW}, with a factor $1/2$ for the two orientations,
\[
 \E\sum_c\ell(c)^{-2}
 =\frac{1}{2V_{g,0}}\int_0^{\ell_0}
       V_{g-1,2}(\ell,\ell)\frac{\dd\ell}{\ell}=\infty ,
\]
since $V_{g-1,2}(\ell,\ell)\to V_{g-1,2}>0$ as $\ell\downarrow0$.
\end{proof}

\subsection{A second moment bound}

For the second factorial moment recall
$C_X(T)=\int_{X^2}n_T(n_T-1)\dd A_z\dd A_w$.
With support parameter $4$ and exponent $1/2$, Lipnowski and Wright
\cite[Theorem~1.3]{LW} give events $H_g$ of WP probability tending
to one on which $\sys(X)\ge1/L$.

Write $\E'$ for expectation conditional on $H_g$ and fix $C$.

\begin{lemma}\label{lem:collision}
Uniformly for $1\le T\le L+C$,
\begin{equation}\label{eq:collision}
 \E'C_X(T)\le b(T)^2+O\big((1+T)^2e^T\big)
 +O\big(g^{-1/2}(1+T)^3(1+\log L)e^{2T}\big).
\end{equation}
\end{lemma}

\begin{proof}
Let $\alpha$ range over oriented primitive closed geodesics of
lengths $\ell_\alpha$. For $f\ge0$ measurable with support in
$[0,4L]$ put
\[
 I(f)=\int_0^\infty f(x)\frac{4\sinh^2(x/2)}x\dd x,
 \qquad f^*(x)=\sup_{\substack{v\ge0\\|v-x|\le1}}f(v).
\]
Uniformly in $f$, the bound on $H_g$ is
\begin{equation}\label{eq:LW}
 \E'\sum_\alpha f(\ell_\alpha)
 \le I(f)+O\big(g^{-1/2}I(f^*)\big).
\end{equation}

For lifts $\tilde z,\tilde w$ of $z,w\in X$ write
\[
 n_T(z,w)=\sum_{\gamma\in\Gamma}
   \one_{\{d_{\HH}(\tilde z,\gamma\tilde w)\le T\}} .
\]
For $p,q\in\HH$ set $b_T(d_{\HH}(p,q))=\vol(B(p,T)\cap B(q,T))$.
Unfolding one lift in $n_T(n_T-1)$ gives
\[
 C_X(T)=\int_X\sum_{\gamma\ne1}
 b_T\big(d_{\HH}(\tilde z,\gamma\tilde z)\big)\dd A_z.
\]
Use Fermi coordinates $(t,r)$ along the axis of a primitive element
of length $x$. Its centralizer in $\Gamma$ has period $x$ in $t$.
For the displacement $d_k$ under the $k$th power,
\[
 \dd A=\cosh r\dd t\dd r,
 \qquad
 \cosh d_k=\cosh(kx)+2\sinh^2(kx/2)\sinh^2r.
\]
Grouping by conjugacy classes and unfolding to the centralizer gives
\[
 C_X(T)=\sum_\alpha\ell_\alpha\sum_{k\ge1}
        \int_\R b_T(d_k)\cosh r\dd r\qquad(x=\ell_\alpha).
\]
For $u\in\R$ set
\[
 h_T(u)=\int_\R
 b_T\big(\operatorname{arcosh}(\cosh u+v^2/2)\big)\dd v.
\]
For $x>0$, substitute $v=2\sinh(kx/2)\sinh r$ and separate the term $k=1$ to get
\[
 \begin{split}
 C_X(T)&=\sum_\alpha F_T(\ell_\alpha),\\
 F_T(x)&=x\sum_{k\ge1}\frac{h_T(kx)}{2\sinh(kx/2)}
       =F_T^{(1)}(x)+F_T^{\ge2}(x),\\
 F_T^{(1)}(x)&=\frac{x h_T(x)}{2\sinh(x/2)}.
 \end{split}
\]

In the upper half-plane put $z=e^{-s/2}a+\mathrm i e^{-s}$
and $w=e^{-u/2}v+\mathrm i e^{-u}$. Then
\[
 \begin{aligned}
 \cosh d_{\HH}(\mathrm i,z)&=\cosh s+a^2/2,\qquad
 \dd A_z=e^{s/2}\dd a\dd s,\\
 \cosh d_{\HH}(z,w)&=\cosh(u-s)+\tfrac12(e^{s/2}v-e^{u/2}a)^2.
 \end{aligned}
\]
For $k_T(s)=2\sqrt{2(\cosh T-\cosh s)_+}$, the two cross sections have lengths
\[
 \int_\R\one_{\{d_{\HH}(\mathrm i,z)\le T\}}\dd a=k_T(s),
 \qquad
 \int_\R\one_{\{d_{\HH}(z,w)\le T\}}\dd v=e^{-s/2}k_T(u-s).
\]
Integrating first in $v$ and then in $a$ gives
\begin{align*}
 h_T(u)&=\int_{d_{\HH}(\mathrm i,z)\le T}
          \int_\R\one_{\{d_{\HH}(z,w)\le T\}}\dd v\dd A_z
        =\int_\R k_T(s)k_T(u-s)\dd s,\\
 I(F_T^{(1)})&=2\int_0^\infty \sinh(u/2)h_T(u)\dd u
 \le\int_\R e^{u/2}h_T(u)\dd u\\
 &=\left(\int_\R e^{s/2}k_T(s)\dd s\right)^2=b(T)^2.
\end{align*}

To estimate $F_T^{\ge2}$, apply Cauchy--Schwarz to the convolution.
Since $k_T$ is even and supported on $[-T,T]$,
\[
 0\le h_T(u)\le\one_{\{|u|\le2T\}}\int_\R k_T(s)^2\dd s
 =16(T\cosh T-\sinh T)\one_{\{|u|\le2T\}} .
\]
Splitting the sum at $kx=1$ and summing the geometric tail gives
\[
 \frac{F_T^{\ge2}(x)}{(1+T)e^T}
 \lesssim
 \begin{cases}
  \displaystyle\sum_{2\le k\le1/x}\frac1k
       +x\sum_{k>1/x}e^{-kx/2}
       \lesssim1+|\log x|,&0<x<1,\\[2mm]
  \displaystyle x\sum_{k\ge2}e^{-kx/2}\one_{\{x\le T\}}
       \lesssim xe^{-x}\one_{\{x\le T\}},&x\ge1.
 \end{cases}
\]
It follows that
\[
 I(F_T^{\ge2})
 \lesssim(1+T)e^T
 \left(\int_0^1x(1+|\log x|)\dd x+\int_1^T\dd x\right)
 \lesssim(1+T)^2e^T.
\]

For large $g$, $2T\le2(L+C)\le4L$. Set $f=F_T$ on $[1/L,2T]$
and $f=0$ elsewhere. On $H_g$,
\[
 \sys(X)\ge1/L\quad\Longrightarrow\quad
 \sum_\alpha f(\ell_\alpha)=\sum_\alpha F_T(\ell_\alpha)=C_X(T).
\]
For $k=1$ the bound on $h_T$ gives
\[
 F_T^{(1)}(x)\lesssim(1+T)e^T(1+x)e^{-x/2}.
\]
Combining this with the estimate for $F_T^{\ge2}$ yields
\[
 f^*(x)\lesssim(1+T)e^T
 \begin{cases}
  1+\log L,&0\le x\le2,\\
  (1+x)e^{-x/2}\one_{\{x\le2T+1\}},&x>2.
 \end{cases}
\]
Thus
\begin{align*}
 I(f^*)&\lesssim(1+T)e^T
 \left(1+\log L+\int_2^{2T+1}(1+x)e^{x/2}\dd x\right)\\
 &\lesssim(1+T)^3(1+\log L)e^{2T}.
\end{align*}
Substitution in \eqref{eq:LW} proves \eqref{eq:collision}.
\end{proof}

\subsection{Haar measure in length and twist coordinates}\label{sec:Haar}

On an oriented surface $F$ of type $(a,n)$, $n>0$, $2a+n>2$,
use labeled boundary lengths $\mathbf b$ and interior Fenchel--Nielsen
coordinates $(\ell_\alpha,\tau_\alpha)$. Boundary points move freely
and $\tau_\alpha\in\R$ is measured in length units.

For an ordered free basis of $\pi_1F$, let $v_i^0$ be the holonomies
in a smooth local section modulo conjugation. Put
\[
 v_i=qv_i^0q^{-1}\quad(1\le i\le 2a+n-1),\qquad
 q\in G,\qquad J(t)=2\sinh(t/2).
\]

\begin{lemma}\label{lem:haar-fn}
On the oriented marked component,
\begin{equation}\label{eq:haar-fn}
 \prod_{i=1}^{2a+n-1}\dd v_i
 =\dd q\prod_{j=1}^nJ(b_j)\dd b_j
       \prod_\alpha\dd\ell_\alpha\dd\tau_\alpha.
\end{equation}
\end{lemma}

\begin{proof}
Fixing the initial frame of a lifted pants seam gives such a section.
At fixed lengths and twists a change of section right-translates $q$.
By unimodularity, for $r\in G$ and $i\ne j$,
\[
 \dd(qr)=\dd q,\qquad
 \dd(v_i^{-1})=\dd v_i,\qquad
 \dd(v_iv_j)\dd v_j=\dd v_i\dd v_j.
\]
These Nielsen moves and permutations generate all changes of free basis.

For the matrix units $E_{ij}$ set
\[
 H=\tfrac12\operatorname{diag}(1,-1),\qquad
 P=\tfrac12(E_{12}+E_{21}),\qquad K=\tfrac12(E_{12}-E_{21}).
\]
At $\mathrm i$ in the upper half-plane, $H,P$ project to orthonormal
velocities and $K$ generates unit angular velocity. Thus $(H,P,K)$
has Haar volume one by Section~\ref{sec:arcs}.

Write $\dd q/\dd u$ for the quotient measure along $qe^{uH}$.
For $v=qe^{bH}q^{-1}$, $b>0$, the differential at $q=1$ is
\[
 \dot v v^{-1}=\dot b H+\dot q-e^{bH}\dot q\,e^{-bH}.
\]
The transverse factors on $E_{12},E_{21}$ are $1-e^b,1-e^{-b}$. Hence
\begin{equation}\label{eq:axis-haar}
 \dd v=|(1-e^b)(1-e^{-b})|\dd b\,(\dd q/\dd u)
       =J(b)^2\dd b\,(\dd q/\dd u).
\end{equation}

On a pair of pants with cuffs $b_1,b_2,b_3$, base the first two
generators along their common perpendicular of length $r$. With the
first axis vertical and the pants on its right, transport from foot
coordinate $u_1$ to the second axis gives
\[
 q_2=e^{u_1H}e^{rP},\qquad
 q_2^{-1}\dd q_2=(\cosh r\,H+\sinh r\,K)\dd u_1+P\dd r .
\]
The $K,P$ components give the axis density $\sinh r\dd u_1\dd r$,
unchanged by the half-turn orienting the second axis.
The \hypertarget{seam-formula}{hexagon identity} and its differential
at fixed $b_1,b_2$ give
\[
 \begin{aligned}
 \cosh(b_3/2)
 &=\sinh(b_1/2)\sinh(b_2/2)\cosh r-\cosh(b_1/2)\cosh(b_2/2),\\
 J(b_3)\dd b_3&=J(b_1)J(b_2)\sinh r\dd r .
 \end{aligned}
\]
Restoring $u_1$ to the first axis measure in \eqref{eq:axis-haar} gives
\[
 \begin{aligned}
 \dd v_1\dd v_2
 &=\dd q\,J(b_1)^2J(b_2)^2\dd b_1\dd b_2\sinh r\dd r\\
 &=\dd q\prod_{j=1}^3 J(b_j)\dd b_j .
 \end{aligned}
\]

Cut $F$ along $a$ curves with connected complement and decompose
the resulting sphere into pants. Each separating cut leaves another
boundary on either side, so the two bases may include the cut
holonomies $U,U^{-1}$ of length $\ell$.

For the two frames $q_j$ with foot coordinates $u_j$ on the same
oriented axis, \eqref{eq:axis-haar} gives
\[
 J(\ell)\dd\ell\dd q_j
 =\dd U\,\frac{\dd u_j}{J(\ell)}\qquad(j=1,2).
\]
Integrate $U$ once. With $u=u_1$ and $\tau=u_2-u_1$ up to the
choice of origins,
\[
 \dd U\,\frac{\dd u_1\dd u_2}{J(\ell)^2}
 =\dd\ell\,(\dd q/\dd u)\dd u\dd\tau
 =\dd q\dd\ell\dd\tau .
\]

For a nonseparating cut, include both boundary generators $U,V$ in
the basis and omit another boundary. Write $U_u$ for translation by
signed distance $u\in\R$ along the oriented axis of $U=U_\ell$.
For fixed $U$, parametrize $V$ by its length $c>0$ and a conjugating
element $T\in G$. By \eqref{eq:axis-haar},
\[
 V=TU_c^{-1}T^{-1},\qquad z=c-\ell,\qquad
 \dd U\dd V=J(c)^2\dd U\dd z\,(\dd T/\dd u).
\]
At $z=0$ gluing replaces $V=TU^{-1}T^{-1}$ by $T$.
Since $T\mapsto TU_u$ moves the gluing foot by $u$,
\[
 \dd U\dd T
 =\left.\frac{1}{J(\ell)^2}\frac{\dd U\dd V}{\dd z}\right|_{z=0}\dd u,
 \qquad \left|\frac{\partial\tau}{\partial u}\right|=1 .
\]
The two boundary factors therefore reduce to
\[
 \left.\frac{J(\ell)J(c)}{J(c)^2}\right|_{c=\ell}
       \dd\ell\dd u=\dd\ell\dd\tau .
\]
Induction and the Fenchel--Nielsen volume formula give \eqref{eq:haar-fn}
for every decomposition. Compare \cite[(3.30), (3.38), (3.43)--(3.44)]{SW}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:theta}}\label{sec:theta}

Fix a $\delta$-separated tuple in $W_M$. In two copies of $\HH$ take
the bisectors $W_j^\pm$ of $[o,h_j^{\pm1}o]$. Let $P_\pm$ be the
intersections of the corresponding closed half-planes containing $o$.

As seen from $o$, the wall distance $\rho_j$ and the half-angle
$\omega_j$ of the outer ideal interval satisfy
\[
 \rho_j=\tfrac12 d_{\HH}(o,h_jo)\in[(L-M)/2,(L+M)/2],
 \qquad \sin\omega_j=\frac1{\cosh\rho_j}.
\]
For large $g$, $2\max_j\omega_j<\delta$, so the closed outer
half-planes in each copy are pairwise disjoint.
For walls $i\ne j$ with angular separation $\beta\ge\delta$,
\[
 \cosh d_{\HH}(W_i^\pm,W_j^\pm)
 =\sinh\rho_i\sinh\rho_j-\cosh\rho_i\cosh\rho_j\cos\beta
 \gtrsim_{M,\delta} e^L .
\]
Thus $d_{\HH}(W_i^\pm,W_j^\pm)\ge L-C_0$ with $C_0=C_0(M,\delta)$.
Glue with interiors on opposite sides,
\[
 \Sigma=(P_+\sqcup P_-)/{\sim},\qquad z\sim h_jz\quad(z\in W_j^-).
\]
This surface retracts onto the graph of two vertices joined by $k$
edges. Its universal cover $\widetilde\Sigma$ has a region $P_v$ with
center $c_v$ for each vertex $v$ of the covering tree $T$.

A path from $c_v$ to $P_w$ meets the $q=d_T(v,w)\ge1$ separating
walls in order. Joining successive centers gives the upper bound.
\begin{equation}\label{eq:tree-length}
 \begin{aligned}
 d_{\widetilde\Sigma}(c_v,P_w)&\ge (L-M)/2+(q-1)(L-C_0),\\
 L-M+(q-1)(L-C_0)&\le d_{\widetilde\Sigma}(c_v,c_w)\le q(L+M).
 \end{aligned}
\end{equation}
Every bounded ball meets finitely many regions.
For the developing map $\operatorname{dev}$ and $z,z'\in P_v$, convexity gives
\[
 d_{\HH}(\operatorname{dev}z,\operatorname{dev}z')
 \le d_{\widetilde\Sigma}(z,z')\le d_{P_v}(z,z')
 =d_{\HH}(\operatorname{dev}z,\operatorname{dev}z').
\]
Each $P_v$ is proper, so $\widetilde\Sigma$ is complete.
The developing local isometry is thus a covering of $\HH$, hence
an isometry.

Develop $P_+$ by the identity. Figure~\ref{fig:walls} shows the first step in the lifts
\[
 P_+\longrightarrow h_jP_-\longrightarrow h_jh_1^{-1}P_+
 \qquad(2\le j\le k).
\]
Thus the deck group is $\Gamma_{\mathbf h}$, discrete and freely generated by the $\lambda_j$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,scale=1.83,
    rim/.style={draw=black!60,line width=.45pt},
    wall/.style={draw=link,line width=.9pt}]
 \def\capedge{(.707107,-.707107) arc (225:135:1)}
 \def\smallcap{(.980581,-.196116) arc (258.69007:101.30993:.2)}
 \foreach \xpos/\signsym/\leftlabel/\rightlabel in
    {0/+/2/3,2.73/-/3/2}{
   \begin{scope}[shift={(\xpos,0)}]
    \fill[black!10] (0,0) circle (1);
    \foreach \ang/\index in {90/1,210/\leftlabel,330/\rightlabel}{
     \begin{scope}[rotate=\ang]
      \fill[white] \capedge arc (45:-45:1) -- cycle;
      \draw[wall] \capedge;
     \end{scope}
     \node at (\ang:.744) {$W_{\index}^{\signsym}$};
    }
    \draw[rim] (0,0) circle (1);
    \fill (0,0) circle (.85pt);
    \node[below=2pt,inner sep=1.5pt] at (0,0) {$o$};
    \node at (0,-1.19) {$P_{\signsym}$};
   \end{scope}
 }
 \begin{scope}[shift={(5.46,0)}]
  \fill[black!10] (0,0) circle (1);
  \foreach \ang/\index in {90/1,210/2,330/3}{
   \begin{scope}[rotate=\ang]
    \fill[link!11] \capedge arc (45:-45:1) -- cycle;
    \draw[wall] \capedge;
    \foreach \tilt in {13.89789,-13.89789}{
     \begin{scope}[rotate=\tilt]
      \fill[white] \smallcap arc (11.30993:-11.30993:1) -- cycle;
      \draw[link,thin] \smallcap;
     \end{scope}
    }
    \draw[dashed,thin] (0,0) -- (.707107,0);
    \fill (.707107,0) circle (.85pt);
   \end{scope}
   \node at (\ang:1.225) {$h_{\index}o$};
  }
  \draw[rim] (0,0) circle (1);
  \fill (0,0) circle (.85pt);
  \node[below=2pt,inner sep=1.5pt] at (0,0) {$o$};
 \end{scope}
\end{tikzpicture}
\caption{Opposite cyclic orders for three segments. In the disk on
the right the dashed segments join the center of $P_+$ to the
centers of its neighbors $h_jP_-$ across the paired walls.}
\label{fig:walls}
\end{figure}

Lift a cyclically reduced loop of $q$ edges from $v$ to $\lambda v$.
Since $d_T(v,\lambda^Nv)=Nq$, \eqref{eq:tree-length} gives the
translation length bounds
\[
 q(L-C_0)\le\ell(\lambda)
 =\lim_{N\to\infty}\frac{d_{\HH}(c_v,\lambda^Nc_v)}{N}
 \le d_{\HH}(c_v,\lambda c_v)\le q(L+M).
\]

For a nonbacktracking path $ee'$ from $v$, let $I_e,I_{ee'}$ be the
open ideal intervals beyond its first and second walls. The positive
distance between the walls gives
\[
 \overline{I_{ee'}}\subset I_e,\qquad
 I_e\cap\partial_\infty P_v=\varnothing.
\]
Let $\widetilde F$ be the convex hull of the limit set. The action
preserves vertex types, so $d_T(v,\gamma v)\ge2$ for $\gamma\ne1$.
Thus $\gamma c_v$ lies beyond one of finitely many second walls, and
\[
 \partial_\infty\widetilde F
 =\overline{\Gamma_{\mathbf h}c_v}\cap\partial_\infty\HH
 \subset\bigcup_{ee'}\overline{I_{ee'}}
 \subset\bigcup_e I_e .
\]
Thus $\widetilde F\cap P_v$ is compact. With only two orbits of
regions, $F$ is compact and $\mathbf h\in\Omega_k$.

The lifts of $q_0$ are the centers at odd tree distance from the
initial center $o$. For $q\ge3$ the lower bound in
\eqref{eq:tree-length} exceeds $L+M$. Hence
\[
 \Gamma_{\mathbf h}h_1o\cap B(o,L+M)=\{h_1o,\ldots,h_ko\},
 \qquad n_{L+M}^{\mathbf h}(p_0,q_0)=k .
\]

To find the peripheral classes, truncate both regions at radius
$R>\max_j\rho_j$. The wall intervals match since
\[
 d_{\HH}(o,h_jz)=d_{\HH}(h_j^{-1}o,z)=d_{\HH}(o,z)
 \qquad(z\in W_j^-).
\]
The strips outside the disks glue to annular ends. Let $\pi_\pm$
be the positive cyclic successors of the wall labels. Each gluing
reverses boundary order, so the walk from $P_+$ reads
\[
 j\longmapsto\pi_-(j)\longmapsto\pi_+\pi_-(j)\longmapsto\cdots .
\]
Adjacent labels differ even at the return. Each cycle $\sigma_\nu$
of $\pi_+\pi_-$ thus gives a cyclically reduced loop with edge count
$q_\nu$ and geodesic length $b_\nu$, where
\[
 q_\nu=2|\sigma_\nu|\ge2,\qquad
 \sum_{\nu=1}^{n_Y}q_\nu=2k,\qquad
 q_\nu(L-C_0)\le b_\nu\le q_\nu(L+M).
\]
For $k=2$ both cycles traverse the same core circle in opposite
directions. For $k=3$ opposite cyclic orders give three cuffs and
equal orders give a one-holed torus.

At either center take a two-edge loop with distinct labels.
For its displacement $u$, translation length $\ell$ and distance
$d$ from the center to its axis,
\[
 2(L-C_0)\le\ell\le u\le2(L+M),\qquad
 \cosh d=\frac{\sinh(u/2)}{\sinh(\ell/2)}
 \le\frac{\sinh(L+M)}{\sinh(L-C_0)}.
\]
In each case the axis lies in $\widetilde F$, so
$\dist(p_0,F)+\dist(q_0,F)\lesssim_{M,\delta}1$.\qed

\subsection{Proof of Lemma~\ref{lem:campbell}}\label{sec:campbell}

On $X=\Gamma\backslash\HH$ group the geometric tuples by the
simultaneous conjugacy class of $(\gamma_j\gamma_1^{-1})_{j=1}^k$.
Fix a representative $(v_1,\ldots,v_k)$, so $v_1=1$, and write
$C=C_\Gamma(v_2,\ldots,v_k)$ for its centralizer.

For $\alpha\in\Gamma$ and $\beta=\alpha\gamma_1$,
\[
 \gamma_j\gamma_1^{-1}=\alpha^{-1}v_j\alpha
 \quad\Longleftrightarrow\quad
 \gamma_j=\alpha^{-1}v_j\beta .
\]
Two pairs give the same tuple exactly when
$\alpha'\alpha^{-1}=\beta'\beta^{-1}\in C$.

Take a measurable fundamental set $D_\Gamma$ of Haar mass $2\pi A$
for $\Gamma\backslash G$. Suppressing $Y,\mathbf t$ in $f$, we obtain
\begin{align*}
 &\int_{D_\Gamma^2}
 \sum_{(\alpha,\beta)\in C\backslash(\Gamma\times\Gamma)}
 f\big((x_1^{-1}\alpha^{-1}v_j\beta x_2)_{j=1}^k\big)
       \dd x_1\dd x_2\\
 &\qquad=
 \int_{C\backslash(G\times G)}
 f\big((x_1^{-1}v_jx_2)_{j=1}^k\big)\dd x_1\dd x_2 .
\end{align*}
Here $C$ acts by simultaneous left translation. In the last integral set
\[
 h_1=x_1^{-1}x_2,\qquad
 \lambda_j=x_1^{-1}v_jx_1,\qquad h_j=\lambda_jh_1
 \quad(2\le j\le k).
\]

For $k\ge3$ the translation groups along the distinct axes of
$v_2$ and $v_3$ intersect trivially. Hence
\[
 C\subset C_G(v_2,\ldots,v_k)\subset C_G(v_2)\cap C_G(v_3)=\{1\}.
\]

An outer marking $[\mathbf v]=[(v_2,\ldots,v_k)]$ of $F$ is an
ordered free basis of $\pi_1F$ up to simultaneous conjugation.
In $\operatorname{Mod}^+(F)$ boundary circles may be permuted and
their points may move freely.

Replace the circles by punctures. Since $\chi(F)=2-k<0$,
Dehn--Nielsen--Baer \cite[Theorem~8.8]{FM} gives
\[
 \operatorname{Stab}_{\operatorname{Mod}^+(F)}([\mathbf v])
 =\ker\big(\operatorname{Mod}^+(F)\to
             \operatorname{Out}(\pi_1F)\big)=\{1\}.
\]
Let $\Gamma_F$ be the stabilizer of a lift $\widetilde F$ of the
embedded core. A mapping class preserving the conjugacy class of
$\Gamma_F$ preserves $F$ up to isotopy. Indeed, after straightening
its boundary, the image of $F$ lifts to the convex hull of the limit
set of $\Gamma_F$, namely $\widetilde F$.

The normalizer of $\Gamma_F$ preserves $\widetilde F$. For
$z\in\widetilde F$, embeddedness and freeness give
\[
 \eta\in N_\Gamma(\Gamma_F)
 \ \Longrightarrow\
 \eta z\in\widetilde F\cap\Gamma z=\Gamma_F z
 \ \Longrightarrow\ \eta\in\Gamma_F .
\]
Thus ambient conjugacy on $F$ is inner. Every boundary permutation
extends over the connected $Y$, giving one ambient orbit per orbit
of outer markings.

For one representative of each orbit, label the cuffs and fix a
pants decomposition and seam origins. Let $T_j$ be the cuff twists,
$\operatorname{Stab}$ the stabilizer of the marked
embedding and $\operatorname{PMod}(Y)$ the mapping classes fixing each
cuff setwise. Restriction gives
\[
 1\longrightarrow\langle T_1,\ldots,T_n\rangle
       \cong\mathbb Z^n
 \longrightarrow\operatorname{Stab}
 \longrightarrow\operatorname{PMod}(Y)
 \longrightarrow1 .
\]
Representatives fixing $\partial Y$ pointwise extend by the identity.
Restriction to $F$ is trivial, so the kernel consists of the independent
twists along disjoint nonisotopic cuffs \cite[Proposition~3.20]{FM}.

On a one-holed torus the elliptic involution $\iota$ satisfies
\[
 \iota_*=-I\ \text{on }H_1(F;\mathbb Z)
 \quad\Longrightarrow\quad \iota[\mathbf v]\ne[\mathbf v].
\]
Thus each twist has full period $b_j$. For $0\le t_j<b_j$, with marked
coordinates on $F$ and labeled moduli on $Y$, the normalized WP density is
\begin{equation}\label{eq:core-volume}
 \begin{aligned}
 &\frac{\dd\operatorname{vol}_{\mathrm{WP},Y}}{V_{g,0}}
       \prod_{j=1}^n\dd b_j\dd t_j
       \prod_\alpha\dd\ell_\alpha\dd\tau_\alpha\\
 &\quad=
 \frac{V_{h_Y,n}(\mathbf b)}{V_{g,0}}
       \prod_{j=1}^n b_j\dd b_j
       \prod_\alpha\dd\ell_\alpha\dd\tau_\alpha
       \dd\PP_{\mathbf h}(Y,\mathbf t).
 \end{aligned}
\end{equation}
The generic stabilizer on $Y$ is trivial for large $g$, and seam
shifts preserve $\dd t_j/b_j$. Compare
\cite[Lemmas~7.2--7.3 and (7.4)--(7.5)]{Mir},
\cite[Example~2.6 and Remark~2.7]{AM}.

At fixed core coordinates let $q_*$ conjugate the holonomy section
of Lemma~\ref{lem:haar-fn} to $(v_j)_{j=2}^k$. By unimodularity,
\[
 q=x_1^{-1}q_*,\qquad
 \dd x_1\dd x_2=\dd q\dd h_1,\qquad
 \dd h_1\prod_{j=2}^k\dd\lambda_j=\prod_{j=1}^k\dd h_j .
\]
Substitution of \eqref{eq:haar-fn} in \eqref{eq:core-volume} gives
\begin{align*}
 &\frac{\dd x_1\dd x_2}{(2\pi A)^2}
 \frac{V_{h_Y,n}(\mathbf b)}{V_{g,0}}
 \prod_j b_j\dd b_j\prod_\alpha\dd\ell_\alpha\dd\tau_\alpha
       \dd\PP_{\mathbf h}\\
 &\quad=\frac1{(2\pi A)^2}\frac{V_{h_Y,n}(\mathbf b)}{V_{g,0}}
 \prod_j\frac{b_j}{J(b_j)}
       \dd h_1\prod_{j=2}^k\dd\lambda_j\,\dd\PP_{\mathbf h}\\
 &\quad=\frac{w_g(\mathbf h)}{(2\pi A)^2}
       \prod_{j=1}^k\dd h_j\,\dd\PP_{\mathbf h}.
\end{align*}

Conversely, $\mathbf h\in\Omega_k$ determines $F$ and the outer marking
$[(\lambda_2,\ldots,\lambda_k)]$. By freeness the marking map is unique
up to isotopy. For fixed $v_j$, two frame pairs giving $\mathbf h$ satisfy
\[
 x'_1x_1^{-1}=x'_2x_2^{-1}\in C_G(v_2,\ldots,v_k)=\{1\}.
\]
Glue $Y$ with twists $\mathbf t$. The inclusion of the lifted core
determines the development since the core has interior. We recover
the tuple from
\[
 (\tilde x,\tilde y)=(1,h_1),\qquad
 (\gamma_1,\ldots,\gamma_k)=(1,\lambda_2,\ldots,\lambda_k),
 \qquad \tilde x^{-1}\gamma_j\tilde y=h_j .
\]
Summing over the marking orbits and a disjoint measurable refinement
of the countable atlas counts each tuple once.

For $k=2$ the core is an oriented nonseparating geodesic $c^+$ of
length $\ell$. Its orientation labels the two sides. With $T_c$
the twist about $c^+$, cutting gives
\[
 1\longrightarrow\langle T_c\rangle\cong\mathbb Z
 \longrightarrow\operatorname{Stab}(c^+)
 \longrightarrow\operatorname{PMod}(Y)
 \longrightarrow1 .
\]
The twist integral contributes one factor of $\ell$,
\[
 \frac{\dd\operatorname{vol}_{\mathrm{WP},Y}}{V_{g,0}}\dd\ell\dd t
 =\frac{V_{g-1,2}(\ell,\ell)}{V_{g,0}}\,
       \ell\dd\ell\,\dd\PP_{\mathbf h}(Y,t)
 \qquad(0\le t<\ell).
\]
An axis reversal would be a half-turn in the torsion-free group
$\Gamma$. Since the embedded core is primitive, we have
\[
 v_2^{-1}\notin\{\gamma v_2\gamma^{-1}:\gamma\in\Gamma\},
 \qquad C=\langle v_2\rangle .
\]

Write $v_2=q_*e^{\ell H}q_*^{-1}$ and $q=x_1^{-1}q_*$. In the
frame integral the action is
\[
 (x_1,x_2)\mapsto(v_2^jx_1,v_2^jx_2)
 \quad\Longrightarrow\quad
 (h_1,q)\mapsto(h_1,qe^{-j\ell H})\qquad(j\in\mathbb Z).
\]
Since $q\mapsto qe^{uH}$ fixes $\lambda_2=qe^{\ell H}q^{-1}$,
\eqref{eq:axis-haar} gives
\[
 \ell\dd\ell\,(\dd q/\dd u)\int_0^\ell\dd u
 =\frac{\ell^2}{J(\ell)^2}\dd\lambda_2,\qquad
 \frac{V_{g-1,2}(\ell,\ell)}{V_{g,0}}\frac{\ell^2}{J(\ell)^2}
 =w_g(\mathbf h).
\]
In both cases Tonelli's theorem now gives \eqref{eq:campbell}.\qed

\subsection{Proof of Lemma~\ref{lem:returns}}\label{sec:return}

Thicken a simple orthogeodesic and the cuffs it meets to a pair of
pants. A contractible new cuff would make the arc inessential or
$Y$ an annulus. Parallel new cuffs or three original cuffs would
force $h_Y\le1$.

For $j$ complementary components of types $(h_i,n_i)$, \eqref{eq:ratio}
with $q=1$ gives
\[
 \sum_{i=1}^j(2h_i-2+n_i)=2h_Y-2+n-1,\qquad
 \sum_{\text{genera}}\frac{\prod_{i=1}^j V_{h_i,n_i}}{V_{h_Y,n}}
 \lesssim g^{-j}.
\]
Write $b_i$ $(i\in I)$ and $t_k$ for the original and interior cuff
lengths of the pants. By \eqref{eq:length} and Mirzakhani's formula
\cite[Lemma~7.3 and (7.4)--(7.5)]{Mir}, the mean counting measure
is bounded by
\[
 \frac{C}{g^j}
 \frac{\prod_{i\notin I}B(b_i)}{\prod_{i=1}^n B(b_i)}
 \prod_k t_k B(t_k)\dd t_k
 =\frac{C}{g^j}\frac{\prod_k J(t_k)\dd t_k}{\prod_{i\in I}B(b_i)} .
\]

Let $Q_j(S)$ count simple orthogeodesics of length at most $S$
with $j$ complementary components and all new cuffs interior.
By convexity each lies in its pants.

For a seam of length $r$ joining cuffs of lengths $b,b'$, we have
$j=1$. If $t$ is the third cuff length, the
\hyperlink{seam-formula}{hexagon identity} gives
\[
 \frac{J(t)\dd t}{B(b)B(b')}=bb'\sinh r\dd r.
\]
For a return of length $r$ to a cuff of length $b$, denote the
other cuff lengths by $t,t'$. Its feet divide the cuff into arcs
of lengths $v,b-v$, with $v$ on the side of $t$.

Reflection in the seams bisects the return. The pentagons in
Figure~\ref{fig:return} give
\[
 \cosh(t/2)=\sinh(r/2)\sinh(v/2),\qquad
 \cosh(t'/2)=\sinh(r/2)\sinh((b-v)/2).
\]
The ratio increases strictly in $v$, so $t,t'$ determine $v$ and then $r$. Thus
\[
 \begin{aligned}
 \left|\frac{\partial(\cosh(t/2),\cosh(t'/2))}
                   {\partial(r,v)}\right|
 &=\tfrac18\sinh r\,\sinh(b/2),\\
 \frac{J(t)J(t')}{B(b)}\dd t\dd t'&=b\sinh r\dd r\dd v .
 \end{aligned}
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=.55pt,
    seam/.style={densely dashed,thin},
    return/.style={draw=link,line width=1pt}]
 \begin{scope}[x=1cm,y=1cm]
  \begin{scope}
   \clip (-2.8,0) rectangle (2.8,1.7);
   \fill[black!6,even odd rule] (0,0) ellipse (2.64 and 1.45)
     (-1.14,0) circle (.56) (1.35,0) circle (.64);
  \end{scope}
  \draw (0,0) ellipse (2.64 and 1.45);
  \draw (-1.14,0) circle (.56) (1.35,0) circle (.64);
  \draw[seam] (-2.64,0)--(-1.70,0) (-.58,0)--(.71,0)
             (1.99,0)--(2.64,0);
  \draw[return] (0,-1.45)--(0,1.45);
  \node[left,inner sep=3pt] at (0,.56) {$r$};
  \node at (-1.14,0) {$t$};
  \node at (1.35,0) {$t'$};
  \node at (-1.52,1.47) {$v$};
  \node at (1.62,1.48) {$b-v$};
 \end{scope}
 \begin{scope}[shift={(6.72,0)},scale=4.35]
  \def\cuffA{(-.41537,.34723) arc (-105.334:-71.421:1.57071)}
  \def\sideA{(.50045,.37317) arc (-161.421:-136.254:.51436)}
  \def\cuffB{(.61642,.18139) arc (133.746:167.796:.99450)}
  \def\sideB{(.33205,-.32681) arc (77.796:104.262:1.57071)}
  \def\cuffC{(-.38696,-.33972) arc (14.262:45.170:.80097)}
  \def\sideC{(-.59855,.03100) arc (-44.830:-15.334:.71779)}
  \fill[black!6] \cuffA -- \sideA -- \cuffB -- \sideB --
                           \cuffC -- \sideC -- cycle;
  \draw \cuffA \cuffB \cuffC;
  \draw[seam] \sideA \sideB \sideC;
  \draw[return] (0,-.29131)--(0,.29131);
  \draw[thin] (0,.254)--(.037,.254)--(.037,.291)
              (0,-.254)--(.037,-.254)--(.037,-.291);
  \node[left] at (0,0) {$r/2$};
  \node at (-.212,.395) {$v/2$};
  \node at (.24,.407) {$(b-v)/2$};
  \node[left] at (-.471,-.148) {$t/2$};
  \node[right] at (.44,-.086) {$t'/2$};
 \end{scope}
\end{tikzpicture}
\caption{A return to the cuff of length $b$. The dashed seams cut the
pants into two isometric hexagons. The shaded half is drawn in the disk model.}
\label{fig:return}
\end{figure}

There are at most three seams and three returns per pair of pants,
up to reversal. Set
\[
 T_0=L-6\log L,\qquad T=L+R,\qquad U=T-T_0=6\log L+R.
\]
Since $bb'\le(C_0L)^2$ and $\int_0^b b\dd v=b^2\le(C_0L)^2$,
\[
 \begin{aligned}
 \E Q_j(S)&\lesssim \frac{L^2}{g^j}\int_0^S\sinh r\dd r
 \lesssim \frac{L^2e^S}{g^j}\qquad(j=1,2),\\
 \PP\{Q_1(T_0)+Q_2(T)>0\}
 &\lesssim L^2e^{T_0}/g+L^2e^T/g^2
 \lesssim L^{-4}+L^2/g .
 \end{aligned}
\]

Suppose $Q_1(T_0)=Q_2(T)=0$. If a return of length $r\le T$ cuts
off an original cuff of length $b'$, the pentagon gives the seam
length $d$ between the two original cuffs,
\[
 \sinh d=\frac{\cosh(r/2)}{\sinh(b'/2)}
 \le\frac{\cosh(T/2)}{\sinh(L/2)}=O_R(1).
\]
This contradicts $Q_1(T_0)=0$ since $d<T_0$. Thus all simple
orthogeodesics of length at most $T$ meet the conditions of $E_R(Y)$.

For distinct boundary lifts $c,c'$ in the universal cover of $Y$,
compactness of $\partial Y$ and local finiteness give the shortest length
\[
 r_{\min}=\min_{c\ne c'}d_{\HH}(c,c')>0 .
\]
Let $\gamma$ be a unit-speed orthogeodesic of length $r$. At a
self-intersection, equal tangents would force periodicity and opposite
tangents a stationary midpoint.

Deleting the loop leaves an essential path. Otherwise the two legs
would lift to distinct perpendiculars from one point to the same
boundary line. Thus
\begin{equation}\label{eq:delete-loop}
 \gamma(s)=\gamma(s+u),\quad u>0
 \quad\Longrightarrow\quad r-u\ge r_{\min}.
\end{equation}
A shortest orthogeodesic is therefore simple, so $r_{\min}\ge T_0$.

For a nonsimple $\gamma$ with $r\le T$, take a shortest loop of
length $u$. It is simple off the crossing and lifts to a nonconstant
geodesic segment. Let $\alpha$ be its simple closed geodesic
representative and $a$ its length. By \eqref{eq:delete-loop},
\[
 0<a\le u\le r-r_{\min}\le T-T_0=U<L .
\]
Thus $\alpha$ is interior. Let $d_0$ be the distance from a lift of
the crossing to the axis of this loop, and $\ell$ the distance from
$\alpha$ to the cuff of length $b$ met by the shorter leg. Then
\[
 J(u)=J(a)\cosh d_0,\qquad
 \ell\le\frac{r-u}{2}+d_0 .
\]
Using $\sinh(x+d_0)\le e^x\cosh d_0$ for $x\ge0$ gives
\begin{equation}\label{eq:loop-seam}
 J(a)\sinh\ell\le e^{(T-u)/2}J(u)\le e^{T/2}.
\end{equation}
Cut along $\alpha$ and take a shortest seam of length $\ell$ to
a nearest copy. If the third cuff were an original boundary of
length $b'$, the seam between $b,b'$ would satisfy
\[
 \cosh d=\frac{\cosh(a/2)+\cosh(b/2)\cosh(b'/2)}
                  {\sinh(b/2)\sinh(b'/2)}=O(1)
 \qquad(a<L\le b,b'),
\]
again contradicting $Q_1(T_0)=0$. The other copy of $\alpha$ is
also excluded, since gluing would give $h_Y=1$.

The resulting embedded pants in $Y$ have interior cuffs of lengths
$a,t$. Their mean counting measure is bounded by
\[
 \frac Cg\frac{J(a)J(t)}{B(b)}\dd a\dd t
 =\frac{Cb}g J(a)^2\sinh\ell\dd\ell\dd a .
\]
By \eqref{eq:loop-seam},
\[
 \int_{\{\ell\ge0:\,J(a)\sinh\ell\le e^{T/2}\}}\sinh\ell\dd\ell
 =\sqrt{1+\frac{e^T}{J(a)^2}}-1\le\frac{e^{T/2}}{J(a)} .
\]
Hence the expected number of such pants is at most
\[
 \frac{CLe^{T/2}}g\int_0^U J(a)\dd a
 \lesssim \frac Lg e^{(T+U)/2}\lesssim L^4g^{-1/2}.
\]
Markov's inequality and the bounds for $Q_1,Q_2$ give
\eqref{eq:short-returns}.\qed

\subsection{Proof of Lemma~\ref{lem:extend}}\label{sec:extend}

If $k\delta>2\pi$ then $N_{k,\delta}=0$. Otherwise fix a tuple
$\mathbf h$ counted by $N_{k,\delta}$ and put $R=M+2C$ with $C$ from
\eqref{eq:separation}. In $\Gamma_{\mathbf h}\backslash\HH$ choose
\[
 \omega:p\to p_0,\qquad \omega':q_0\to q,\qquad
 p,q\in F,\quad \ell(\omega),\ell(\omega')\le C .
\]
Project $\omega,\omega'$ to $X$ and, for each segment $h$ in $W_M$, put
\[
 \alpha(h)=\omega h\omega',\qquad \alpha_j=\alpha(h_j),\qquad
 \ell(\alpha(h))\le L+R .
\]
Lift $\omega^{-1}$ from $o$ to $\tilde p\in\HH$. Identify $\pi_1(X,p)$
with $\tilde x^{-1}\Gamma\tilde x$ via $\tilde p$. Cancelling $\omega'$ gives
\[
 [\alpha(h)\alpha_1^{-1}]\longleftrightarrow hh_1^{-1},\qquad
 \pi_1(F,p)\longleftrightarrow\Gamma_{\mathbf h}.
\]
Since $\alpha_1$ lifts from $p$ to $q$, \eqref{eq:separation} gives
for $h$ in the window
\[
 \alpha(h)\text{ lifts from }p\text{ to }q
 \quad\Longleftrightarrow\quad
 hh_1^{-1}\in\Gamma_{\mathbf h}
 \quad\Longleftrightarrow\quad h\in\{h_1,\ldots,h_k\}.
\]
By convexity the $\alpha_j$ deform into $F$ relative to their endpoints.
For any additional $h$, the geodesic $\gamma$ representing $\alpha(h)$
must leave $F$.

A geodesic joining two points on a boundary lift stays on that lift,
so every excursion is essential. On $E_R(Y)$ their number $j$ satisfies
\[
 1\le j\le\frac{\ell(\gamma)}{L-6\log L}
 \le\frac{L+R}{L-6\log L}<2 .
\]
Straighten the unique excursion to its simple orthogeodesic $\beta$.
Absorbing the endpoint slides into paths $A_1,A_2$ in $F$ gives
\[
 [\alpha(h)]=[A_1\beta A_2],\qquad L-6\log L\le\ell(\beta)\le L+R .
\]

Let $P$ be the pair of pants determined by $\beta$ and $I$ the
index set of its cuffs on $\partial Y$. On $E_R(Y)$, gluing $P$ to
$F$ gives an embedded $F'$ with geodesic boundary and connected
complement. Hence
\[
 \chi(F')=\chi(F)-1=1-k,\qquad
 \#\pi_0(\partial F')=(n_Y-|I|)+(3-|I|).
\]
For $k=2$ this gives a pair of pants if $|I|=1$ and a one-holed
torus if $|I|=2$.

Cutting $P$ along $\beta$ gives one annulus for a seam and two for
a return. Retract each onto the boundary containing the cut. This fixes
the old cuffs pointwise and retracts $F'$ onto $F\cup\beta$ even if the
feet coincide after gluing.

Deform $\alpha_1$ into $F$ relative to its endpoints. The loop
$A_1\beta A_2\alpha_1^{-1}$ now traverses the new edge once, so
van Kampen's theorem gives
\[
 \pi_1(F',p)\cong\pi_1(F\cup\beta,p)
 =\pi_1(F,p)*\langle[\alpha(h)\alpha_1^{-1}]\rangle .
\]
The lift $C'$ of $F'$ through $\tilde p$ is an intersection of
half-planes, hence simply connected. Its stabilizer is therefore
\[
 \Gamma'=\langle\Gamma_{\mathbf h},hh_1^{-1}\rangle
         =\Gamma_{\mathbf h}*\langle hh_1^{-1}\rangle .
\]
Compactness of $F'$ gives
\[
 \partial_\infty C'=\overline{\Gamma'\tilde p}\cap\partial_\infty\HH .
\]
Each boundary line of $C'$ is an axis of an element of $\Gamma'$.
Every interior point lies on a chord ending on these axes or at
infinity. Hence
\[
 C'=\operatorname{Hull}(\partial_\infty C'),\qquad F'=\Gamma'\backslash C'.
\]
Thus $F'$ is the convex core of the enlarged tuple. Every extension
is geometric for all twists and, when $k=2$, all axial positions. Hence
\[
 U_{k,\delta}\le\sum_{\mathbf h\ \text{counted by }N_{k,\delta}}
                    \one_{E_R(Y)^c}.
\]
The supremum below is over separated tuples in $W_M$, for which
$L\le b_j\le4kL$ by \eqref{eq:separation}. Combining \eqref{eq:campbell},
\eqref{eq:short-returns} and \eqref{eq:tuple-mean} gives
\[
 \begin{aligned}
 \E U_{k,\delta}
 &\le \E N_{k,\delta}\sup_{\mathbf h}\PP_{\mathbf h}\{E_R(Y)^c\}\\
 &\lesssim_{k,M,\delta}
   (L^{-4}+L^2/g+L^4g^{-1/2})\E N_{k,\delta}=o(1).
 \end{aligned}\tag*{\qedsymbol}
\]

\section{The curvature form and the projection kernels}\label{app:kernels}

\subsection{The Green kernel}

For $z,w\in X=\Gamma\backslash\HH$ choose lifts $\tilde z,\tilde w$.
The segments joining $z$ to $w$ correspond to the lifts
$\gamma\tilde w$, $\gamma\in\Gamma$. We express $G_X$ in terms
of the kernel $G_0$ of $P_0$.

\begin{lemma}\label{lem:green-kernels}
At distance $r>0$ the plane kernel satisfies
\begin{equation}\label{eq:green-plane}
 G_0(r)=\frac{\cosh r\log\coth(r/2)-1}{\pi}
       =\frac{4}{3\pi}e^{-2r}+O(e^{-4r})\qquad(r\to\infty).
\end{equation}
Moreover,
\[
 \begin{gathered}
 G_X(z,w)=\sum_{\gamma\in\Gamma}
 G_0(d_{\HH}(\tilde z,\gamma\tilde w)),\\
 \int_XG_X(z,w)\dd A_w
 =\int_{\HH}G_0(d_{\HH}(o,w))\dd A_w=1.
 \end{gathered}
\]
Both kernels are positive off the diagonal, and
$\|P_X\|,\|P_0\|\le1$.
\end{lemma}
\begin{proof}
For $t>1$ set
\[
 Q_1(t)=\frac t2\log\frac{t+1}{t-1}-1
       =\sum_{n\ge1}\frac{t^{-2n}}{2n+1}.
\]
Direct differentiation gives
\[
 \Delta_{\HH}Q_1(\cosh r)
 =\big((t^2-1)Q_1'(t)\big)'\big|_{t=\cosh r}
 =2Q_1(\cosh r).
\]
Set $G(r)=\pi^{-1}Q_1(\cosh r)$. Then
\[
 \pi\sinh r\,G'(r)=\sinh^2 r\log\coth(r/2)-\cosh r,
\]
and the logarithmic formula at zero and the series at infinity give
\[
 \begin{aligned}
 G(r)&=-\pi^{-1}\log r+O(1),&
 \pi\sinh r\,G'(r)&\longrightarrow-1 &&(r\downarrow0),\\
 G(r)&=\frac4{3\pi}e^{-2r}+O(e^{-4r}),&
 \pi\sinh r\,G'(r)&\longrightarrow0 &&(r\to\infty).
 \end{aligned}
\]
Thus, in the sense of distributions and by radial integration,
\[
 (I-\Delta_{\HH}/2)G(d_{\HH}(o,\cdot))=\delta_o,
 \qquad
 2\pi\int_0^\infty G(r)\sinh r\dd r
 =\pi\big[\sinh r\,G'(r)\big]_0^\infty=1.
\]
The integral operator with kernel $G$ has norm at most one by the
Schur test. Integration by parts gives, for $f\in C_c^\infty(\HH)$,
\[
 \int_{\HH}G(d_{\HH}(z,w))(I-\Delta_{\HH}/2)f(w)\dd A_w=f(z).
\]
Essential self-adjointness of $\Delta_{\HH}$ identifies this operator
with $P_0$, proving \eqref{eq:green-plane}.

Put $a=\sys(X)/3$. The balls $B(\gamma\tilde w,a)$ are disjoint, so
\[
 \#\{\gamma:j\le d_{\HH}(\tilde z,\gamma\tilde w)<j+1\}
 \le\frac{b(j+1+a)}{b(a)}\lesssim_X e^j
 \qquad(j\ge0).
\]
By \eqref{eq:green-plane} the periodization converges locally uniformly off
the lifted diagonal. Applying $I-\Delta_X/2$ distributionally in
$z$ and unfolding in $w$ give
\[
 \begin{aligned}
 (I-\Delta_X/2)\sum_{\gamma\in\Gamma}
 G_0(d_{\HH}(\tilde z,\gamma\tilde w))&=\delta_w,\\
 \int_X\sum_{\gamma\in\Gamma}
 G_0(d_{\HH}(\tilde z,\gamma\tilde w))\dd A_w&=1.
 \end{aligned}
\]
Invertibility of $I-\Delta_X/2$ identifies the sum with $G_X$.
Positivity follows from the series for $Q_1$, and the mass identity
again gives the Schur bound.
\end{proof}

\subsection{The curvature tensor on the real exterior square}

We derive \eqref{eq:form} in an $L^2$-orthonormal basis
$u_1,\ldots,u_m$ of $H_X$. In the metric $\lambda_X^2|dz|^2$,
a harmonic Beltrami coefficient is $\lambda_X^{-2}\overline\varphi$
for a holomorphic quadratic differential $\varphi\,dz^2$.
A matrix $C\in\mathbb C^{m\times m}$ represents the tensor
\[
 K_C(z,w)=\sum_{i,j=1}^m C_{ij}u_i(z)\overline{u_j(w)}.
\]
On the underlying real space put $Jv=\mathrm i v$ and
$\langle v,w\rangle_{\R}=\operatorname{Re}\langle v,w\rangle$.
With the normalization of Section~\ref{sec:wpoperator}, the
isometry to the real WP tangent space is
\[
 v\longmapsto\frac{v+\bar v}{\sqrt2},\qquad
 \left\langle\frac{v+\bar v}{\sqrt2},\frac{w+\bar w}{\sqrt2}
       \right\rangle_{\mathrm{WP}}=\langle v,w\rangle_{\R}.
\]
Let $R_X$ be the pullback of the WP curvature form to
$\bigwedge_{\R}^2H_X$. For real orthonormal $v,w$,
$R_X(v\wedge w,v\wedge w)$ is the sectional curvature.
To relate bivectors to tensors, equip the Hermitian matrices
$\operatorname{Herm}(m)$ with the inner product $(C,D)\mapsto\tr(CD)$.
In column coordinates put
\[
 (J\wedge J)(v\wedge w)=Jv\wedge Jw,\qquad
 \Phi(v\wedge w)=\frac{vw^*-wv^*}{2\mathrm i}.
\]

\begin{lemma}\label{lem:curvature-identification}
The restriction $\Phi:\ker(J\wedge J-I)\longrightarrow\operatorname{Herm}(m)$
is a surjective isometry, and
\[
 \begin{aligned}
 -R_X(\xi,\xi)
 &=\langle S_XK_{\Phi(\xi)},K_{\Phi(\xi)}\rangle,
 &&\xi\in\bigwedge_{\R}^2H_X,\\
 \ker R_X&=\ker(J\wedge J+I),
 &\operatorname{rank}R_X&=m^2.
 \end{aligned}
\]
Complexification identifies $S_X$ with the negative of the restriction
of the curvature operator to the orthogonal complement of its kernel.
\end{lemma}
\begin{proof}
For $\xi=v\wedge w$ and $\eta=u\wedge t$, multiplication of rank-one
matrices gives
\[
 \begin{aligned}
 \tr\big(\Phi(\xi)\Phi(\eta)\big)
 &=\frac12\operatorname{Re}\big(
   \langle v,u\rangle\langle t,w\rangle
   -\langle v,t\rangle\langle u,w\rangle\big)\\
 &=\left\langle\frac{I+J\wedge J}{2}\xi,\eta\right\rangle_{\R}.
 \end{aligned}
\]
The second equality uses
$\operatorname{Im}\langle v,u\rangle=\langle v,Ju\rangle_{\R}$.
By bilinearity,
\[
 \Phi^*\Phi=\frac{I+J\wedge J}{2},\qquad
 \ker\Phi=\ker(J\wedge J+I).
\]
For the matrix units $E_{ij}$,
\[
 \Phi(u_i\wedge Ju_i)=-E_{ii},\qquad
 \Phi(u_i\wedge u_j)=\frac{E_{ij}-E_{ji}}{2\mathrm i},\qquad
 \Phi(u_i\wedge Ju_j)=-\frac{E_{ij}+E_{ji}}2.
\]
These matrices span $\operatorname{Herm}(m)$.

Let $R_X^{\mathbb C}$ be the complex multilinear extension of the
WP curvature tensor before pullback. For $f,h\in L^2(X)$ put
$[f,h]_X=\int_X fP_Xh\dd A$. With $P_X=-2(\Delta_X-2I)^{-1}$,
the curvature formula \cite[\S\S3, 5]{Wol} reads
\[
 R_X^{\mathbb C}(u_i,\bar u_j,u_k,\bar u_l)
 =[u_i\bar u_j,u_k\bar u_l]_X+[u_i\bar u_l,u_k\bar u_j]_X.
\]
For $C=\Phi(v\wedge w)$ the wedge of the images of $v,w$ is
\[
 \frac{v+\bar v}{\sqrt2}\wedge\frac{w+\bar w}{\sqrt2}
 =\frac{v\wedge w+\bar v\wedge\bar w}{2}
   +\mathrm i\sum_{i,j}C_{ij}u_i\wedge\bar u_j.
\]
The K\"ahler symmetries annihilate both pure terms. For any real
bivector $\xi$, set $C=\Phi(\xi)$. Then $K_C(w,z)=\overline{K_C(z,w)}$
since $C=C^*$, so $\delta_XK_C$ is real and
\[
 \begin{aligned}
 -R_X(\xi,\xi)
 &=\sum_{i,j,k,l}C_{ij}C_{kl}R_X^{\mathbb C}(u_i,\bar u_j,u_k,\bar u_l)\\
 &=[\delta_XK_C,\delta_XK_C]_X
   +\int_{X^2}G_X(z,w)K_C(z,w)K_C(w,z)\dd A_z\dd A_w\\
 &=\langle P_X\delta_XK_C,\delta_XK_C\rangle
   +\int_{X^2}G_X(z,w)|K_C(z,w)|^2\dd A_z\dd A_w.
 \end{aligned}
\]
For $C,D\in\operatorname{Herm}(m)$, symmetry in $z,w$ gives
\[
 \int_{X^2}G_XK_C\overline{K_D}\dd A_z\dd A_w
 =\overline{\int_{X^2}G_XK_C\overline{K_D}\dd A_z\dd A_w}.
\]
Both polarized terms are thus real on $\operatorname{Herm}(m)$.
Extending to all complex matrices gives \eqref{eq:form}, with
\[
 \begin{aligned}
 \|K_C\|_2^2&=\sum_{i,j}|C_{ij}|^2=\tr(CC^*),\\
 \langle T_fK_C,K_C\rangle
   &=\int_{X^2}f|K_C|^2\dd A_z\dd A_w
      \qquad(f\in L^1(X^2)).
 \end{aligned}
\]
By Lemma~\ref{lem:green-kernels},
\[
 C\ne0\quad\Longrightarrow\quad
 \langle T_{G_X}K_C,K_C\rangle>0.
\]
Hence $\ker R_X=\ker\Phi$ and the complexification of
$\operatorname{Herm}(m)$ identifies the restriction of $-R_X$
with $S_X$, including multiplicities. For $\|v\|_2=1$ the same
calculation gives
\[
 \Phi(v\wedge Jv)=-vv^*,\qquad
 -R_X(v\wedge Jv,v\wedge Jv)=2[|v|^2,|v|^2]_X.\qedhere
\]
\end{proof}

The last identity agrees with \cite[\S2.2.2]{WW}. Wu
\cite[Theorem~1.1(2)]{Wu} gives the kernel as
$\operatorname{im}(I-J\wedge J)$. For real coordinates see
\cite[Proposition~4.3]{Wu} and \cite[Proposition~3.5]{WW}.

Scaling the metric by $c>0$ multiplies the covariant curvature
tensor by $c$ and the exterior square metric by $c^2$. The convention
of \cite[(6)]{Wol12} therefore gives
\[
 \begin{aligned}
 2\operatorname{Re}\langle\cdot,\cdot\rangle_{L^2}
 &\longmapsto\operatorname{Re}\langle\cdot,\cdot\rangle_{L^2},\\
 (s_j,Z_X(p))&\longmapsto(2s_j,2^pZ_X(p)).
 \end{aligned}
\]

\subsection{The Bergman kernel}

We next express the projection kernel $B_X$ in terms of the
projection kernel $B_0$ onto $H_0$. Write $d^2z$ for Euclidean area
in the disk. In disk frames a lifted Beltrami coefficient $\mu$
transforms by
\[
 j_\gamma(w)=\frac{\gamma'(w)}{\overline{\gamma'(w)}},\qquad
 \mu(\gamma w)=j_\gamma(w)\mu(w).
\]

\begin{lemma}\label{lem:bergman-kernels}
In disk frames the projection kernel on $\HH$ satisfies
\begin{equation}\label{eq:bergman-plane}
 \begin{aligned}
 B_0(z,w)&=\rho_0\,
   \frac{(1-|z|^2)^2(1-|w|^2)^2}{(1-\bar z w)^4},\\
 |B_0(z,w)|&=\rho_0\cosh^{-4}\!\big(d_{\HH}(z,w)/2\big),
 \qquad \rho_0=\frac3{4\pi}.
 \end{aligned}
\end{equation}
In the frames on $X$ induced by $\tilde z,\tilde w$,
\[
 B_X(z,w)=\sum_{\gamma\in\Gamma}
 B_0(\tilde z,\gamma\tilde w)j_\gamma(\tilde w),\qquad
 \rho(z)=B_X(z,z)>0,\qquad \int_X\rho\dd A=m.
\]
\end{lemma}
\begin{proof}
Writing the quadratic differential as $4f(z)\,dz^2$ gives
the harmonic Beltrami coefficient $(1-|z|^2)^2\overline{f(z)}$.
Thus
\[
 \begin{aligned}
 \|(1-|z|^2)^2\overline f\|_2^2
 &=4\int_{|z|<1}|f(z)|^2(1-|z|^2)^2\,d^2z,\\
 \|(1-|z|^2)^2\bar z^n\|_2^2
 &=4\pi\int_0^1t^n(1-t)^2\dd t
 =\frac{8\pi}{(n+1)(n+2)(n+3)}.
 \end{aligned}
\]
The orthogonal expansion and the distance formula give
\[
 \begin{aligned}
 B_0(z,w)
 &=(1-|z|^2)^2(1-|w|^2)^2
   \sum_{n\ge0}\frac{(n+1)(n+2)(n+3)}{8\pi}(\bar z w)^n\\
 &=\rho_0\frac{(1-|z|^2)^2(1-|w|^2)^2}{(1-\bar z w)^4},\\
 \cosh^2\!\big(d_{\HH}(z,w)/2\big)
 &=\frac{|1-\bar z w|^2}{(1-|z|^2)(1-|w|^2)}.
 \end{aligned}
\]

For a bounded harmonic Beltrami coefficient
$\mu(w)=(1-|w|^2)^2\overline{f(w)}$,
\[
 \int_{\HH}|B_0(0,w)\mu(w)|\dd A_w
 \le4\pi\rho_0\|\mu\|_\infty<\infty.
\]
Angular integration therefore gives
\[
 \int_{\HH}B_0(0,w)\mu(w)\dd A_w
 =4\pi\rho_0\overline{f(0)}\int_0^1(1-t)^2\dd t
 =\mu(0).
\]
The covariance
\[
 B_0(\gamma z,\gamma w)
 =j_\gamma(z)B_0(z,w)\overline{j_\gamma(w)}
\]
holds for every orientation-preserving disk isometry $\gamma$,
so the same reproducing identity holds at every point.

Let $B$ denote the sum in the formula for $B_X$.
The orbit bound in the proof of Lemma~\ref{lem:green-kernels} and
\eqref{eq:bergman-plane} give locally uniform convergence.
Covariance gives the deck rule in $\tilde z$, and
$B(z,w)/(1-|\tilde z|^2)^2$ is antiholomorphic in $\tilde z$.
Hence $B(\cdot,w)\in H_X$. Inverting the deck transformations gives
\[
 \begin{aligned}
 \overline{B(w,z)}
 &=\sum_{\gamma\in\Gamma}
   B_0(\gamma\tilde z,\tilde w)\overline{j_\gamma(\tilde z)}\\
 &=\sum_{\gamma\in\Gamma}
   B_0(\tilde z,\gamma^{-1}\tilde w)j_{\gamma^{-1}}(\tilde w)
 =B(z,w).
 \end{aligned}
\]
For $\mu\in H_X$, its lift $\tilde\mu$ is bounded. Unfolding yields
\[
 \int_X B(z,w)\mu(w)\dd A_w
 =\int_{\HH}B_0(\tilde z,v)\tilde\mu(v)\dd A_v
 =\tilde\mu(\tilde z)=\mu(z).
\]
Hence $B$ is the kernel of the orthogonal projection onto $H_X$,
so $B=B_X$ and
\[
 \rho(z)=\sum_{i=1}^m|u_i(z)|^2,\qquad
 \int_X\rho\dd A=\sum_{i=1}^m\|u_i\|_2^2=m.
\]
Write $\omega_X$ for the canonical bundle. By Riemann--Roch,
\[
 \deg\omega_X^{-1}(z)=3-2g<0,\qquad
 h^0(\omega_X^2(-z))=3g-4=m-1<h^0(\omega_X^2).
\]
Evaluation at $z$ is therefore nonzero, and $\rho(z)>0$.
\end{proof}

\subsection{Uniform estimates}

The periodizations in Lemmas~\ref{lem:green-kernels} and
\ref{lem:bergman-kernels} give uniform bounds on the tails of
both kernels. Fix $\eps>0$.

\begin{lemma}\label{lem:kernel-estimates}
For every $T\ge0$,
\begin{equation}\label{eq:tails}
 \begin{aligned}
 &\sup_{z\in X}\int_{\{w:\ d_X(z,w)>T\}}
   \big(|B_X(z,w)|+G_X(z,w)\big)\dd A_w\\
 &\quad\le2\pi\int_T^\infty
   \big(\rho_0\cosh^{-4}(r/2)+G_0(r)\big)\sinh r\dd r
 \lesssim e^{-T}.
 \end{aligned}
\end{equation}
Also,
\[
 \sys(X)\ge\eps\quad\Longrightarrow\quad
 \sup_{z,w\in X}|B_X(z,w)|\lesssim_\eps1 .
\]
\end{lemma}
\begin{proof}
Every lift of $\{w:d_X(z,w)>T\}$ lies outside
$B(\tilde z,T)$. Unfolding the positive majorants gives the first
inequality in \eqref{eq:tails}. For $r\ge1$,
\[
 \big(\rho_0\cosh^{-4}(r/2)+G_0(r)\big)\sinh r\lesssim e^{-r}.
\]
The integral over $0<r<1$ is finite by
$G_0(r)=-\pi^{-1}\log r+O(1)$, proving the last bound in
\eqref{eq:tails}. If $\sys(X)\ge\eps$, the orbit estimate is uniform,
and
\[
 |B_X(z,w)|
 \lesssim_\eps\sum_{j\ge0}e^je^{-2j}\lesssim_\eps1.\qedhere
\]
\end{proof}

Fix $H\ge0$ and $p\in X$ with
$\iota=\inj(p)\ge2H+1$. Take $\tilde z,\tilde w$ within $H$ of a lift
of $p$ and use the induced frames. On the diagonal the Green kernel
difference denotes the sum over $\gamma\ne1$.

\begin{lemma}\label{lem:local-kernels}
The error from retaining only the identity term satisfies
\begin{equation}\label{eq:kernel-local}
 \begin{aligned}
 &|B_X(z,w)-B_0(\tilde z,\tilde w)|
  +|G_X(z,w)-G_0(d_{\HH}(\tilde z,\tilde w))|\\
 &\hspace{35mm}\lesssim e^{-2(\iota-H)}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For $\gamma\ne1$ and $\gamma_1\ne\gamma_2$ in $\Gamma$,
the triangle inequality gives
\[
 \begin{aligned}
 d_{\HH}(\tilde z,\gamma\tilde w)&\ge2\iota-2H,\\
 d_{\HH}(\gamma_1\tilde w,\gamma_2\tilde w)&\ge2(\iota-H)\ge2.
 \end{aligned}
\]
Packing unit balls gives at most $b(j+2)/b(1)\lesssim e^j$ orbit
points at distance in $[j,j+1)$ from $\tilde z$. The nonidentity
terms in \eqref{eq:kernel-local} are thus bounded by a constant times
\[
 \sum_{j\ge\lfloor2\iota-2H\rfloor}e^je^{-2j}
 \lesssim e^{-2(\iota-H)}.\qedhere
\]
\end{proof}

To compute traces we use the evaluation vectors from
Section~\ref{sec:wpoperator}. In unitary frames the projection
kernel $B_X^{(2)}$ onto $H_X^{(2)}$ satisfies
\[
 e_{z,w}(z',w')=B_X^{(2)}((z',w'),(z,w))
                 =B_X(z',z)\overline{B_X(w',w)}.
\]
The same formula with $B_0$ gives $B_0^{(2)}$ on $\HH^2$.
Write $ee^*$ for the map $K\mapsto\langle K,e\rangle e$.
Let $f\ge0$ be integrable on $X^2$.

\begin{lemma}\label{lem:evaluation-bounds}
The evaluation vectors on $X^2$ satisfy
\begin{equation}\label{eq:evaluation-resolution}
 \|e_{z,w}\|^2=\rho(z)\rho(w),\qquad
 \int_{X^2}e_{z,w}e_{z,w}^*\dd A_z\dd A_w=I_{H_X^{(2)}}.
\end{equation}
Furthermore,
\[
 \tr T_f=\int_{X^2}f(z,w)\rho(z)\rho(w)\dd A_z\dd A_w.
\]
On the plane, $\|e_{z,w}\|^2=\rho_0^2$ and the
integral identity in \eqref{eq:evaluation-resolution} holds weakly.
\end{lemma}
\begin{proof}
The orthonormal product basis gives
\[
 \|e_{z,w}\|^2=\sum_{i,j}|u_i(z)\overline{u_j(w)}|^2
             =\rho(z)\rho(w).
\]
For $K\in H_X^{(2)}$,
\[
 \left\langle\left(\int_{X^2}e_{z,w}e_{z,w}^*\dd A_z\dd A_w\right)K,K\right\rangle
 =\int_{X^2}|K(z,w)|^2\dd A_z\dd A_w=\|K\|_2^2.
\]
For $K\in H_0^{(2)}$ the same argument gives the weak identity.
Integrating the rank-one operators against $f$ gives
\[
 T_f=\int_{X^2}f(z,w)e_{z,w}e_{z,w}^*\dd A_z\dd A_w,
 \qquad
 \tr T_f=\int_{X^2}f(z,w)\|e_{z,w}\|^2\dd A_z\dd A_w.\qedhere
\]
\end{proof}

We apply these bounds to the two terms of \eqref{eq:form} and
their counterparts in $S_0$ on the plane.

\begin{lemma}\label{lem:operator-bounds}
For $\sys(X)\ge\eps>0$,
\begin{equation}\label{eq:norm}
 \|S_X\|\le2\|\rho\|_\infty\lesssim_\eps1,\qquad
 \tr S_X\le2m\|\rho\|_\infty\lesssim_\eps A.
\end{equation}
On the plane, $\|S_0\|\le2\rho_0$.
\end{lemma}
\begin{proof}
For $K\in H_X^{(2)}$, evaluation in the second variable yields
\[
 |K(z,w)|^2\le\rho(w)\int_X|K(z,v)|^2\dd A_v.
\]
Using $\|P_X\|\le1$ and the unit mass of $G_X$,
\[
 \begin{aligned}
 \langle P_X\delta_XK,\delta_XK\rangle
 &\le\|\delta_XK\|_2^2
 \le\int_X\rho(z)\int_X|K(z,v)|^2\dd A_v\dd A_z
 \le\|\rho\|_\infty\|K\|_2^2,\\
 \int_{X^2}G_X(z,w)|K(z,w)|^2\dd A_z\dd A_w
 &\le\int_X\left(\int_XG_X(z,w)\rho(w)\dd A_w\right)
       \left(\int_X|K(z,v)|^2\dd A_v\right)\dd A_z\\
 &\le\|\rho\|_\infty\|K\|_2^2.
 \end{aligned}
\]
Thus $\|S_X\|\le2\|\rho\|_\infty$. Replacing $X$ by $\HH$ and
$\rho$ by $\rho_0$ gives $\|S_0\|\le2\rho_0$.

For the trace use the product basis and Lemma~\ref{lem:evaluation-bounds}.
\[
 \begin{aligned}
 \tr(\delta_X^*P_X\delta_X)
 &=\sum_{i,j}\langle P_X(u_i\bar u_j),u_i\bar u_j\rangle
 \le\sum_{i,j}\|u_i\bar u_j\|_2^2
 =\int_X\rho^2\dd A,\\
 \tr T_{G_X}
 &=\int_{X^2}G_X(z,w)\rho(z)\rho(w)\dd A_z\dd A_w
 =\langle P_X\rho,\rho\rangle
 \le\int_X\rho^2\dd A
 \le m\|\rho\|_\infty.
 \end{aligned}
\]
Together with Lemma~\ref{lem:kernel-estimates} and $m=\rho_0A$,
these bounds prove \eqref{eq:norm}.
\end{proof}

\section{Localization of the curvature form}\label{app:local}

\subsection{Proof of Lemma~\ref{lem:area}}\label{sec:balls}

Recall the count $n_T$ from Section~\ref{sec:arcs}.
For fixed $w$, unfolding the lifts of $z$ gives
\[
 \int_X n_T(z,w)\dd A_z=b(T),\qquad
 \one_{\{n_T(z,w)\ge1\}}=\one_{B(w,T)}(z).
\]
The area deficit is therefore
\begin{equation}\label{eq:deficit}
 \Delta(T)=\int_{X^2}(n_T-1)_+\dd A_z\dd A_w
      =A b(T)-\int_X\vol B(w,T)\dd A_w .
\end{equation}
In polar coordinates about a lift of $w$, let $a_w(r)$ be the
fraction of directions in which the Dirichlet domain reaches
radius $r$. Convexity makes $a_w$ nonincreasing. Hence
\[
 \frac{\vol B(w,T)}{b(T)}
 =\frac{\int_0^T a_w(r)\sinh r\dd r}{\int_0^T\sinh r\dd r}
 \quad\text{is nonincreasing in }T>0.
\]
Thus $\Delta(T)/(A b(T))$ is nondecreasing.
Fix $d>0$ and put $\lambda_d=e^{-d}/4$. Boundedness gives $L^1$
convergence in \eqref{eq:void} at $s=-d$. Conditioning on $X$ yields
\[
 \frac{1}{A^2}\int_X\vol B(w,L-d)\dd A_w
 =\E\!\left[\frac{\vol B(y(o),L-d)}A\,\middle|\,X\right]
 \pto1-e^{-\lambda_d}.
\]
Since $b(L-d)/A\to\lambda_d$,
\begin{equation}\label{eq:balls}
 \frac{\Delta(L-d)}{A b(L-d)}
       \pto 1-\frac{1-e^{-\lambda_d}}{\lambda_d}
            \longrightarrow0\quad(d\to\infty).
\end{equation}

Fix $r_*>0$ and $T>2r_*$. If $\inj(w)\le r_*$, choose a lift $\tilde w$
and a nonidentity deck transformation $\gamma$ with
$d_{\HH}(\tilde w,\gamma\tilde w)\le2r_*$. Then
\[
 v\in B(\tilde w,T-2r_*)\quad\Longrightarrow\quad
 v\ne\gamma v,\qquad d_{\HH}(\tilde w,\gamma v)
 \le 2r_*+d_{\HH}(\tilde w,v)\le T .
\]
Unfolding at $w$ and using $n_T\one_{\{n_T\ge2\}}\le2(n_T-1)_+$ gives
\[
 b(T-2r_*)\vol\{w:\inj(w)\le r_*\}
 \le\int_{X^2} n_T\one_{\{n_T\ge2\}}\dd A_z\dd A_w
 \le 2\Delta(T).
\]
Take $T=2r_*+1$. For $L-d\ge T$, monotonicity gives
\[
 \frac{\vol\{\inj\le r_*\}}A
 \le\frac{2b(2r_*+1)}{b(1)}
       \frac{\Delta(L-d)}{A b(L-d)} .
\]
Apply \eqref{eq:balls}, first letting $g\to\infty$ and then
$d\to\infty$. For the area of the thin part with $r_*=(\log g)/6$,
see Mirzakhani \cite[\S4.4, pp.~293--294]{Mir13}.

For $r_*\ge1$, \eqref{eq:kernel-local} gives
$\rho(z)=\rho_0+O(e^{-2r_*})$ on $\{\inj(z)>r_*\}$.
Since $\int_X\rho\dd A=m$,
\[
 \frac{\|\rho-\rho_0\|_1}A
 =\frac2A\int_X(\rho_0-\rho)_+\dd A
 \le 2\rho_0\frac{\vol\{\inj\le r_*\}}A+O(e^{-2r_*}).
\]
Let $g\to\infty$ and then $r_*\to\infty$ to obtain \eqref{eq:rho}.\qed

\subsection{Short and long segments}

Take $0\le M\le R$ and suppose $\sys(X)\ge\eps>0$.
For $1/4<\alpha<1/2$ put $\kappa=1-2\alpha$. For a positive
operator $T$ on $H_X^{(2)}$ set
\[
 I_\alpha(T)=\int_{X^2}
       \langle T e_{z,w},e_{z,w}\rangle^\alpha\dd A_z\dd A_w .
\]

\begin{lemma}\label{lem:short}
The two outer terms in \eqref{eq:split} satisfy
\begin{equation}\label{eq:short}
 \begin{aligned}
 \tr E_-^\alpha&\lesssim_\eps I_\alpha(E_-)
 \lesssim_{\eps,\alpha} Ae^R(e^{-\kappa R}+e^{-\kappa M}),\\
 \tr E_+&\lesssim_\eps Ae^{R-M}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Jensen's inequality at the normalized evaluation vector and
\eqref{eq:evaluation-resolution} give
\[
 \begin{aligned}
 \langle T^\alpha e_{z,w},e_{z,w}\rangle
 &\le \|e_{z,w}\|^{2-2\alpha}\langle Te_{z,w},e_{z,w}\rangle^\alpha,\\
 \tr T^\alpha&\le\|\rho\|_\infty^{2-2\alpha}I_\alpha(T)
 \lesssim_\eps I_\alpha(T).
 \end{aligned}
\]
For $E_+$, Lemma~\ref{lem:evaluation-bounds} and unfolding give
\[
 \tr E_+\le 2\pi Ae^{2R}\|\rho\|_\infty^2
          \int_{R+M}^\infty G_0(r)\sinh r\dd r
       \lesssim_\eps Ae^{R-M}.
\]

To estimate $I_\alpha(E_-)$ put $a=\min(1/4,\eps/4)$.
Let $\{z_i\}_{i=1}^n$ be a maximal $a$-separated set in $X$ and
$C_i$ the corresponding Voronoi cells, with ties broken by index. Then
\[
 C_i\subset B(z_i,a),\qquad
 n\le\frac{A}{b(a/2)},\qquad \vol(C_i)\le b(a).
\]
Set $K_i(p)=\sup_{z\in C_i}|B_X(z,p)|^2$ and choose lifts
$\tilde z_i,\tilde p$. Each $z\in C_i$ lifts to $B(\tilde z_i,a)$.
Periodizing \eqref{eq:bergman-plane} and using $2\alpha<1$ gives
\[
 K_i(p)^\alpha
 \lesssim \left(\sum_{\gamma\in\Gamma}
                 e^{-2d_{\HH}(\tilde z_i,\gamma\tilde p)}\right)^{2\alpha}
 \le \sum_{\gamma\in\Gamma}
                 e^{-4\alpha d_{\HH}(\tilde z_i,\gamma\tilde p)}.
\]
Since $4\alpha>1$, unfolding gives
\[
 \int_X K_i(p)^\alpha\dd A_p
 \lesssim 2\pi\int_0^\infty e^{-4\alpha r}\sinh r\dd r
 \lesssim_\alpha1.
\]
For integers $j\ge0$ define
\[
 \Sigma_j=\{(i,h):j\le d_X(z_i,z_h)<j+1\},\qquad
 a_{ih}=\int_{C_i\times C_h}G_X^{[0,R-M)}(z,w)\dd A_z\dd A_w .
\]
The disks $B(z_h,a/2)$ have disjoint interiors. For fixed $i$,
those with $(i,h)\in\Sigma_j$ lie in $B(z_i,j+2)$, and $d_X(z,w)\ge j-2a$
on $C_i\times C_h$. Hence \eqref{eq:tails} gives
\begin{align*}
 |\Sigma_j|&\le \frac{A b(j+2)}{b(a/2)^2}\lesssim_\eps Ae^j,\\
 \sum_{(i,h)\in \Sigma_j}a_{ih}
 &\le \int_X\int_{\{w:d_X(z,w)\ge(j-2a)_+\}}
                   G_X(z,w)\dd A_w\dd A_z\lesssim Ae^{-j},\\
 \sum_{(i,h)\in \Sigma_j}a_{ih}^\alpha
 &\le |\Sigma_j|^{1-\alpha}
          \left(\sum_{(i,h)\in \Sigma_j}a_{ih}\right)^\alpha
   \lesssim_{\eps,\alpha} Ae^{\kappa j}.
\end{align*}
Since $0\le P_X\le I$,
\begin{align*}
 e^{-2R}\langle E_-e_{p,q},e_{p,q}\rangle
 &\le \|\delta_Xe_{p,q}\|^2
       +\sum_{i,h}a_{ih}K_i(p)K_h(q)\\
 &\le \sum_i\vol(C_i)K_i(p)K_i(q)
       +\sum_{i,h}a_{ih}K_i(p)K_h(q).
\end{align*}
The coefficient $a_{ih}$ vanishes when $d_X(z_i,z_h)\ge R-M+2a$.
Subadditivity, followed by integration in $p,q$, therefore gives
\begin{align*}
 e^{-2\alpha R}I_\alpha(E_-)
 &\lesssim_\alpha\sum_i\vol(C_i)^\alpha+\sum_{i,h}a_{ih}^\alpha\\
 &\lesssim_{\eps,\alpha} A
       +A\sum_{0\le j\le R-M+1}e^{\kappa j}
 \lesssim_{\eps,\alpha} A(1+e^{\kappa(R-M)}).
\end{align*}
Multiplying by $e^{2\alpha R}=e^{(1-\kappa)R}$ proves
\eqref{eq:short}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:multi}}\label{sec:multi}

Fix $c\ge0$ and $d>0$. For $I_g=[a_g,L-b_g]$ as in
Section~\ref{sec:thresholds}, eventually $\sup I_g+c\le L-d$
since $b_g\to\infty$. By \eqref{eq:deficit},
$M_T\le2\Delta(T)$. Monotonicity of $\Delta(T)/b(T)$ and
$b(T)\le\pi e^T$ give
\[
 \sup_{R\in I_g}\frac{M_{R+c}}{Ae^R}
 \le 2\pi e^c\,\frac{\Delta(L-d)}{A b(L-d)} .
\]
Letting $g\to\infty$ and then $d\to\infty$ in \eqref{eq:balls}
proves \eqref{eq:multi}.\qed

\subsection{Plane moments in a length window}

For $M>0$, recall the symbols of Section~\ref{sec:thresholds}.
With $U_1,U_2$ independent gamma variables of shape $3$ and rate $2$,
\[
 v_M(s)=\frac4{3\pi}e^{-2s}\one_{\{|s|\le M\}},\qquad
 m_M(u)=\E v_M(u-\log(U_1U_2)).
\]
For $\theta,\phi\in S^1$ use the half-plane charts $Z,W$ from
the proof of Lemma~\ref{lem:finite-window}. Their heights are
$p_\theta(z),p_\phi(w)$. Choose the phase so that $\psi$ is the
normalized evaluation vector at $(\mathrm i,\mathrm i)$. For $s\in\R$ put
\[
 T^0_{s,M}=T_{v_M(s-\log(\operatorname{Im} Z\operatorname{Im} W))}
       \quad\text{on }H_0^{(2)}.
\]

\begin{lemma}\label{lem:window-plane}
For every integer $k\ge1$,
\begin{equation}\label{eq:window-plane}
 \pi\rho_0^2\int_\R e^s v_M(s)
   \langle(T^0_{s,M})^{k-1}\psi,\psi\rangle\dd s
 =\frac1{4\pi}\int_\R e^u m_M(u)^k\dd u .
\end{equation}
\end{lemma}
\begin{proof}
In the coordinate $Z=t+\mathrm i v$, an element of $H_0$ has
coefficient $v^2\overline{\varphi(Z)}$ with $\varphi$ holomorphic.
The squared norm is
\[
 \|\varphi\|^2=\int_\R\int_0^\infty
       |\varphi(t+\mathrm i v)|^2v^2\dd v\dd t<\infty.
\]
Take the unitary Fourier transform in $t$ with phase $e^{-\mathrm i\xi t}$.
On every strip $0<v_0<v<v_1$ we have $\varphi\in L^2(dt\,dv)$.
The Cauchy--Riemann equation gives in distributions
\[
 \partial_v\widehat\varphi=-\xi\widehat\varphi,\qquad
 \partial_v(e^{\xi v}\widehat\varphi)=0,\qquad
 \widehat\varphi(\xi,v)=a(\xi)e^{-\xi v}
\]
for a locally square-integrable $a$. By Plancherel,
\[
 \|\varphi\|^2=\int_\R\int_0^\infty
           |a(\xi)|^2v^2e^{-2\xi v}\dd v\dd\xi .
\]
The inner integral diverges for $\xi\le0$ unless $a(\xi)=0$.
Thus $a$ vanishes almost everywhere on $(-\infty,0]$ and
\[
 \varphi(t+\mathrm i v)=\frac1{\sqrt{2\pi}}\int_0^\infty
                 a(\xi)e^{\mathrm i \xi t-\xi v}\dd\xi,
 \qquad
 \|\varphi\|^2=\int_0^\infty |a(\xi)|^2\frac{\dd\xi}{4\xi^3}.
\]
Conversely, suppose the last integral is finite. For every integer $j\ge0$,
\[
 \int_0^\infty |a(\xi)|\xi^j e^{-\xi v}\dd\xi
 \le\left(\int_0^\infty\frac{|a(\xi)|^2}{4\xi^3}\dd\xi\right)^{1/2}
     \left(\int_0^\infty4\xi^{2j+3}e^{-2\xi v}\dd\xi\right)^{1/2}.
\]
The Fourier integral converges locally uniformly and defines a
holomorphic function with the stated norm. Write $W=t'+\mathrm i v'$.
Taking tensor products gives the unitary representation
$K\mapsto\widehat K$ of $H_0^{(2)}$ at horizontal frequencies
$-\xi,\eta$ with $\xi,\eta>0$,
\begin{align*}
 K(t+\mathrm i v,t'+\mathrm i v')&=\frac{v^2(v')^2}{2\pi}
   \int_{(0,\infty)^2}\widehat K(\xi,\eta)
       e^{-\mathrm i \xi t+\mathrm i\eta t'-\xi v-\eta v'}\dd\xi\dd\eta,\\
 \|K\|^2&=\int_{(0,\infty)^2}|\widehat K(\xi,\eta)|^2
                   \frac{\dd\xi\dd\eta}{16\xi^3\eta^3},\qquad
 \rho_0=\frac1{2\pi}\int_0^\infty4\xi^3e^{-2\xi}\dd\xi.
\end{align*}
For $j=3,4$ let $\gamma_j$ denote the gamma law of shape $j$ and rate $2$.
Dividing the evaluation vector at $(\mathrm i,\mathrm i)$ by its norm $\rho_0$ gives
\[
 \widehat\psi(\xi,\eta)=\frac{16\xi^3\eta^3}{2\pi\rho_0}e^{-\xi-\eta},
 \qquad
 |\widehat\psi(\xi,\eta)|^2\frac{\dd\xi\dd\eta}{16\xi^3\eta^3}
          =\gamma_4(\dd\xi)\gamma_4(\dd\eta).
\]
Thus $\xi$ has law $\gamma_4$ at evaluation. At fixed $\xi$ the
rescaled height $u_1=\xi v$ has law $\gamma_3$ under the normalized
weight in the norm integral,
\begin{equation}\label{eq:frequency}
 \gamma_4(\dd\xi)=\frac{4\xi^3e^{-2\xi}}{2\pi\rho_0}\dd\xi,
 \qquad
 4\xi^3v^2e^{-2\xi v}\dd v=\gamma_3(\dd u_1).
\end{equation}
Applying Plancherel to the quadratic form in the two horizontal
variables and setting $u_2=\eta v'$ gives the multiplier
\begin{align*}
 \widehat{T^0_{s,M}K}(\xi,\eta)
 &=\widehat K(\xi,\eta)\int_{(0,\infty)^2}
     v_M\big(s+\log(\xi\eta)-\log(u_1u_2)\big)
                      \gamma_3(\dd u_1)\gamma_3(\dd u_2)\\
 &=m_M(s+\log(\xi\eta))\widehat K(\xi,\eta).
\end{align*}
For every integer $k\ge1$,
\[
 \langle(T^0_{s,M})^{k-1}\psi,\psi\rangle
 =\int_{(0,\infty)^2}m_M(s+\log(\xi\eta))^{k-1}
                     \gamma_4(\dd\xi)\gamma_4(\dd\eta).
\]
The change of variables $u=s+\log(\xi\eta)$ gives
\[
 e^s\dd s=\frac{e^u\dd u}{\xi\eta},\qquad
 \xi^{-1}\gamma_4(\dd\xi)=\frac23\gamma_3(\dd\xi).
\]
Since $U_1,U_2$ have law $\gamma_3$, the left side of
\eqref{eq:window-plane} becomes
\[
 \pi\rho_0^2\left(\frac23\right)^2
 \int_\R e^u m_M(u)^{k-1}\E v_M(u-\log(U_1U_2))\dd u
 =\frac1{4\pi}\int_\R e^u m_M(u)^k\dd u .
\]
All integrals are finite, since
\[
 0\le m_M\le\|v_M\|_\infty,\qquad
 \int_\R e^u m_M(u)\dd u
       =\E[U_1U_2]\int_\R e^s v_M(s)\dd s<\infty.\qedhere
\]
\end{proof}

\subsection{The trace on the surface}

Fix $M>0$ and take $I_g=[a_g,L-b_g]$ as in
Section~\ref{sec:thresholds}, with $a_g>M$ for large $g$.
We compare $Q_{R,M}$ in \eqref{eq:split} with the distance
compression $T_{R,M}=T_{v_M(d_X-R)}$ and use \eqref{eq:window-plane}
to compute the limiting trace. Let $f:[0,\infty)\to\R$ be continuous
and vanish near zero.

\begin{lemma}\label{lem:windowtrace}
As $g\to\infty$,
\begin{align}
 \sup_{R\in I_g}\frac{\|Q_{R,M}-T_{R,M}\|_{\mathrm{tr}}}{Ae^R}
    &\pto 0,\label{eq:middle-error}\\
 \sup_{R\in I_g}\left|
 \frac{\tr f(T_{R,M})}{Ae^R}
 -\frac{1}{4\pi}\int_{\R}e^u f(m_M(u))\dd u\right|
    &\pto 0.\label{eq:window-multiplier}
\end{align}
\end{lemma}

\begin{proof}[\upshape\bfseries Proof of (\ref{eq:middle-error})]
Fix $\eps>0$ and work on $\{\sys(X)\ge\eps\}$.
All estimates are uniform in $R\in I_g$. For real $h\in L^1(X^2)$,
apply Lemma~\ref{lem:evaluation-bounds} to $h_+$ and $h_-$ to obtain
\[
 \|T_h\|_{\mathrm{tr}}\le\tr T_{|h|}
 \le\|\rho\|_\infty^2\|h\|_{L^1(X^2)}
 \lesssim_\eps\|h\|_{L^1(X^2)}.
\]
Distance spheres in the cover have zero area. Dominated convergence
and the trace bound give continuity of $Q_{R,M}$ and $T_{R,M}$ in
$R$ for the trace norm. Both suprema thus reduce to a countable dense
subset of $I_g$.

By \eqref{eq:green-plane},
\[
 \sup_{\substack{R\in I_g\\|s|\le M}}
       |e^{2R}G_0(R+s)-v_M(s)|\lesssim_M e^{-2a_g}.
\]
Write $n_{R+M}=n_{R+M}(z,w)$. Both symbols vanish if $n_{R+M}=0$.
If $n_{R+M}=1$, the unique segment realizes $d_X(z,w)$. Hence
\[
 \left|e^{2R}G_X^{[R-M,R+M]}(z,w)-v_M(d_X(z,w)-R)\right|
 \le C_Me^{-2a_g}\one_{\{n_{R+M}=1\}}
       +C_M n_{R+M}\one_{\{n_{R+M}\ge2\}}.
\]
Unfolding and \eqref{eq:multi} give
\begin{align*}
 \int_{X^2}n_{R+M}\dd A_z\dd A_w&=A b(R+M),\\
 \sup_{R\in I_g}\frac{\|Q_{R,M}-T_{R,M}\|_{\mathrm{tr}}}{Ae^R}
 &\lesssim_{\eps,M}e^{-2a_g}+
        \sup_{R\in I_g}\frac{M_{R+M}}{Ae^R}\pto0.
\end{align*}
Let $\eps\downarrow0$ and use \eqref{eq:thick}.
\end{proof}

\begin{proof}[\upshape\bfseries Proof of (\ref{eq:window-multiplier})]
Work on $\{\sys(X)\ge\eps\}$ for fixed $\eps>0$. For an integer
$k\ge1$ write $p_j=(z_j,w_j)$, $\dd A(p_j)=\dd A_{z_j}\dd A_{w_j}$
and $p_{k+1}=p_1$. The product kernel $B_X^{(2)}$ gives
\begin{equation}\label{eq:window-cycle}
 \tr T_{R,M}^k
 =\int_{(X^2)^k}\prod_{j=1}^k
    v_M(d_X(z_j,w_j)-R)\,B_X^{(2)}(p_j,p_{j+1})
    \prod_{j=1}^k\dd A(p_j).
\end{equation}
Write $d_\infty$ for the maximum of the coordinate distances on
$X^2$ or $\HH^2$. For $H\ge1$, \eqref{eq:tails} gives
\[
 \sup_p\int_{X^2}|B_X^{(2)}(p,q)|\dd A(q)\lesssim1,\qquad
 \sup_p\int_{d_\infty(p,q)>H}|B_X^{(2)}(p,q)|\dd A(q)
                    \lesssim e^{-H}.
\]
For $k\ge2$, bound one factor by $\sup|B_X^{(2)}|\lesssim_\eps1$
and integrate the remaining path from its ends toward $p_1$.
For each edge longer than $H$, take the supremum on a different
edge and use the tail bound on the long edge. Summing gives
\begin{align*}
 &\int_{(X^2)^{k-1}}\prod_{j=1}^k|B_X^{(2)}(p_j,p_{j+1})|
                         \prod_{j=2}^k\dd A(p_j)
                         \lesssim_{\eps,k}1,\\
 &\int_{(X^2)^{k-1}}\one_{\{\max_jd_\infty(p_j,p_{j+1})>H\}}
          \prod_{j=1}^k|B_X^{(2)}(p_j,p_{j+1})|
                         \prod_{j=2}^k\dd A(p_j)
                         \lesssim_{\eps,k}e^{-H}.
\end{align*}
For $k=1$ the single factor is $\rho(z_1)\rho(w_1)\lesssim_\eps1$
and the edge has length zero. The support in $p_1$ has measure at
most $A b(R+M)$. Thus restricting the steps in \eqref{eq:window-cycle}
to length at most $H$ costs $O_{\eps,k,M}(Ae^Re^{-H})$.

Fix $r_*>3kH$ and put $T=R+M+4kH$. Among pairs $p_1=(z_1,w_1)$
with $|d_X(z_1,w_1)-R|\le M$, retain those satisfying
\[
 n_T(z_1,w_1)=1,\qquad
 \min\{\inj(z_1),\inj(w_1)\}>r_*.
\]
Every contributing pair has $n_T\ge1$. By \eqref{eq:multi} and
\eqref{eq:rho},
\begin{equation}\label{eq:window-bad}
 \sup_{R\in I_g}
 \frac{M_T+2b(R+M)\vol\{\inj\le r_*\}}{Ae^R}\pto0.
\end{equation}
The numerator bounds both the measure of discarded pairs and
the integral of $n_{R+M}$ over pairs failing either condition.
A window segment with $d_X(z,w)<R-M$ has a distinct shorter lift,
so $n_T\ge2$ there as well. Indeed,
\begin{align*}
 &n_{R+M}\one_{\{n_T\ge2\}}
                         \le n_T\one_{\{n_T\ge2\}},\\
 &\int_{X^2}n_{R+M}(z,w)
       \big(\one_{\{\inj(z)\le r_*\}}+\one_{\{\inj(w)\le r_*\}}\big)
                \dd A_z\dd A_w
                         =2b(R+M)\vol\{\inj\le r_*\}.
\end{align*}

For a retained pair all $z_j,w_j$ lie within $kH$ of $z_1,w_1$,
respectively. For $\tilde z,\tilde z'$ in either lifted ball
and $\gamma\ne1$,
\[
 d_{\HH}(\tilde z,\gamma\tilde z')
       >2r_*-2kH>2kH\ge d_{\HH}(\tilde z,\tilde z'),
\]
so distances within each ball agree with plane distances.
The unique segment of length at most $T$ has length $R+s$,
$|s|\le M$. Moving its endpoints to $z_j,w_j$ changes the length
of each lift by at most $2kH$. The chosen lift and any other lift
have respective lengths $\ell_j,\ell'_j$ satisfying
\[
 \ell_j\le R+s+2kH\le T-2kH<\ell'_j .
\]
Thus the same lift realizes every $d_X(z_j,w_j)$.

Use the charts from Lemma~\ref{lem:finite-window} at $z_1,w_1$,
sending the two segment directions to infinity. Write
$p_j^0=(Z_j,W_j)$ for the local coordinates, so
$p_{k+1}^0=p_1^0=(\mathrm i,\mathrm i)$. Frame phases cancel in the
cycle. By \eqref{eq:kernel-local},
\[
 \prod_{j=1}^k B_X^{(2)}(p_j,p_{j+1})
 =\prod_{j=1}^k B_0^{(2)}(p_j^0,p_{j+1}^0)
       +O_{\eps,k}(e^{-2(r_*-kH)}).
\]
Integration over the fixed coordinate balls gives an error of
$O_{\eps,k,M,H}(e^{-2(r_*-kH)})$ after division by $Ae^R$.

Put $u_j(s)=s-\log(\operatorname{Im} Z_j\operatorname{Im} W_j)$. By \eqref{eq:buse} with
$R$ in place of $L$, uniformly on the coordinate balls for
$|s|\le M$,
\[
 d_{\HH}(Z_j,-e^{R+s}/W_j)-R=u_j(s)+\delta_j,\qquad
 \delta_1=0,\quad |\delta_j|\le\eta=C_{k,H,M}e^{-a_g}.
\]
For large $g$ we have $\eta\le1$. For $u\in\R$ and $|\delta|\le\eta$,
\[
 |v_M(u+\delta)-v_M(u)|
 \le C_M\left(\eta+\sum_{\pm}\one_{\{|u\pm M|\le\eta\}}\right).
\]
For each $j$ the exceptional intervals in $s$ have total length at
most $4\eta$, since $u_j(s)-s$ is constant. Telescoping gives
\[
 \int_{-M}^M\left|\prod_{j=1}^k v_M(u_j(s)+\delta_j)
                   -\prod_{j=1}^k v_M(u_j(s))\right|\dd s
 \lesssim_{k,M}\eta.
\]
For integrable $a$ supported on $[-M,M]$, unfolding gives
\[
 \frac1{Ae^R}\int_{X^2}\sum_{\gamma:z\to w}
       a(\ell(\gamma)-R)\dd A_z\dd A_w
 =\pi\int_{-M}^M a(s)(e^s-e^{-2R-s})\dd s .
\]
At fixed local coordinates the absolute difference above depends
on the segment only through $s$. Use that difference as $a$.
By positivity the error over retained pairs is at most
$\pi e^M\|a\|_1\lesssim_{k,M}\eta$.
After integration over the coordinate balls the cutoff error is
$O_{\eps,k,M,H}(e^{-a_g})$.

On the plane, removing the step restriction costs $O_{k,M}(e^{-H})$
by the same path estimate. Since $u_1(s)=s$ and the evaluation
vector at $p_1^0$ is $\rho_0\psi$, the full plane integral is
\[
 \int_{(\HH^2)^{k-1}}\prod_{j=1}^k
     v_M(u_j(s))B_0^{(2)}(p_j^0,p_{j+1}^0)\prod_{j=2}^k\dd A(p_j^0)
 =\rho_0^2v_M(s)\langle(T^0_{s,M})^{k-1}\psi,\psi\rangle .
\]
This is bounded uniformly in $s$ by $\rho_0^2\|v_M\|_\infty^k$.
Restore the omitted segments by \eqref{eq:window-bad} and unfold.
Replacing $\pi(e^s-e^{-2R-s})$ by $\pi e^s$ costs $O_{k,M}(e^{-2a_g})$.
Equation~\eqref{eq:window-plane} now gives
\[
 \begin{aligned}
 &\sup_{R\in I_g}\left|\frac{\tr T_{R,M}^k}{Ae^R}
               -\frac1{4\pi}\int_\R e^u m_M(u)^k\dd u\right|\\
 &\quad\le C_{\eps,k,M}\left(e^{-H}
        +\frac{\vol\{\inj\le r_*\}}A
        +\sup_{R\in I_g}\frac{M_{R+M+4kH}}{Ae^R}\right)
       +C_{\eps,k,M,H}\left(e^{-2(r_*-kH)}+e^{-a_g}\right).
 \end{aligned}
\]
First let $g\to\infty$ with $r_*,H$ fixed, then $r_*\to\infty$ and
finally $H\to\infty$. Equations~\eqref{eq:multi} and \eqref{eq:rho}
yield the moment limit on $\{\sys(X)\ge\eps\}$.

Set $C=\|v_M\|_\infty$. Since $f$ vanishes near zero, $f(t)/t$
extends continuously by zero at $t=0$. For every $\eta>0$ there is
a polynomial $P$ such that
\[
 |f(t)-tP(t)|\le\eta t\quad(0\le t\le C),\qquad
 0\le T_{R,M}\le CI,\qquad 0\le m_M\le C.
\]
The approximation error in \eqref{eq:window-multiplier} is at most
\[
 \eta\left(\frac{\tr T_{R,M}}{Ae^R}
             +\frac1{4\pi}\int_\R e^u m_M(u)\dd u\right)
 \le C_{\eps,M}\eta,
\]
where $\tr T_{R,M}\le\|\rho\|_\infty^2C A b(R+M)$.
Apply the moment limit to $tP(t)$, then let $\eta\downarrow0$
and $\eps\downarrow0$ using \eqref{eq:thick}.
\end{proof}

\section{The mean spectral measure of the Poisson operator}\label{app:law}

\subsection{One mark and the dependence on directions}\label{sec:one-mark}

We first compute the spectral measure at $\psi$ for a single mark.
For $\beta=(\theta,\phi)$ recall $p_\beta(z,w)=p_\theta(z)p_\phi(w)$.
The mark $(0,\beta)$ in \eqref{eq:Vrandom} gives the compression
$T_\beta=T_{4p_\beta^2/(3\pi)}$ on $H_0^{(2)}$ with form
\[
 q_\beta[f]=\frac4{3\pi}\int_{\HH^2}
      p_\beta(z,w)^2|f(z,w)|^2\dd A_z\dd A_w,
 \qquad \Dom q_\beta=\{f\in H_0^{(2)}:q_\beta[f]<\infty\}.
\]
Let $\gamma_4$ be the gamma law in \eqref{eq:frequency} and put
$\chi(\xi,\eta)=12/(\pi\xi^2\eta^2)$ for $\xi,\eta>0$.

\begin{lemma}\label{lem:one-mark-law}
The spectral measure $\mu(T_\beta,\psi)$ is atomless and satisfies
\[
 \mu(T_\beta,\psi)=\chi_*(\gamma_4\otimes\gamma_4),\qquad
 \supp\mu(T_\beta,\psi)=[0,\infty).
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:evaluation} gives
\begin{equation}\label{eq:angular-state}
 q_\beta[\psi_{(z,w)}]=\frac{16}{3\pi}p_\beta(z,w)^2,
 \qquad \sup_\beta q_\beta[\psi_{(z,w)}]<\infty.
\end{equation}
Thus $\Dom q_\beta$ contains the dense span of the evaluation
vectors. As in Lemma~\ref{lem:evaluation}, $q_\beta$ is closed and
$\ker T_\beta=\{0\}$.

Use the upper half-plane coordinates and phases of
Lemma~\ref{lem:window-plane} for the pair $\beta$.
Write $v$ for the first height and $-\xi,\eta$ for the horizontal
frequencies. By \eqref{eq:frequency},
\[
 \int_0^\infty v^2\big(4\xi^3v^2e^{-2\xi v}\big)\dd v
   =\frac3{\xi^2},\qquad
 \frac4{3\pi}\frac3{\xi^2}\frac3{\eta^2}=\chi(\xi,\eta).
\]
By Plancherel in the horizontal variables, the multiplier of
$T^0_{0,M}$ is $m_M(\log(\xi\eta))\uparrow\chi(\xi,\eta)$ as $M\to\infty$.
Its form increases to $q_\beta$, so $T_\beta$ has multiplier $\chi$.
The law at $\psi$ follows from \eqref{eq:frequency}.

For fixed $\xi>0$, $\eta\mapsto\chi(\xi,\eta)$ is a diffeomorphism
of $(0,\infty)$. The strictly positive density of $\gamma_4$ then
gives both atomlessness and the stated support.
\end{proof}

By Lemma~\ref{lem:one-mark-law} and the gamma moment formula
$\int\xi^p\gamma_4(\dd\xi)=2^{-p}\Gamma(4+p)/\Gamma(4)$ for $p>-4$,
\begin{equation}\label{eq:angular-moments}
 \begin{aligned}
 \|T_\beta^{-1/2}\psi\|^2
   &=\frac\pi{12}\left(\int\xi^2\gamma_4(\dd\xi)\right)^2
     =\frac{25\pi}{12},\\
 \langle T_\beta^{1/2}\psi,\psi\rangle
   &=\cstar\left(\int\xi^{-1}\gamma_4(\dd\xi)\right)^2
     =\cstar\left(\frac23\right)^2.
 \end{aligned}
\end{equation}

For the full process, let $\beta_j$ be the angular pair at the
arrival time $r_j$ of Section~\ref{sec:first-arrival}.
By \eqref{eq:Vrandom}, Tonelli's theorem and \eqref{eq:nu},
\[
 q=\sum_{(s,\beta)\in\mathcal P} e^{-2s}q_\beta
  =\sum_{j\ge1}\frac{q_{\beta_j}}{16r_j^2},\qquad
 \nu=\E\mu(T_V,\psi).
\]
For any angular pairs $(\beta_j)$ and nonnegative summable weights
$(c_j)$, \eqref{eq:angular-state} gives
\[
 \sum_jc_jq_{\beta_j}[\psi_{(z,w)}]
 \le\Big(\sup_\beta q_\beta[\psi_{(z,w)}]\Big)\sum_jc_j<\infty.
\]
Thus $\sum_jc_jq_{\beta_j}$ is densely defined.
Omitting zero weights, the partial sums increase to a closed form
on the domain where the sum is finite.

For the support and tail of $\nu$ we need the limit when one mark
dominates. Fix $\beta$ and let $\beta_{nj}$ be arbitrary angular
pairs. For $a_n>0$ and nonnegative summable rows $(c_{nj})_{j\ge1}$,
let $T_n$ have form
\[
 q_n=a_nq_\beta+\sum_{j\ge1}c_{nj}q_{\beta_{nj}},\qquad
 a_n\longrightarrow a>0,\qquad \sum_{j\ge1}c_{nj}\longrightarrow0.
\]

\begin{lemma}\label{lem:one-mark-limit}
In the strong operator and $1$-Wasserstein topologies, respectively,
\begin{equation}\label{eq:one-mark}
 (I+T_n)^{-1}\longrightarrow(I+aT_\beta)^{-1},\qquad
 \mu(T_n,\psi)\longrightarrow\mu(aT_\beta,\psi).
\end{equation}
\end{lemma}
\begin{proof}
In the Fourier coordinates of Lemma~\ref{lem:one-mark-law},
\eqref{eq:frequency} and \eqref{eq:angular-state} give, for $f\in\Dom q_\beta$,
\[
 \|f\|^2+q_\beta[f]=
 \int\left|\frac{\widehat f}{\widehat\psi}\right|^2
                 (1+\chi)\dd(\gamma_4\otimes\gamma_4),\qquad
 \int(1+\chi)\dd(\gamma_4\otimes\gamma_4)=1+\frac{16}{3\pi}.
\]
For $t,t'\in\R$ the map $f\mapsto\widehat f/\widehat\psi$ sends
the normalized evaluation vector at $(t+\mathrm i,t'+\mathrm i)$
in these frames to $e^{\mathrm i(t\xi-t'\eta)}$.
If $h$ in the weighted $L^2$ space above is orthogonal to all these
exponentials, then
\[
 \int h(\xi,\eta)e^{-\mathrm i(t\xi-t'\eta)}(1+\chi)
           \dd(\gamma_4\otimes\gamma_4)=0
 \quad((t,t')\in\R^2)
 \quad\Longrightarrow\quad h=0.
\]
Here Cauchy--Schwarz gives a finite measure, so Fourier uniqueness
applies. The translates therefore span a form core for $q_\beta$.
For $w$ in this span, the triangle inequality and \eqref{eq:angular-state} give
\[
 0\le q_n[w]-a_nq_\beta[w]
   \le\sup_{\beta'}q_{\beta'}[w]\sum_jc_{nj}\longrightarrow0.
\]
For $f\in H_0^{(2)}$ put
\[
 \begin{aligned}
 v_n&=(I+T_n)^{-1}f,&v&=(I+aT_\beta)^{-1}f,\\
 F_n(w)&=q_n[w]+\|w-f\|^2,&F(w)&=a q_\beta[w]+\|w-f\|^2.
 \end{aligned}
\]
The minimizers of $F_n$ and $F$ are $v_n$ and $v$, respectively.
For $w$ in the form core, completing the square gives
\[
 \begin{aligned}
 a_nq_\beta[v_n]&\le F_n(v_n)\le\|f\|^2,\\
 \|v_n-v\|^2+a q_\beta[v_n-v]
   &=F(v_n)-F(v)\\
   &\le F_n(w)-F(v)+\frac{|a_n-a|}{a_n}\|f\|^2.
 \end{aligned}
\]
Taking the upper limit and then the infimum over the core gives
\[
 \limsup_{n\to\infty}\big(\|v_n-v\|^2+a q_\beta[v_n-v]\big)
 \le\inf_w\big(F(w)-F(v)\big)=0.
\]
Since $(I+aT_\beta)^{-1}$ is injective on $H_0^{(2)}$, polynomial
approximation and inversion as in the proof of
Theorem~\ref{thm:mechanism} give weak convergence of the spectral
measures at $\psi$. Moreover,
\[
 \int y\dd\mu(T_n,\psi)(y)=q_n[\psi]
   \longrightarrow a q_\beta[\psi]
   =\int y\dd\mu(aT_\beta,\psi)(y).\qedhere
\]
\end{proof}

To measure the effect of the angles, compare $T_V$ with the
operator obtained by giving all marks the same angular pair.
Fix $\beta_*=(0,0)$ and put $c_j=1/(16r_j^2)$. Almost surely
$a=\sum_{j\ge1}c_j<\infty$. Write
\[
 v=R_V\psi,\qquad v_\beta=(I+aT_\beta)^{-1}\psi,\qquad
 Z=\langle v,\psi\rangle,\qquad Z_*=\langle v_{\beta_*},\psi\rangle .
\]
Given $(r_j)_{j\ge1}$, the $\beta_j$ are independent and uniform.

\begin{lemma}\label{lem:angular-extremum}
Under this conditional law,
\[
 \operatorname*{ess\,sup} Z=Z_*,\qquad \PP\{Z<Z_*\}=1 .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:one-mark-law},
$\langle v_\beta,\psi\rangle=Z_*$ for every $\beta$. Set
$F_\beta(f)=\|f-\psi\|^2+a q_\beta[f]$. Completing squares gives
\[
 \begin{aligned}
 1-Z_*&=\min_f F_\beta(f)=F_\beta(v_\beta),\\
 1-Z&=\min_f\sum_{j\ge1}\frac{c_j}a F_{\beta_j}(f)
              =\sum_{j\ge1}\frac{c_j}a F_{\beta_j}(v).
 \end{aligned}
\]
Since $v\in\Dom q\subset\Dom q_{\beta_j}$ for every $j$,
\begin{align*}
 Z_*-Z
 &=\sum_{j\ge1}\frac{c_j}{a}
       \big(\|v-v_{\beta_j}\|^2+a q_{\beta_j}[v-v_{\beta_j}]\big)\\
 &\ge\frac{c_1c_2}{a(c_1+c_2)}\|v_{\beta_1}-v_{\beta_2}\|^2 .
\end{align*}
For $\beta=(\theta,\phi)$ define the unitary rotation in disk
coordinates by $(U_\beta f)(z,w)=f(e^{-\mathrm i \theta}z,e^{-\mathrm i \phi}w)$.
Then
\[
 U_\beta\psi=\psi,\qquad
 q_\beta[U_\beta f]=q_{\beta_*}[f],\qquad
 v_\beta=U_\beta v_{\beta_*}.
\]
By \eqref{eq:bergman-plane}, the disk expansion of $v_{\beta_*}$
with coefficients $b_{kl}$ rotates to
\[
 v_\beta(z,w)=\psi(z,w)\sum_{k,l\ge0}
       b_{kl}e^{\mathrm i(k\theta-l\phi)}\bar z^k w^l .
\]
Since $\mu(T_{\beta_*},\psi)$ has no atoms, $v_{\beta_*}$ cannot be
a multiple of $\psi$. Thus $b_{kl}\ne0$ for some $k+l>0$.
The phases of this term for $\beta_1$ and $\beta_2$ differ almost
surely, so $v_{\beta_1}\ne v_{\beta_2}$ and $Z<Z_*$.

For the reverse bound on the essential supremum, let $f$ be a
finite linear combination of evaluation vectors. Then
\eqref{eq:bergman-plane} gives $|f(z,w)|\le C_f|\psi(z,w)|$.
Since $p_\theta(z)\le4/(1-|z|^2)$, in disk coordinates
\[
 p_\theta(z)^2p_\phi(w)^2|f(z,w)|^2\dd A_z\dd A_w
 \lesssim_f d^2z\,d^2w .
\]
Dominated convergence gives continuity of $F_\beta(f)$ in $\beta$.
The series below converges uniformly in the angles since
$\sum_j c_j=a$. The product law has full support, so evaluation
at the constant sequence $\beta_j=\beta_*$ gives
\[
 \operatorname*{ess\,sup}Z
 \ge\operatorname*{ess\,sup}\bigg(1-\sum_{j\ge1}\frac{c_j}aF_{\beta_j}(f)\bigg)
 \ge 1-F_{\beta_*}(f).
\]
Taking the supremum over the form core for $q_{\beta_*}$ from the
proof of Lemma~\ref{lem:one-mark-limit} yields
$\operatorname*{ess\,sup} Z\ge Z_*$.
\end{proof}

By Lemma~\ref{lem:angular-extremum}, the conditional law of $Z$
is nondegenerate. Since $0\le Z\le1$,
\begin{equation}\label{eq:angular-variance}
 \Var\!\left(\langle R_V\psi,\psi\rangle
      \,\middle|\,(r_j)_{j\ge1}\right)>0\qquad\text{almost surely}.
\end{equation}

\subsection{Density, support and upper tail}

For the mean measure $\nu$ in \eqref{eq:nu}, averaging over $r_1$
bounds the density. A single early arrival gives the leading tail term.

\begin{lemma}\label{lem:poissonlaw}
The measure $\nu$ has a density $f_\nu$ satisfying
\[
 \|f_\nu\|_\infty\le100\pi,\qquad \supp\nu=[0,\infty).
\]
Moreover,
\[
 \lim_{x\to\infty}\sqrt{x}\,\nu((x,\infty))=\frac{\cstar}{9},\qquad
 \lim_{x\to\infty}\frac{\nu((x,\infty))}{\PP\{V(o,o)>x\}}=\frac43.
\]
\end{lemma}
\begin{proof}
The joint density of $(r_1,r_2)$ is $e^{-r_2}\one_{\{0<r_1<r_2\}}$.
By independence of the angles and later increments, given
$\beta_1$ and $(r_j,\beta_j)_{j\ge2}$ the time $r_1$ is uniform on
$(0,r_2)$. Hence $t=1/(16r_1^2)$ has conditional density
\[
 \frac1{8r_2}t^{-3/2}\one_{\{t>1/(16r_2^2)\}}\le8r_2^2.
\]
Let $T'$ and $T(t)$ have respective forms
\[
 q'=\sum_{j\ge2}\frac{q_{\beta_j}}{16r_j^2},
 \qquad q'+tq_{\beta_1}\quad(t>0).
\]
Truncating the symbol as in \eqref{eq:capped} gives joint measurability
of $\mu(T(t),\psi)$ in $t$ and the conditioning variables.

For each integer $n\ge1$ put $B_n=\min(T_{\beta_1},nI)$ by spectral
calculus. Apply spectral averaging \cite[Theorem~2.1]{KV} with
perturbation $B_n$ and weight $\one_{(0,\infty)}$.
With $B_n^{1/2}$ on both sides the comparison constant is one,
so for every bounded open interval $J$,
\[
 \int_0^\infty B_n^{1/2}\one_J(T'+tB_n)B_n^{1/2}\dd t\le |J|I .
\]
Since $\ker B_n=\{0\}$ and \eqref{eq:angular-moments} gives
$\psi\in\Dom(B_n^{-1/2})$, testing on $B_n^{-1/2}\psi$ yields
\[
 \begin{aligned}
 \int_0^\infty\mu(T'+tB_n,\psi)(J)\dd t
   &\le |J|\|B_n^{-1/2}\psi\|^2,\\
 \|B_n^{-1/2}\psi\|^2
   &=\int_{(0,\infty)}\max\{y^{-1},n^{-1}\}
                          \dd\mu(T_{\beta_1},\psi)(y)
     \downarrow\frac{25\pi}{12}.
 \end{aligned}
\]
For each $t>0$ the forms of $T'+tB_n$ increase to that of $T(t)$.
Strong resolvent convergence, the open-set inequality and Fatou's
lemma give
\[
 \begin{aligned}
 \int_0^\infty\mu(T(t),\psi)(J)\dd t
 &\le\liminf_{n\to\infty}\int_0^\infty
                          \mu(T'+tB_n,\psi)(J)\dd t
 \le\frac{25\pi}{12}|J|,\\
 \nu(J)&\le8\E r_2^2\,\frac{25\pi}{12}|J|
       =100\pi|J|.
 \end{aligned}
\]
The last line uses the conditional density bound and
$\E r_2^2=\int_0^\infty r^3e^{-r}\dd r=6$.
The interval bound gives $\|f_\nu\|_\infty\le100\pi$.

For $0<c\le b$ isolate the first arrival on
$E_{b,c}=\{r_1\le c,\ r_2>b\}$. Let $U$ be uniform on $(0,1)$,
$\beta$ uniform on $S^1\times S^1$ and $(\tilde r_j,\tilde\beta_j)_{j\ge1}$
a copy of the marked arrivals, all independent.
By independent increments, $\PP(E_{b,c})=ce^{-b}$ and
\[
 \Law\big((r_1,\beta_1),(r_{j+1},\beta_{j+1})_{j\ge1}\mid E_{b,c}\big)
 =\Law\big((cU,\beta),(b+\tilde r_j,\tilde\beta_j)_{j\ge1}\big).
\]
Thus, given $E_{b,c}$, we may realize the form of $T_V$ as
\begin{equation}\label{eq:shifted-arrivals}
 \frac{q_\beta}{16c^2U^2}
   +\sum_{j\ge1}\frac{q_{\tilde\beta_j}}{16(b+\tilde r_j)^2}.
\end{equation}
By the strong law $\tilde r_j/j\to1$ almost surely. Hence
\[
 \sum_{j\ge1}\tilde r_j^{-2}<\infty,\qquad
 \sum_{j\ge1}(b+\tilde r_j)^{-2}\longrightarrow0
                       \quad(b\to\infty).
\]
Take $c=1$ in \eqref{eq:shifted-arrivals}. For any nonempty open
interval $J\subset(0,\infty)$, Lemma~\ref{lem:one-mark-law},
\eqref{eq:one-mark}, the open-set inequality and Fatou's lemma give
\[
 \liminf_{b\to\infty}\E[\mu(T_V,\psi)(J)\mid E_{b,1}]
 \ge\E\big[\mu((16U^2)^{-1}T_\beta,\psi)(J)\big]>0 .
\]
For all sufficiently large $b$ the conditional expectation is positive.
Since $\PP(E_{b,1})=e^{-b}>0$, we get $\nu(J)>0$ and $\supp\nu=[0,\infty)$.

For the upper tail fix $x>0$ and put $u=x^{-1/2}$ and
$Y_x=\mu(T_V/x,\psi)((1,\infty))$.
Fix $\delta>0$ and put $b=u/(4\sqrt\delta)$. In the form of $T_V/x$,
\[
 \frac{u^2}{16r_j^2}\ge\delta
 \quad\Longleftrightarrow\quad r_j\le b.
\]
By $0\le Y_x\le1$, the spectral first-moment bound and
\eqref{eq:angular-state},
\[
 \begin{aligned}
 \E[Y_x\one_{\{r_2\le b\}}]
 &\le \PP\{r_2\le b\}
 =\int_0^b r e^{-r}\dd r\le \frac{u^2}{32\delta},\\
 \E[Y_x\one_{\{r_1>b\}}]
 &\le\frac{16}{3\pi}\E\sum_{r_j>b}\frac{u^2}{16r_j^2}
 =\frac{u^2}{3\pi}\int_b^\infty\frac{\dd r}{r^2}
 =\frac{4u\sqrt\delta}{3\pi}.
 \end{aligned}
\]
On the remaining event $E_{b,b}$ exactly one arrival lies in
$(0,b]$. By \eqref{eq:shifted-arrivals} the conditional form of
$T_V/x$ can be represented as
\[
 \frac{\delta}{U^2}q_\beta+
 \sum_{j\ge1}\frac{u^2}{16(b+\tilde r_j)^2}q_{\tilde\beta_j},\qquad
 \sum_{j\ge1}\frac{u^2}{16(b+\tilde r_j)^2}
 \le\frac{u^2}{16}\sum_{j\ge1}\tilde r_j^{-2}
 \longrightarrow0\quad\text{almost surely}.
\]
By Lemma~\ref{lem:one-mark-law}, $\mu(aT_\beta,\psi)$ has no atom
at one and is independent of the choice of $\beta$ for each $a>0$.
Using $\PP(E_{b,b})=be^{-b}$, \eqref{eq:one-mark} and bounded
convergence, then substituting $a=\delta/U^2$, gives
\[
 \begin{aligned}
 \lim_{u\downarrow0}u^{-1}\E[Y_x\one_{E_{b,b}}]
 &=\frac{1}{4\sqrt{\delta}}
       \E\big[\mu(\delta U^{-2}T_\beta,\psi)((1,\infty))\big]\\
 &=\frac18\int_\delta^\infty a^{-3/2}
       \mu(aT_\beta,\psi)((1,\infty))\dd a=:I_\delta .
 \end{aligned}
\]
Since $\E Y_x=\nu((x,\infty))$,
\[
 I_\delta\le\liminf_{x\to\infty}\sqrt{x}\,\nu((x,\infty))
 \le\limsup_{x\to\infty}\sqrt{x}\,\nu((x,\infty))
 \le I_\delta+\frac{4\sqrt\delta}{3\pi}.
\]
Tonelli's theorem and \eqref{eq:angular-moments} yield
\[
 \lim_{\delta\downarrow0}I_\delta
 =\frac18\int_{(0,\infty)}
        \left(\int_{1/y}^\infty a^{-3/2}\dd a\right)
                       \dd\mu(T_\beta,\psi)(y)
 =\frac14\langle T_\beta^{1/2}\psi,\psi\rangle
 =\frac{\cstar}{9}.
\]
Finally, \eqref{eq:Levy} gives
$\sqrt{x}\,\PP\{V(o,o)>x\}\to1/\sqrt{12\pi}$ and hence the ratio
$\cstar\sqrt{12\pi}/9=4/3$.
\end{proof}

\subsection{Laplace and Mellin transforms}

For a probability measure $\mu$ on $[0,\infty)$, $t>0$ and real $p$ put
\[
 L_\mu(t)=\int_0^\infty e^{-ty}\dd\mu(y),\qquad
 M_\mu(p)=\int_{(0,\infty)}y^p\dd\mu(y).
\]
Bounds on $L_\nu$ control both the lower tail of $\nu$ and the
constants $D_p=9M_\nu(p)$ for $0<p<1/2$ in \eqref{eq:moment-constants}.

\begin{lemma}\label{lem:poisson-laplace}
For $t,x>0$,
\begin{equation}\label{eq:law-laplace}
 e^{-\sqrt{t/3}}\le L_\nu(t)\le e^{-\sqrt{t/12}},
\end{equation}
\[
 e^{-1/(2x)}-e^{-3/(4x)}\le\nu([0,x])\le e^{-1/(48x)}.
\]
For $p<1/2$,
\[
 \frac{\Gamma(1-p)}{\Gamma(1-2p)}M_\nu(p)
 \in\begin{cases}
   [3^{-p},12^{-p}],&p<0,\\
   {[12^{-p},3^{-p}]},&0\le p<1/2 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Jensen's inequality, \eqref{eq:coherent} and \eqref{eq:stable} give
\[
 L_\nu(t)\ge\E\exp\left(-t\int y\dd\mu(T_V,\psi)(y)\right)
       =\E e^{-4tV(o,o)}=e^{-\sqrt{t/3}}.
\]
Let $(f_j)$ be an orthonormal eigenbasis of $T_{G_X}$. Eigenvalue
monotonicity under $S_X\ge T_{G_X}$ and Jensen's inequality give
\[
 \begin{aligned}
 \int e^{-ty}\dd\nu_g(y)
 &\le\frac1{m^2}\sum_j
    \exp\left(-tg^2\int_{X^2}G_X(z,w)|f_j(z,w)|^2\dd A_z\dd A_w\right)\\
 &\le\frac1{m^2}\int_{X^2}e^{-tg^2G_X(z,w)}
                          \rho(z)\rho(w)\dd A_z\dd A_w.
 \end{aligned}
\]
By \eqref{eq:weight}, taking expectations gives
\[
 \E L_{\nu_g}(t)\le\E e^{-tV_g(o,o)}
      +\frac2m\E\|\rho-\rho_0\|_1 .
\]
The last term tends to zero by \eqref{eq:rho} and
$\|\rho-\rho_0\|_1\le2m$. Now \eqref{eq:bulk} and
Theorem~\ref{thm:mechanism} give
\[
 L_\nu(t)=\lim_{g\to\infty}\E L_{\nu_g}(t)
 \le\lim_{g\to\infty}\E e^{-tV_g(o,o)}
 =\E e^{-tV(o,o)}=e^{-\sqrt{t/12}}.
\]
For every $t,x>0$,
\[
 L_\nu(t)-e^{-tx}\le\nu([0,x])\le e^{tx}L_\nu(t).
\]
Choose $t=3/(4x^2)$ on the left and $t=1/(48x^2)$ on the right.

For $p<1$, $p\ne0$, the gamma integral for $p<0$ and integration
by parts for $p>0$ give
\[
 \int_0^\infty\big(e^{-ty}-\one_{\{p>0\}}\big)t^{-p-1}\dd t
        =\Gamma(-p)y^p\qquad(y>0).
\]
Now take $p<1/2$ with $p\ne0$. Since $\nu(\{0\})=0$ and the
integrand has constant sign, Tonelli's theorem gives
\[
 M_\nu(p)=\frac1{\Gamma(-p)}
 \int_0^\infty\big(L_\nu(t)-\one_{\{p>0\}}\big)t^{-p-1}\dd t.
\]
For $a>0$, substitute $v=\sqrt{t/a}$ and apply the scalar identity
at $2p$ to obtain
\[
 \frac1{\Gamma(-p)}
 \int_0^\infty\big(e^{-\sqrt{t/a}}-\one_{\{p>0\}}\big)t^{-p-1}\dd t
 =\frac{2a^{-p}\Gamma(-2p)}{\Gamma(-p)}
 =a^{-p}\frac{\Gamma(1-2p)}{\Gamma(1-p)}.
\]
Apply \eqref{eq:law-laplace} with $a=3,12$. The order reverses
for $p>0$ since $\Gamma(-p)<0$, and $M_\nu(0)=1$.
\end{proof}

Fix a countable dense set $\{p_j:j\ge1\}$ in $(0,1/2)$.
Let $\nu'$ be a probability measure on $[0,\infty)$ and $(\mu_g)$
a sequence of random probability measures on this half-line.

\begin{lemma}\label{lem:poisson-moments}
The moments of orders $p_j$ determine $\nu$ in the sense that
\[
 \int y^{p_j}\dd\nu'(y)=\frac{D_{p_j}}9\quad(j\ge1)
       \quad\Longrightarrow\quad\nu'=\nu.
\]
Moreover,
\[
 \int y^{p_j}\dd\mu_g(y)\pto\frac{D_{p_j}}9\quad(j\ge1)
       \quad\Longrightarrow\quad\mu_g\pto\nu .
\]
\end{lemma}
\begin{proof}
Suppose $M_{\nu'}(p_j)=D_{p_j}/9=M_\nu(p_j)$ for all $j$.
For $0<\operatorname{Re} z<1/2$, use the same Mellin integrals
with exponent $z$. For $y>0$ and
$p_j<a\le\operatorname{Re} z\le b<p_k$,
\[
 |y^z|+|y^z\log y|\lesssim_{a,b,p_j,p_k}y^{p_j}+y^{p_k}.
\]
The two transforms are therefore holomorphic on the strip and
coincide by the identity theorem. For $0<c<1/2$,
\[
 \int_{(0,\infty)}e^{\mathrm i t\log y}y^c\dd\nu'(y)
   =\int_{(0,\infty)}e^{\mathrm i t\log y}y^c\dd\nu(y)
        \quad(t\in\R).
\]
By Fourier uniqueness, the images of $y^c\dd\nu'(y)$ and
$y^c\dd\nu(y)$ under $\log$ coincide. Thus $\nu'=\nu$ on
$(0,\infty)$ and, by equality of total masses, also at zero.

For the second assertion, realize the random measures on the product
of their probability spaces. From any subsequence choose a further
subsequence $(g_k)$ such that
\[
 \PP\left\{\max_{1\le j\le k}
    \left|\int y^{p_j}\dd\mu_{g_k}(y)-\frac{D_{p_j}}9\right|
                    >\frac1k\right\}\le2^{-k}.
\]
Borel--Cantelli gives, almost surely,
\[
 \int y^{p_j}\dd\mu_{g_k}(y)\longrightarrow\frac{D_{p_j}}9
               \quad(j\ge1).
\]
For $p<q$ in $\{p_j:j\ge1\}$ and $K\ge1$,
\[
 \mu_{g_k}((K,\infty))\le K^{-q}\int y^q\dd\mu_{g_k}(y),\qquad
 \int_{(K,\infty)}y^p\dd\mu_{g_k}(y)
       \le K^{p-q}\int y^q\dd\mu_{g_k}(y).
\]
The first bound gives tightness. If a further subsequence
$(\mu_{g_{k_\ell}})$ converges weakly to $\nu'$, the second bound gives
\[
 \int y^{p_j}\dd\nu'(y)
   =\lim_{\ell\to\infty}\int y^{p_j}\dd\mu_{g_{k_\ell}}(y)
   =\frac{D_{p_j}}9\quad(j\ge1).
\]
The first assertion gives $\nu'=\nu$. Thus $\mu_{g_k}$ converges
weakly to $\nu$ almost surely. Since the original subsequence was
arbitrary, $\mu_g\pto\nu$.
\end{proof}

\section{The plane multiplier and local traces}\label{app:plane}

\subsection{The spectrum of the plane operator}

To diagonalize $S_0$ from Section~\ref{sec:fixed}, let $U$ be the
partial isometry in the polar decomposition of the diagonal restriction
$\delta_0:H_0^{(2)}\to L^2(\HH)$. Recall $\sigma$ from \eqref{eq:sigma}.
Write the square root of the shifted Laplacian and the spherical
Plancherel measure as
\[
 L_{\HH}=\sqrt{-\Delta_{\HH}-1/4},\qquad
 \dd\omega(\tau)=\frac{\tau\tanh(\pi\tau)}{2\pi}\dd\tau
 \quad(\tau\ge0).
\]

\begin{lemma}\label{lem:plane}
The map $U:H_0^{(2)}\to L^2(\HH)$ is unitary and
\[
 US_0U^*=\sigma(L_{\HH}),\qquad
 \sigma'(\tau)<0\quad(\tau>0),\qquad
 \sigma(\tau)\sim\frac{12}{\pi\tau^4}\quad(\tau\to\infty).
\]
The spectrum of $S_0$ is purely absolutely continuous and equals
$[0,\sigma(0)]$.
\end{lemma}
\begin{proof}
In the disk model put $h(z)=1-|z|^2$ and
$t=\tanh^2(r/2)$, where $r=d_{\HH}(o,z)$. Then
\[
 \dd A_z=4h(z)^{-2}\,d^2z,\qquad
 2\pi\sinh r\dd r=4\pi(1-t)^{-2}\dd t.
\]
First consider the diagonal term. For $f\in L^2(\HH)$ the
product projection kernel gives
\[
 (\delta_0\delta_0^* f)(z)
       =\int_\HH |B_0(z,w)|^2 f(w)\dd A_w .
\]
By \eqref{eq:bergman-plane}, this is convolution with
$f_0(z)=|B_0(z,o)|^2=\rho_0^2(1-t)^4$.

For $\tau\in\R$ write $a=1/2+\mathrm i\tau$ and
$\lambda=a(1-a)=1/4+\tau^2$. For radial $f\in L^1(\HH)$,
the spherical function and transform are
\begin{align*}
 \varphi_\tau(r)&=\int_0^{2\pi}
 p_\theta(\sqrt t)^a\frac{\dd\theta}{2\pi}
 =(1-t)^a\,{}_2F_1(a,a;1;t),\\
 \widehat f(\tau)&=2\pi\int_0^\infty f(r)\varphi_\tau(r)\sinh r\dd r.
\end{align*}
The hypergeometric expansion follows by multiplying the two
binomial series and integrating in $\theta$. Euler's transformation gives
\[
 (1-t)^a\,{}_2F_1(a,a;1;t)
 =(1-t)^{1-a}\,{}_2F_1(1-a,1-a;1;t)=\varphi_{-\tau}(r).
\]
By Cauchy--Schwarz,
\[
 |\varphi_\tau(r)|^2\le\int_0^{2\pi}p_\theta(\sqrt t)\frac{\dd\theta}{2\pi}=1,
 \qquad |\widehat f(\tau)|\le\|f\|_1.
\]
For $u\in C_c^\infty(\HH)$ use the full transform
\[
 \widehat u(\tau,\theta)=\int_{\HH}u(z)p_\theta(z)^a\dd A_z,\qquad
 \widehat{-\Delta_{\HH} u}(\tau,\theta)=\lambda\widehat u(\tau,\theta).
\]
The second identity follows by integration by parts from
$-\Delta_{\HH}p_\theta^a=\lambda p_\theta^a$.
For angular measure $\dd\theta/(2\pi)$ the Plancherel measure on
$\R$ is $\tau\tanh(\pi\tau)\dd\tau/(4\pi)$
\cite[Proposition~2.1(1)]{GK}. Since $C_c^\infty(\HH)$ is a core
for $-\Delta_{\HH}$, it follows that for $u\in L^2(\HH)$,
\[
 \widehat{P_0u}(\tau,\theta)
 =\frac{2}{\lambda+2}\,\widehat u(\tau,\theta).
\]
For $\tau\ge0$ put $E_\tau=\one_{[0,\tau]}(L_{\HH})$.
Combining the contributions of $\pm\tau$ in the spectral calculus
for $P_0$ gives
\begin{equation}\label{eq:plane-plancherel}
 \dd\langle E_\tau u,u\rangle
 =\frac12\sum_{\pm}\int_0^{2\pi}
       |\widehat u(\pm\tau,\theta)|^2\frac{\dd\theta}{2\pi}
       \dd\omega(\tau),\qquad \tau\ge0 .
\end{equation}
For radial $u$, both signs give the same transform.
For radial $f\in L^1(\HH)$ the Schur test gives
\[
 (u*f)(z)=\int_\HH u(w)f(d_{\HH}(z,w))\dd A_w,\qquad
 \|u*f\|_2\le\|u\|_2\|f\|_1 .
\]
The convolution identity \cite[Proposition~2.1(2)]{GK},
$\widehat{u*f}(\tau,\theta)=\widehat u(\tau,\theta)\widehat f(\tau)$,
therefore extends by density from $C_c^\infty(\HH)$ to $L^2(\HH)$.
Thus $u*f=\widehat f(L_{\HH})u$.

Applying this identity to $f_0$ gives
\begin{align*}
 \widehat f_0(\tau)
 &=4\pi\rho_0^2\int_0^1(1-t)^{2+a}
               {}_2F_1(a,a;1;t)\dd t\\
 &=\frac{4\pi\rho_0^2}{3+a}\,{}_2F_1(a,a;4+a;1)\\
 &=4\pi\rho_0^2\frac{\Gamma(3+a)\Gamma(4-a)}{\Gamma(4)^2}
  =\frac{|\Gamma(7/2+\mathrm i\tau)|^2}{16\pi}>0.
\end{align*}
The last line uses Gauss summation.
Termwise integration is valid since the $n$th hypergeometric
coefficient is $O_\tau((1+n)^{-1})$ and
$\int_0^1t^n(1-t)^{5/2}\dd t=O((1+n)^{-7/2})$.
Positivity of $\widehat f_0$ gives
\[
 \ker(\delta_0\delta_0^*)=\ker\widehat f_0(L_{\HH})=\{0\},
 \qquad\overline{\operatorname{ran}\delta_0}=L^2(\HH).
\]

For injectivity of $\delta_0$, write in unitary disk frames
\[
 K(w,z)=h(w)^2h(z)^2F_K(z,\bar w),
\]
where $F_K$ is holomorphic in both variables.
Indeed, for finite tensors $K_N\to K$, the bound
$\|K_N-K\|_\infty\le\rho_0\|K_N-K\|_2$ gives locally uniform
convergence after division by $h(w)^2h(z)^2$. If $\delta_0K=0$, then
\[
 F_K(z,\bar z)=0,\qquad
 \partial_1^p\partial_2^qF_K(0,0)
 =\left.\partial_z^p\partial_{\bar z}^qF_K(z,\bar z)\right|_{z=0}=0
 \quad(p,q\ge0).
\]
Hence $\ker\delta_0=\{0\}$, $U$ is unitary, and
\begin{equation}\label{eq:polar-plane}
 \delta_0=\widehat f_0(L_{\HH})^{1/2}U,\qquad
 U\delta_0^*P_0\delta_0U^*
   =2\widehat f_0(L_{\HH})(L_{\HH}^2+9/4)^{-1}.
\end{equation}

It remains to compute the multiplier of $UT_{G_0}U^*$.
Take $K$ in the span of the evaluation vectors $e_{z,w}$ and set
$f=\delta_0K$. For the disk isometry
$g_z(\zeta)=(z+\zeta)/(1+\bar z\zeta)$ define
\[
 A_z(v)=\frac{h(z)^4}{(1+zv)^4}
 F_K\left(z,\frac{\bar z+v}{1+zv}\right)
 =\sum_{n=0}^\infty c_n(z)v^n,
 \qquad |v|<1,\quad c_0=f.
\]
The change of coordinates gives
\[
 h(g_z(\zeta))=\frac{h(z)(1-|\zeta|^2)}{|1+\bar z\zeta|^2},\qquad
 |K(g_z(\zeta),z)|^2=(1-|\zeta|^2)^4|A_z(\bar\zeta)|^2.
\]
Differentiate $A_z$ at fixed $v$ and compare coefficients to get
\[
 h\partial_{\bar z}A_z=(1+zv)\partial_vA_z,\qquad
 (n+1)c_{n+1}=(h\partial_{\bar z}-nz)c_n .
\]
On $C_c^\infty(\HH)$ let $L_n=h\partial_{\bar z}-nz$. Its formal
adjoint for $4h^{-2}\,d^2z$ is $L_n^*=-h\partial_z-(n+1)\bar z$.
For $n\ge1$ set $L^{[n]}=L_{n-1}\cdots L_0$ and put $L^{[0]}=I$, so that
$c_n=L^{[n]}f/n!$. Direct multiplication and induction give
\begin{align*}
 L_0^*L_0&=-\Delta_{\HH},\qquad
 L_n^*L_n=L_{n-1}L_{n-1}^*+2n\quad(n\ge1),\\
 L_n^*L_nL^{[n]}&=L^{[n]}(-\Delta_{\HH}+n(n+1)),\\
 (L^{[n+1]})^*L^{[n+1]}&=(L^{[n]})^*L^{[n]}(-\Delta_{\HH}+n(n+1)).
\end{align*}
For $K$ in the chosen span, $f$ is $h^4$ times a smooth function on
the closed disk. Both $L_n$ and $L_n^*$ preserve this class.
For $R\ge1$ take $\chi_R(r)=\chi(r-R)$, where $\chi\in C^\infty(\R)$
equals one on $(-\infty,0]$ and zero on $[1,\infty)$.
For each fixed composition $D$ of the $L_n,L_n^*$,
\[
 |D((1-\chi_R)f)|\lesssim_{D,f} h^4\one_{\{r\ge R\}},\qquad
 \|D((1-\chi_R)f)\|_2^2
 \lesssim_{D,f}\int_{r\ge R}h^8\dd A=O_{D,f}(e^{-7R}).
\]
Here all derivatives of $r$ of positive order along
$h\partial_z,h\partial_{\bar z}$ are bounded on $r\ge1$.
Taking $D=(-\Delta_{\HH})^j$ shows by closedness that
$f\in\Dom((-\Delta_{\HH})^j)$ for every $j\ge1$. Applying the
identities to $\chi_R f$ and letting $R\to\infty$ yields
\[
 \|c_n\|_2^2=\frac{\|L^{[n]}f\|_2^2}{(n!)^2}
 =\frac1{(n!)^2}\left\langle\prod_{\ell=0}^{n-1}
   (-\Delta_{\HH}+\ell(\ell+1))f,f\right\rangle .
\]

For the radial integral put $r(t)=2\operatorname{arctanh}\sqrt t$.
Since
\[
 F_\tau(t)={}_2F_1(a,1-a;1;t)
 =\sum_{n=0}^\infty\frac{t^n}{(n!)^2}
      \prod_{\ell=0}^{n-1}(\lambda+\ell(\ell+1))
\]
has nonnegative coefficients, angular Parseval and Tonelli give
\begin{align*}
 \langle T_{G_0}K,K\rangle
 &=4\pi\int_0^1G_0(r(t))(1-t)^2
           \sum_{n=0}^\infty t^n\|c_n\|_2^2\dd t\\
 &=4\pi\int_0^\infty
  \left(\int_0^1G_0(r(t))(1-t)^2F_\tau(t)\dd t\right)
                    \dd\langle E_\tau f,f\rangle.
\end{align*}
Expanding $\log t$ in \eqref{eq:green-plane} in powers of $1-t$ gives
\[
 G_0(r(t))=\frac1{2\pi}
 \left(-\frac{1+t}{1-t}\log t-2\right)
 =\frac1{2\pi}\sum_{j=2}^\infty\frac{j-1}{j(j+1)}(1-t)^j.
\]
For integers $j\ge0$ put
\[
 I_j(\tau)=4\pi\widehat f_0(\tau)\int_0^1(1-t)^{j+2}F_\tau(t)\dd t .
\]
Termwise integration followed by Gauss summation gives
\[
 \frac{I_j(\tau)}{4\pi\widehat f_0(\tau)}
 =\frac{{}_2F_1(a,1-a;j+4;1)}{j+3}
 =\frac{((j+2)!)^2}{|\Gamma(j+7/2+\mathrm i\tau)|^2}.
\]
In particular $I_0(\tau)=1$ and for $j\ge1$,
\[
 I_j(\tau)
 =\prod_{\ell=3}^{j+2}\frac{\ell^2}{\ell^2+\ell+\lambda}
 \le\prod_{\ell=3}^{j+2}\frac{\ell}{\ell+1}
 =\frac3{j+3}.
\]
Substituting $f=\widehat f_0(L_{\HH})^{1/2}UK$ in the spectral integral
and adding the diagonal term in \eqref{eq:polar-plane} gives the
multiplier of $US_0U^*$,
\begin{equation}\label{eq:sigma-series}
 \frac{2\widehat f_0(\tau)}{\lambda+2}
 +\frac1{2\pi}\sum_{j=2}^\infty\frac{j-1}{j(j+1)}I_j(\tau).
\end{equation}
The series converges uniformly, so the identity extends from the
span of $Ue_{z,w}$ to $L^2(\HH)$.

Fix $\tau$ and write $I_j=I_j(\tau)$. To sum the series, seek a
quadratic $P(j)=p_2j(j+1)+p_1j+p_0$ such that
\[
 Y_j=-\frac{j+2}{j(j+1)}P(j)I_{j-1},\qquad
 Y_{j+1}-Y_j=\frac{j-1}{j(j+1)}I_j\quad(j\ge2).
\]
Since $I_{j-1}/I_j=((j+2)(j+3)+\lambda)/(j+2)^2$, this requires
\[
 \big((j+2)(j+3)+\lambda\big)P(j)-j(j+3)P(j+1)=j(j+1)-2 .
\]
Comparing the coefficients of $1,j,j(j+1)$ in this order gives
\[
 (\lambda+6)p_0=-2,\qquad
 (\lambda+2)p_1+2p_0=0,\qquad
 \lambda p_2+p_1=1 .
\]
Hence, with $d_\lambda=\lambda(\lambda+2)(\lambda+6)$,
\[
 p_2=\frac{\lambda^2+8\lambda+8}{d_\lambda},\qquad
 Y_2=-\frac{6P(2)}{\lambda+12}=-\frac{24(\lambda+1)}{d_\lambda}.
\]
The recurrence and reflection formulas for $\Gamma$, followed by
Stirling's formula, give
\[
 \lim_{j\to\infty}jI_j
 =\frac{|\Gamma(7/2+\mathrm i\tau)|^2}{4}
 =\frac{\pi d_\lambda}{4\cosh(\pi\tau)},\qquad
 \lim_{j\to\infty}Y_j
 =-\frac{\pi p_2 d_\lambda}{4\cosh(\pi\tau)}.
\]
Summing the differences $Y_{j+1}-Y_j$ in \eqref{eq:sigma-series} gives
\[
 \frac{12(\lambda+1)}{\pi d_\lambda}
 +\frac{\lambda(\lambda+6)-(\lambda^2+8\lambda+8)}
          {8\cosh(\pi\tau)}
 =\sigma(\tau)\sim\frac{12}{\pi\tau^4},
\]
so $US_0U^*=\sigma(L_{\HH})$.

To see monotonicity, return to the positive series
\eqref{eq:sigma-series}. Logarithmic differentiation of the gamma
product and of $I_j$ gives, for $\tau>0$ and $j\ge1$,
\begin{align*}
 \frac{\widehat f_0'(\tau)}{\widehat f_0(\tau)}
 &=-\sum_{n=0}^\infty\frac{2\tau}{(n+7/2)^2+\tau^2}<0,\\
 0<-I_j'(\tau)
 &=2\tau I_j(\tau)\sum_{\ell=3}^{j+2}
       \frac1{\ell^2+\ell+\lambda}
 \le\frac{2\tau}{3}I_j(\tau).
\end{align*}
Thus \eqref{eq:sigma-series} is differentiable termwise on compact
$\tau$-intervals and
\[
 \sigma'(\tau)
 \le\frac{2\widehat f_0'(\tau)}{\lambda+2}
       -\frac{4\tau\widehat f_0(\tau)}{(\lambda+2)^2}<0.
\]
All scalar spectral measures of $L_{\HH}$ are absolutely continuous
by \eqref{eq:plane-plancherel}. Applying it to the radial
function $f_0$ gives
\[
 \dd\langle E_\tau f_0,f_0\rangle
      =\widehat f_0(\tau)^2\dd\omega(\tau),\qquad
 \operatorname{spec}L_{\HH}=[0,\infty),
\]
since $\widehat f_0$ is strictly positive. On each compact subinterval of
$(0,\infty)$, $\sigma$ is a
$C^1$ diffeomorphism onto its image. Therefore every Lebesgue null
set $N\subset\R$ satisfies
\[
 |\sigma^{-1}(N)\cap(0,\infty)|=0,\qquad
 \one_N(S_0)=U^*\one_{\sigma^{-1}(N)}(L_{\HH})U=0.
\]
Since $\sigma>0$ by \eqref{eq:sigma-series} and $\sigma(\tau)\to0$,
\[
 \operatorname{spec}S_0
 =\overline{\sigma((0,\infty))}=[0,\sigma(0)].\qedhere
\]
\end{proof}

On $H_0$ use the normalization and maps $J,\Phi$ of
Lemma~\ref{lem:curvature-identification}. For finite sums $\xi$
of basis wedges, the same calculation with the universal WP
curvature form $R_0$ of \cite[Theorem~2.7]{HW} gives
\[
 \tr\big(\Phi(\xi)^2\big)
   =\left\|\frac{I+J\wedge J}{2}\xi\right\|^2,\qquad
 -R_0(\xi,\xi)=\langle S_0K_{\Phi(\xi)},K_{\Phi(\xi)}\rangle .
\]
Finite Hermitian matrices are dense in the self-adjoint Hilbert--Schmidt
operators. Thus $\Phi$ maps the $+1$ eigenspace isometrically onto
this real Hilbert space. The form identity extends by
$\|S_0\|\le2\rho_0$ from Lemma~\ref{lem:operator-bounds}.

Since $\sigma>0$, $\ker S_0=\{0\}$ and $\ker R_0=\ker(J\wedge J+I)$.
After complexification, $-S_0$ represents the universal curvature
operator on $(\ker R_0)^\perp$.

\subsection{Convergence of the normalized traces}

We compare the traces per unit area on $X_g$ with the Plancherel
integral of the multiplier in Lemma~\ref{lem:plane}.

\begin{lemma}\label{lem:local-trace}
For each fixed integer $k\ge1$,
\begin{equation}\label{eq:plane-limit}
 \frac1A\tr S_{X_g}^{\,k}\ \pto\
 \int_0^\infty\sigma(\tau)^k\dd\omega(\tau).
\end{equation}
\end{lemma}
\begin{proof}
For $Y=X$ or $\HH$ write $S$ for $S_X$ or $S_0$ and $G,B^{(2)}$
for the corresponding Green and tensor projection kernels.
In unitary frames put $e_a=e_{z,w}$ for $a=(z,w)\in Y^2$
and $\Theta_{a,b}K=K(b)e_a$ for $a,b\in Y^2$.
In the weak operator sense, \eqref{eq:form} becomes
\[
 S=\int_{Y^2}G(v,u)
  \big(\Theta_{(v,u),(v,u)}+\Theta_{(v,v),(u,u)}\big)\dd A_v\dd A_u .
\]
For $z\in Y$ set
\[
 q_{k,Y}(z)=\int_Y\langle S^ke_{z,w},e_{z,w}\rangle\dd A_w.
\]
The resolution of the identity \eqref{eq:evaluation-resolution} gives
\begin{equation}\label{eq:plane-root}
 \frac1A\tr S_X^k=\frac1A\int_Xq_{k,X}(z)\dd A_z.
\end{equation}
For each $1\le j\le k$ let $v_j,u_j$ range over $Y$. Set
$b_0=a_{k+1}=(z,w)$ and choose
\[
 (a_j,b_j)=\big((v_j,u_j),(v_j,u_j)\big)
 \quad\text{or}\quad
 (a_j,b_j)=\big((v_j,v_j),(u_j,u_j)\big).
\]
The expansion of $q_{k,Y}(z)$ has $2^k$ terms, each of the form
\begin{equation}\label{eq:plane-cycle}
 \int_{Y^{2k+1}}\prod_{j=0}^kB^{(2)}(b_j,a_{j+1})
  \prod_{j=1}^k\big(G(v_j,u_j)\dd A_{v_j}\dd A_{u_j}\big)\dd A_w.
\end{equation}
Each $G(v_j,u_j)$ gives one Green edge and each $B^{(2)}$ two
Bergman edges. Contract the Green edges. The $k$ resulting vertices
are joined consecutively, and $z,w$ are each joined to both ends.
Since there are no loops, any prescribed Bergman edge extends to a
spanning tree of the original graph containing all $k$ Green edges.

Fix $\eps>0$ and work on $\{\sys(X)\ge\eps\}$ or on the plane.
Bound the $k+1$ factors outside the tree by $C_\eps$ and integrate
from the leaves toward $z$. Lemma~\ref{lem:green-kernels} and
\eqref{eq:tails} at $T=0$ bound the integral of the absolute value
in \eqref{eq:plane-cycle} by $C_{k,\eps}$. For an edge of length
$>T\ge1$, include it in the tree and use \eqref{eq:tails} on that
edge to gain a factor $e^{-T}$.

To justify the expansion on the plane, restrict all $u_j,v_j$
to a disk with indicator $\chi$. As the disks exhaust $\HH$,
\[
 \delta_0^*\chi P_0\chi\delta_0
   \longrightarrow\delta_0^*P_0\delta_0,\qquad
 T_{\chi\otimes\chi\,G_0}\longrightarrow T_{G_0}
 \quad\text{strongly}.
\]
The second limit follows by monotonicity of the forms.
The sum is bounded by $2\rho_0 I$, so its $k$th power converges
strongly. Integrating the absolute majorant in all $u_j,v_j$
leaves an $L^1(dA_w)$ bound independent of the disk. Dominated
convergence gives \eqref{eq:plane-cycle}.

Write $q_{k,Y}^T$ for the sum restricted to edge lengths at most $T$.
Summing the preceding bounds over the $3k+2$ edges gives
\[
 0\le q_{k,Y}(z)\lesssim_{k,\eps}1,\qquad
 |q_{k,Y}(z)-q_{k,Y}^T(z)|\lesssim_{k,\eps}e^{-T}.
\]
All vertices then lie within $(2k+1)T$ of $z$.
For $\inj(z)>r_*>3(2k+1)T+1$ this ball lifts isometrically to $\HH$.
Frame phases cancel in the cyclic product. On this ball
\eqref{eq:kernel-local} gives
\[
 |B_X-B_0|+|G_X-G_0|
   \lesssim e^{-2(r_*-(2k+1)T)}.
\]
The Green factors involve disjoint pairs, each with an integrable
singularity bounded by $C_T(1+|\log d_{\HH}(v_j,u_j)|)$.
Thus for fixed $T$,
\[
 \sup_{\substack{X,\,z\in X:\ \sys(X)\ge\eps\\\inj(z)>r_*}}
 |q_{k,X}^T(z)-q_{k,\HH}^T(o)|\longrightarrow0
 \qquad(r_*\to\infty).
\]
Together with \eqref{eq:plane-root}, this gives on the thick event
\[
 \left|\frac1A\tr S_X^k-q_{k,\HH}(o)\right|
 \lesssim_{k,\eps}e^{-T}
 +\frac{\vol\{z\in X:\inj(z)\le r_*\}}A
 +o_{r_*\to\infty}(1),
\]
where $T$ is fixed in the last term. By \eqref{eq:rho} and
\eqref{eq:thick}, taking the limits in the order
\[
 g\to\infty,\qquad r_*\to\infty,\qquad T\to\infty,
 \qquad\eps\downarrow0
\]
gives $A^{-1}\tr S_{X_g}^k\pto q_{k,\HH}(o)$.

To identify $q_{k,\HH}(o)$, average over disks.
For $u\in\HH$ and $s>0$ put $\eta_{u,s}=\one_{B(u,s)}/b(s)$ and
$\eta_s=\eta_{o,s}$.
The averaging operator $\operatorname{Av}_sf(u)=\langle f,\eta_{u,s}\rangle$
has multiplier
\[
 \widehat\eta_s(\tau)=\frac{2\pi}{b(s)}
  \int_0^s\varphi_\tau(r)\sinh r\dd r,\qquad
 |\widehat\eta_s(\tau)|\le1,\qquad
 \widehat\eta_s(\tau)\longrightarrow1\quad(s\downarrow0).
\]
By \eqref{eq:plane-plancherel} and dominated convergence,
$\operatorname{Av}_s\to I$ strongly.
Define
\[
 H_s(z,w,u)=
 \big|\langle\sigma(L_{\HH})^{k/2}Ue_{z,w},\eta_{u,s}\rangle\big|^2.
\]
Frame phases cancel on the diagonal, so $\delta_0$ and $U$
intertwine simultaneous pullback with pullback on $L^2(\HH)$.
Since $L_{\HH}$ commutes with isometries and evaluation vectors
transform up to phase, the half-turn $h$ about the midpoint of
$z,u$ gives
\[
 \int_\HH H_s(z,w,u)\dd A_w
 =\int_\HH H_s(u,hw,z)\dd A_w
 =\int_\HH H_s(u,w,z)\dd A_w.
\]
Tonelli's theorem and \eqref{eq:evaluation-resolution} give
\begin{align*}
 \int_\HH\|\operatorname{Av}_s\sigma(L_{\HH})^{k/2}Ue_{o,w}\|_2^2\dd A_w
 &=\int_{\HH^2}H_s(o,w,u)\dd A_w\dd A_u\\
 &=\int_{\HH^2}H_s(z,w,o)\dd A_z\dd A_w\\
 &=\|U^*\sigma(L_{\HH})^{k/2}\eta_s\|_2^2\\
 &=\int_0^\infty\sigma(\tau)^k
              |\widehat\eta_s(\tau)|^2\dd\omega(\tau).
\end{align*}
The integrand on the left is bounded by $\|S_0^{k/2}e_{o,w}\|_2^2$,
whose integral is $q_{k,\HH}(o)<\infty$. On the right,
$\int\sigma^k\dd\omega<\infty$ by Lemma~\ref{lem:plane}.
Dominated convergence as $s\downarrow0$ yields
\[
 q_{k,\HH}(o)=\int_0^\infty\sigma(\tau)^k\dd\omega(\tau).\qedhere
\]
\end{proof}

\subsection{The first moment}

For $k=1$ we can evaluate the two contributions to \eqref{eq:plane-limit}
separately. Their sum determines $C_1$ in \eqref{eq:moment-constants}.

\begin{lemma}\label{lem:trace-constant}
As $g\to\infty$,
\[
 \frac1g\left(\tr(\delta_X^*P_X\delta_X),\,\tr T_{G_X}\right)
                    \pto\frac1{4\pi}(4,9).
\]
In particular,
\begin{equation}\label{eq:plane-first}
 C_1=4\pi\int_0^\infty\sigma(\tau)\dd\omega(\tau)
      =\frac{13}{4\pi}.
\end{equation}
\end{lemma}
\begin{proof}
Let $(u_i)_{i=1}^m$ be an orthonormal basis of $H_X$.
Summing over the corresponding product basis gives
\begin{align*}
 \tr(\delta_X^*P_X\delta_X)
 &=\sum_{i,j}\langle P_X(u_i\bar u_j),u_i\bar u_j\rangle
   =\int_{X^2}G_X(z,w)|B_X(z,w)|^2\dd A_z\dd A_w,\\
 \tr T_{G_X}
 &=\langle P_X\rho,\rho\rangle
   =A\rho_0^2+\langle P_X(\rho-\rho_0),\rho-\rho_0\rangle .
\end{align*}
The last equality uses $P_X1=1$ and $\int_X\rho\dd A=A\rho_0$.
Fix $\eps>0$. On $\{\sys(X)\ge\eps\}$, \eqref{eq:rho} and
Lemma~\ref{lem:kernel-estimates} give
\[
 0\le A^{-1}\tr T_{G_X}-\rho_0^2
 \le A^{-1}\|\rho-\rho_0\|_\infty\|\rho-\rho_0\|_1=o_\PP(1).
\]

For the diagonal term, let $Y=X$ or $\HH$ and use the corresponding
kernels $G,B$. Put
\[
 I_Y(z)=\int_Y G(z,w)|B(z,w)|^2\dd A_w .
\]
By Lemmas~\ref{lem:green-kernels} and \ref{lem:kernel-estimates},
$I_X(z)\lesssim_\eps1$ on the same thick part.
For $T\ge1$ and $\inj(z)>2T+1$, lift the disk of radius $T$ about
$z$ to the disk about $o$.
The tails in \eqref{eq:tails}, the local bound \eqref{eq:kernel-local}
and the unit mass of $G_0$ give
\[
 |I_X(z)-I_\HH(o)|\lesssim_\eps
 e^{-T}+b(T)e^{-2T}+e^{-2T}\lesssim e^{-T}.
\]
Averaging over $z$ gives
\[
 \left|A^{-1}\tr(\delta_X^*P_X\delta_X)-I_\HH(o)\right|
 \lesssim_\eps e^{-T}+\frac{\vol\{\inj\le 2T+1\}}A .
\]
Apply \eqref{eq:rho} and \eqref{eq:thick}, first letting $g\to\infty$,
then $T\to\infty$ and finally $\eps\downarrow0$.

With $t=\tanh^2(r/2)$ as in the proof of Lemma~\ref{lem:plane},
\eqref{eq:green-plane} and \eqref{eq:bergman-plane} give
\begin{align*}
 I_\HH(o)
 &=4\pi\rho_0^2\int_0^1G_0(r(t))(1-t)^2\dd t\\
 &=2\rho_0^2\int_0^1
       \big(-(1-t^2)\log t-2(1-t)^2\big)\dd t\\
 &=2\rho_0^2\left(1-\frac19-\frac23\right)=\frac49\rho_0^2 .
\end{align*}
The two trace limits follow from $A/g\to4\pi$ and $\rho_0=3/(4\pi)$.
Adding them and applying \eqref{eq:plane-limit} at $k=1$ gives
\eqref{eq:plane-first}.
\end{proof}

The two trace limits also give
\[
 \frac{\tr(\delta_X^*P_X\delta_X)}{\tr S_X}\pto\frac4{13},
 \qquad
 \frac{\tr S_X}m\pto\frac{13}{12\pi}.
\]
The latter limit is the absolute value of the universal
Weil--Petersson Ricci coefficient in \cite[Part~I, Theorem~7.11]{TT}.

\end{document}